\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=23.5mm,bottom=23.5mm,headheight=22pt,headsep=6mm,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor,fancyhdr,titlesec}
\definecolor{ink}{HTML}{102E4C}
\definecolor{blue}{HTML}{134E7B}
\definecolor{sea}{HTML}{006B6B}
\definecolor{grey}{HTML}{496076}
\definecolor{rulec}{HTML}{BCD1DC}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Large and small central values of Dirichlet L-functions of fixed order and prime conductor},pdfsubject={Prime conductors, resonance and low-lying zeros}}
\let\articleauthor\author
\renewcommand{\author}[2][]{%
  \articleauthor{#2}\def\fullname{#2}\def\shortname{#1}%
  \hypersetup{pdfauthor={#2}}}
\newcommand{\address}[1]{\def\contactaddress{#1}}
\newcommand{\email}[1]{\def\contactemail{\href{mailto:#1}{\texttt{#1}}}}

\author[Z. Dong]{Zikang Dong}
\address{(Zikang Dong) School of Mathematical Sciences, Soochow University, Suzhou, China}
\email{zikangdong@gmail.com}

\renewcommand{\headrule}{\hbox to\headwidth{\color{rulec}\leaders\hrule height .5pt\hfill}}
\titleformat{\section}{\sffamily\bfseries\large\color{blue}}{\color{sea}\thesection}{.68em}{}
\titleformat{\subsection}{\sffamily\bfseries\normalsize\color{ink}}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{15pt plus 2pt minus 2pt}{6pt}
\titlespacing*{\subsection}{0pt}{10pt plus 2pt minus 2pt}{4pt}
\newtheoremstyle{myplain}{6pt}{6pt}{\itshape}{}{\color{ink}\bfseries}{.}{.45em}{}
\theoremstyle{myplain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathbb E}

\newcommand{\calM}{\mathcal M}
\newcommand{\calL}{\mathcal L}
\newcommand{\calF}{\mathcal F}
\newcommand{\pp}{\mathfrak p}
\newcommand{\e}{\varepsilon}
\newcommand{\eps}{\epsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ol}{\overline}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\pos}[1]{\left(#1\right)_{+}}
\newcommand{\gal}{\mathcal G}
\newcommand{\hlabel}[1]{\textcolor{sea}{\sffamily\bfseries #1}}
\allowdisplaybreaks[1]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\odd}{\mathrm{o}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Ew}{\mathbb E_{\rm res}}
\newcommand{\Pw}{\mathbb P_{\rm res}}
\newcommand{\ER}{\mathbb E_R}
\newcommand{\Es}{\mathbb E_*}
\newcommand{\HH}{\mathcal H}
\newcommand{\cP}{\mathcal P}
\newcommand{\VV}{\mathcal V}
\newcommand{\vf}{\widehat f}
\newcommand{\vg}{\widehat g}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\half}{\tfrac12}
\newcommand{\Lval}{L(\half,\chi)}
\newcommand{\dd}{\,\mathrm d}
\begin{document}
\setlength{\abovedisplayskip}{5.5pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{5.5pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 2pt minus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt minus 1pt}
\thispagestyle{empty}
\noindent{\sffamily\small\bfseries\color{sea}\hfill \quad 29 DECEMBER 2026}\par
\vspace{12pt}
\noindent{\sffamily\bfseries\color{ink}\fontsize{19}{23}\selectfont
Large and small central values of Dirichlet\\
$\boldsymbol{L}$-functions of fixed order and prime conductor\par}
\vspace{7pt}
\noindent{\sffamily\bfseries\large\color{blue}\fullname\par}
\vspace{3pt}
\noindent{\color{sea}\rule{.18\linewidth}{1.8pt}\color{rulec}\rule{.82\linewidth}{1.8pt}}\par
\vspace{8pt}

\noindent\hlabel{Abstract.}
Fix $k\ge3$ and let $\Phi(X)=(\log X\,\log_3 X/\log_2 X)^{1/2}$. We count primes $X<p\le2X$ for which some character $\chi$ of exact order $k$ modulo $p$ has a large or a small nonzero central value. Under GRH for the relevant Dirichlet and Kummer Hecke $L$-functions, each of
\[
 |L(\tfrac12,\chi)|\ge e^{c\Phi(X)}
 \qquad\text{and}\qquad
 0<|L(\tfrac12,\chi)|\le e^{-c\Phi(X)}
\]
holds for $X^{1-o(1)}$ distinct primes whenever $0<c<C_{\pm}=0.3606792203\ldots$. For even $k$ we obtain both bounds separately for even and odd characters. For cubic and quartic characters this improves the large-value bound of Gao and Zhao. We determine when a class of resonators preserves the first three mixed moments of low-lying zeros. These moments detect a gap about the center for either sign.

Assuming only the GRH needed for prime averages, we combine several cutoffs in the approximate functional equation to obtain the large-value bound for each admissible parity when $0<c<C_+=0.3515725855\ldots$. For odd characters we obtain sharp weighted G\'al sum inequalities under local restrictions on the exponents. If the exponents agree modulo $k$ at each prime with negative sign, the minimum factor is $1/2$ at order four. Among even $k\ge6$ it is $211288/252215$ at order twelve alone. For squarefree indices the quartic factor is $1-1/\sqrt2$. On full prime blocks we give two terms of the excess over the sharp factor and an asymptotic for the remainder. For each estimate we determine the sharp scale for the logarithm of the maximum-to-mean weight ratio.

\par
\medskip
\begingroup
\small
\setcounter{tocdepth}{1}
\setlength{\parskip}{0pt}
\makeatletter
\renewcommand*{\l@section}{\vskip 2.75pt\@dottedtocline{1}{0em}{2em}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{intro}
Gao and Zhao \cite[Theorem~1.1]{GZ} used resonance under GRH to obtain large central values of cubic and quartic Dirichlet $L$-functions of prime conductor. We consider both large values and small nonzero values for every fixed order $k\ge3$. For $k=3,4$ we increase the scale of their lower bound for the logarithm of the maximum by a factor of order $\sqrt{\log_2 X/\log_3 X}$ and count the prime conductors attaining the new scale.

A prime $p\equiv1\bmod k$ supports just $\varphi(k)$ characters of exact order $k$. Even a set of $p^{1-o(1)}$ characters modulo $p$ can miss all of them. We therefore vary $p$. For $k=3,4$ the two characters are conjugate, so their central values have the same modulus.

\subsection{Families and hypotheses}
Write $\log_j$ for the $j$-fold iterated natural logarithm. Throughout, put
\[
 \Phi(X)=\sqrt{\frac{\log X\,\log_3 X}{\log_2 X}},\qquad
 \calL_\chi=L(\tfrac12,\chi),\qquad K_d=\Q(\zeta_d)
\]
where $\zeta_d=e^{2\pi i/d}$. For $d=k$ or $2k$, define
\[
 \calF_{k,d}(X)=\{(p,\chi): X<p\le2X,\ p\ \text{prime},\
 p\equiv1\pmod d,\ \chi\bmod p,\ \ord(\chi)=k\}.
\]
All these characters are primitive. The family with $d=k$ contains all characters of exact order $k$ in the conductor range. The condition $\chi(-1)=1$ is equivalent to $k\mid(p-1)/2$, so $d=2k$ selects the even characters. For odd $k$ the two families coincide, as do $K_k$ and $K_{2k}$. When $k$ is even we use the index $d=\odd$ for the odd subfamily
\[
 \calF_{k,\odd}(X)=\{(p,\chi)\in\calF_{k,k}(X):p\equiv1+k\pmod{2k}\}.
\]
Thus a quartic character is even for $p\equiv1\pmod8$ and odd for $p\equiv5\pmod8$.

We distinguish the hypotheses on prime averages and on individual zeros.
\begin{description}
\item[$\mathrm H_{k,d}$.] For $d=k,2k$, assume GRH for $\zeta_{K_d}$ and the Hecke $L$-functions of all characters of $\operatorname{Gal}(K_d(\sqrt[k]{n})/K_d)$, for every positive integer $n$. For even $k$ we write $\mathrm H_{k,\odd}$ for $\mathrm H_{k,2k}$.
\item[$\mathrm D_{k,d}$.] Assume GRH for $L(s,\chi)$ with $(p,\chi)\in\calF_{k,d}(X)$ as $X$ varies.
\end{description}
For a sign $\tau\in\{+1,-1\}$ and $c>0$, let
\[
 N^\tau_{k,d}(X,c)=
 \#\{p:\exists\,\chi,\ (p,\chi)\in\calF_{k,d}(X),\
       \calL_\chi\ne0,\ \tau\log|\calL_\chi|\ge c\Phi(X)\}.
\]
Each prime is counted at most once for a given sign. In particular, the minus sign detects small \emph{nonzero} values.

\subsection{Main results}
Set
\[
 C_{\pm}=\sqrt{\frac{1300895}{10^7}}=0.3606792203\ldots,\qquad
 C_+=\sqrt{\frac{1250}{10113}}=0.3515725855\ldots .
\]
The first constant comes from a test for a gap between the central point and the nearest zero. The second comes from the lengths of the sums in the approximate functional equation.

\begin{theorem}[Large and small values]\label{both}
Fix an integer $k\ge3$. Let $d\in\{k,2k\}$, allowing also $d=\odd$ when $k$ is even. Assume $\mathrm H_{k,d}$ and $\mathrm D_{k,d}$.
For each fixed
\[
 0<c<C_{\pm},\qquad 0<\eta<1-c^2/C_{\pm}^2,
\]
there is a constant $C=C(k,c,\eta)>0$ such that, for all sufficiently large $X$ and either sign $\tau$,
\begin{equation}\label{countbound}
 N^\tau_{k,d}(X,c)\ge X\exp\left(-C\frac{\log X}{(\log_2 X)^\eta\log_3 X}\right).
\end{equation}
\end{theorem}

Here and below $k,c,\eta$ are fixed before $X$ tends to infinity. The two signs are counted separately. The bound in \eqref{countbound} is $X^{1-o(1)}$ and does not imply a positive proportion.

The next result uses GRH only in the prime average of Lemma~\ref{prime}.

\begin{theorem}[Large values of prescribed parity]\label{main}
Fix an integer $k\ge3$ and assume $\mathrm H_{k,2k}$. Take $d=2k$ or, for even $k$, $d=\odd$. For every fixed $0<c<C_+$ and all sufficiently large $X$,
\begin{equation}\label{extreme}
 \max_{(p,\chi)\in\calF_{k,d}(X)}|\calL_\chi|\ge e^{c\Phi(X)}.
\end{equation}
For each fixed $0<\eta<1-c^2/C_+^2$ there is a constant $C=C(k,c,\eta)>0$ such that
\begin{equation}\label{number}
 N^+_{k,d}(X,c)\ge X\exp\left(-C\frac{\log X}{(\log_2 X)^\eta\log_3 X}\right).
\end{equation}
\end{theorem}

For each admissible parity, the additional hypothesis $\mathrm D_{k,d}$ gives the stronger bound of Theorem~\ref{both}, since $C_{\pm}>C_+$. The second proof gives the weighted second moment \eqref{central} without estimating the zeros of individual $L(s,\chi)$.

\subsection{The hypotheses in the cubic and quartic families}
\begin{corollary}[Cubic and quartic conductors]\label{concrete}
Let $k=3$ or $4$ and let $K=\Q(\sqrt{-3})$ or $\Q(i)$, respectively. Assume GRH for all finite-order Hecke $L$-functions over $K$, including the trivial character. Put
\[
 M_k(X)=\max_{(p,\chi)\in\calF_{k,k}(X)}|\calL_\chi|,
 \qquad m_k(X)=\min_{\substack{(p,\chi)\in\calF_{k,k}(X)\\\calL_\chi\ne0}}|\calL_\chi|.
\]
Then $m_k(X)$ is defined for all sufficiently large $X$, and
\begin{equation}\label{extrema}
 \liminf_{X\to\infty}
 \frac{\min\{\log M_k(X),-\log m_k(X)\}}{\Phi(X)}
 \ge C_{\pm}.
\end{equation}
For $d=k$ the bound \eqref{countbound} holds in the range of Theorem~\ref{both}. For $k=4$ the same count holds separately for $p\equiv1\pmod8$ and for $p\equiv5\pmod8$, for each sign.
\end{corollary}

\begin{proof}
We have $K=K_k$, so $\mathrm H_{k,k}$ is immediate. To deduce the Dirichlet input, take $F=K\Q(\zeta_p)$ for any prime $p$. Both $F/K$ and $F/\Q$ are abelian. Artin factorization and abelian reciprocity give
\[
 \zeta_F(s)=\prod_{\psi\in\widehat{\operatorname{Gal}(F/K)}}L_K(s,\psi)
           =\prod_{\xi\in\widehat{\operatorname{Gal}(F/\Q)}}L_{\Q}(s,\xi).
\]
The first product puts every zero of $\zeta_F$ in the open critical strip on the critical line. Every character modulo $p$ lifts along the restriction to $\Q(\zeta_p)$, so its primitive $L$-function occurs in the second product. No factor has a pole in the open strip. This proves $\mathrm D_{k,k}$ and hence the required hypothesis for each parity.

Both parity restrictions for $k=4$ use $\mathrm H_{4,8}$. For every positive integer $n$ the field
\[
 E=K_8(\sqrt[4]{n})=\Q(i)(\sqrt[4]{4},\sqrt[4]{n})
\]
is abelian over $\Q(i)$, since $\mu_4\subset\Q(i)$. Factoring $\zeta_E$ first over $\Q(i)$ and then over $K_8$ gives the assertion by the same argument.

Apply Theorem~\ref{both} for the two signs, with any fixed $0<c<C_{\pm}$ and an admissible $\eta$. The lower bound for the negative sign ensures that $m_k(X)$ exists. Taking the supremum over $c$ after the lower limit proves \eqref{extrema}.
\end{proof}

The first product uses the full Hecke hypothesis of Corollary~\ref{concrete}. For instance, take $p>2k$ with $p\equiv1\bmod k$. Since $K\cap\Q(\zeta_p)=\Q$, an order-$k$ character from $\Q(\zeta_p)$ retains order $k$ over $K$. Complex conjugation acts trivially on its cyclic quotient, since $F/\Q$ is abelian. On a Kummer group in $\mathrm H_{k,k}$ it acts by inversion, since $\sqrt[k]{n}$ can be chosen real. The two actions differ for $k>2$.

\subsection{Dedekind zeta functions}
We isolate the consequence of the statement in \cite{ERH}. See Banks \cite{Banks} for the Dirichlet case and Sutherland \cite{Suth} for the checks of the formal statements at revision \texttt{0a7d702ba75d}.

\begin{corollary}\label{external}
Suppose that, for every number field $F$, each zero of $\zeta_F(s)$ in $0<\Re s<1$ has real part $1/2$. Then \eqref{countbound} holds for each fixed $k\ge3$, each family in Theorem~\ref{both} and either sign throughout its stated range. In particular \eqref{extrema} holds for $k=3,4$.
\end{corollary}
\begin{proof}
For $j=k,2k$, abelian factorization over $K_j$ of the zeta function of $K_j(\sqrt[k]{n})$ gives $\mathrm H_{k,j}$. This includes the prime-average hypothesis for the odd family when $k$ is even. Factoring the zeta function of $\Q(\zeta_p)$ over $\Q$ gives the individual hypotheses for every family. Apply Theorem~\ref{both} and take lower limits as in Corollary~\ref{concrete}.
\end{proof}

\subsection{Earlier work}
Soundararajan \cite{SoundRes} introduced the resonance method for the Riemann zeta function and central values of quadratic Dirichlet $L$-functions. Bondarenko and Seip \cite{BS} obtained the factor $\sqrt{\log_3 X}$ in the zeta problem using sparse Dirichlet polynomials. For the sharp asymptotic of the relevant G\'al sum see de la Bret\`eche and Tenenbaum \cite{BT}. Darbar and Maiti \cite{DM} used long resonance in the quadratic family under GRH. For fixed-order characters in the range $1/2<\sigma\le1$, see Lamzouri \cite{Lam}.

For the two families in Corollary~\ref{concrete}, Gao and Zhao \cite[Theorem~1.1, (1.2)--(1.3)]{GZ} proved under GRH that
\[
 \log M_k(X)\ge (a_k+o(1))\sqrt{\log X}\,\frac{\log_3 X}{\log_2 X},
 \qquad a_3=\frac{\sqrt2}{\pi},\qquad a_4=\frac{\sqrt{3/2}}{\pi}.
\]
Their displayed maxima use $\chi^k=\chi_0$. The restriction to exact order follows from the starred sums in their proof. In the cubic case the principal character is excluded. In the quartic case both $\chi$ and $\chi^2$ are required to be primitive, which also excludes order two. See \cite[Lemmas~2.2 and~2.8, (2.10)--(2.11), \S3.7]{GZ}.

For comparison, Corollary~\ref{concrete} gives, under the Hecke hypothesis stated there,
\[
 \min\{\log M_k(X),-\log m_k(X)\}\ge (C_{\pm}-o(1))\Phi(X),\qquad
 \frac{\Phi(X)}{\sqrt{\log X}\,\log_3 X/\log_2 X}
 =\sqrt{\frac{\log_2 X}{\log_3 X}} .
\]
For each $0<c<C_{\pm}$ the bound \eqref{countbound} holds for the two tails separately. In particular the small values counted here are nonzero.

The difference in scale is related to the treatment of the root number. The twisted Gauss sum estimates of Gao and Zhao \cite[(3.13), (3.29)]{GZ} introduce factors $(nm^2)^{1/5+\e}$ and $(mn^3)^{1/8+\e}$ in the resonator indices. The proof of Theorem~\ref{both} recovers $\log|\calL_\chi|$ from a prime sum, while the proof of Theorem~\ref{main} combines identities with the same root number. In both arguments the error in Lemma~\ref{prime} depends only logarithmically on the indices.

At a fixed prime modulus $q$, Dong and Zhao \cite[Theorem~1.1 with $\ell=0$]{DZ} prove unconditionally that the maximum of $\Re L(1/2,\chi)$ over all even primitive characters is $\gg_c(\log q)^{1/2}e^{c\Phi(q)}$ for each fixed $0<c<1$. Here the order can vary.

Dong, Wang, Zhang and Zhao \cite{DWZZ} study small nonzero central values for quadratic characters of conductor $8p$ and for primitive characters of each parity at a fixed prime modulus. For almost all prime moduli $q$ they find $q^{1-o(1)}$ characters of each parity with $0<|\calL_\chi|<e^{-c\Phi(q)}$ for fixed $0<c<1$. The signed rational indices, the cap on the number of primes per block and the omission of the first blocks in our construction come from \cite[\S\S2.1--2.4, especially (2.2)]{DWZZ}. Their counts over all orders at a given modulus do not imply a count for any fixed order.

For $d=k,2k$, averaging over the conductor replaces equality of rational indices by a $k$th-power condition in $K_d$. For the odd family the main term is a signed combination of these two conditions. Away from $2k$ all three tests agree. In particular two distinct products of signed indices can agree after reduction modulo $k$ at each prime. We retain these coincidences in the moment estimates. The local mean has a quadratic correction for $k=3$. To treat the lower tail we also need a zero-free interval under the very weight that makes the prime sum negative.

\subsection{The two signs and the zeros near the center}
A ratio of two squarefree numbers in lowest terms has local exponents $-1,0,1$. In Section~\ref{resonator} we represent $-1$ by $k-1$ and use both nonzero exponents with equal coefficients. Before the block restrictions the local factor is
\[
 1+r_\ell\big(\chi(\ell)+\ol{\chi(\ell)}\big).
\]
At fixed quadratic cost the two frequencies increase the leading bias of the real part of a prime sum by a factor $\sqrt2$. Omitting the first blocks limits the number of coordinates in a monomial. The fourth moment bound in Lemma~\ref{signfourth} converts this restriction into the exponent $\eta$ in \eqref{countbound}.

A large prime sum alone gives no control over a zero exceptionally close to the center. For connections between central values and low-lying zeros see Radziwi\l\l{} and Soundararajan \cite{RS} and Lesesvre and Suriajaya \cite{LS}. We seek a gap of length $\asymp1/\log X$ for a set of positive probability under the same weight.

Write $\HH=\log X$, $t_\gamma=\gamma\HH/(2\pi)$ and $S_v(t)=\sin(\pi vt)/(\pi vt)$, with $S_v(0)=1$. For the block resonator of Section~\ref{blocksub}, \eqref{rbounds} and Mertens' estimate imply \eqref{primesmall}. Hence Proposition~\ref{mixed} gives $\Ew\sum_\gamma S_a(t_\gamma)^2=1/a+o(1)$ for $0<a<1-2\delta$. Since $1/a>1$, this first moment alone does not rule out a central zero for every character in the family. Following the idea of a character-dependent square used by O'Neill, Kirkby, Astra and Fable \cite{OK} for quadratic characters, we consider
\[
 \sum_\gamma\left(U(t_\gamma)-\sum_{j=1}^m\lambda_jG_j(\chi)S_{b_j}(t_\gamma)\right)^2 .
\]
Here the $G_j$ are centered statistics of zeros in disjoint Fourier bands. In \eqref{profileU} we perturb the rectangular Fourier transform of $S_a$ by Legendre polynomials of degrees two and four. By orthogonality, the cost in $\int U^2$ is quadratic in their coefficients, whereas the cross terms vary to first order. With $t=2x-1$ put
\[
 L(x)=1+\beta xt+\frac{\omega}{4}x(7t^3-3t).
\]
Section~\ref{gapsection} gives the sufficient condition
\begin{equation}\label{criterion}
 \frac12\int_0^1 xL(x)^2\frac{a(1-x)}{1-a+ax}\,dx
   >\frac{1+\beta^2/5+\omega^2/9}{a}-1 .
\end{equation}
We verify \eqref{criterion} for $a=0.8699105$, $\beta=23/1250$ and $\omega=27/10000$. At this value of $a$ no real $\beta$ satisfies \eqref{criterion} with $\omega=0$. The choice of $b_j$ in \eqref{bands} keeps the total support radius at most $a$. Thus \eqref{transferformula} saves a power of $X$ when $2\delta+a<1$. The absolute bias coefficient can approach $\sqrt{2\delta(1-\eta)}$, giving the threshold $\sqrt{(1-a)(1-\eta)}=C_{\pm}\sqrt{1-\eta}$. All parameters are fixed before $X$ tends to infinity.

\subsection{The common root number}
Sections~\ref{galsec}--\ref{largeend} prove Theorem~\ref{main}. In the odd family the prime average gives a signed diagonal $\gal_{\rm odd}$. Proposition~\ref{sharpodd} compares it with the G\'al sum for nonnegative weights. We impose a condition only at the primes carrying a negative sign in Section~\ref{localprod}. In the first comparison the valuations at each such prime agree modulo $k$ throughout the support. At order four the prime $2$ contributes $1/3$, while the other primes contribute at least $3/2$ times the G\'al sum for the sets in Lemma~\ref{set}. The resulting factor $1/2$ is the smallest over all even orders. Among even $k\ge6$ the minimum is $211288/252215$, attained only at $k=12$.

We also determine the best factor when the valuations at each of these primes range over a prescribed interval of at most $k/2+1$ consecutive residues modulo $k$. In particular, for arbitrary squarefree indices the sharp quartic factor is $1-1/\sqrt2$. Among even orders $k\ge6$ the squarefree factor is smallest at order six. For a fixed even order, unrestricted exponents allow a nonzero nonnegative weight with vanishing signed diagonal if and only if at least one prime carries a negative sign.

Write $S_{\rm gcd}$ for the left side of \eqref{gcd}. For the full blocks of Lemma~\ref{set} with equal weights, we interpolate between the local matrices of the two sums. Two exchanges show that pairs of exponents differing by two account for both terms below. For $k=4$ and $J_*=\lceil(\log_2 N)^\eta\rceil$ we obtain
\[
 \frac{\gal_{\rm odd}}{S_{\rm gcd}}-\frac12
 =\frac{Au\log u}{2(u-1)^2}\,
       \frac{u^{-J_*}}{J_*^2\log_2 N\log_3 N}
       \left(1-\frac{2}{(u-1)J_*}+O(J_*^{-2}+1/\log_2 N)\right).
\]
Here $u>1$ is the ratio of successive block endpoints and $A$ determines the number of changed exponents. The remainder in parentheses is eventually positive and has the indicated order. The contributions of $J_*^{-2}$ and $1/\log_2 N$ are comparable at $\eta=1/2$. Rounding the first block affects both the leading factor and the next term. For nonnegative weights $a$ on the product, let $H(a)$ be the logarithm of the ratio of the maximum weight to the mean, with zeros included in the mean. Proposition~\ref{sharpodd}\,\textup{(iv)} determines how large $H(a)$ can be while preserving, uniformly, the leading term, the second term and the asymptotic for the remainder. For instance, write
\[
 \Lambda_{J_*}\asymp\frac{1}{J_*}\sqrt{\frac{\log N}{\log_2 N\log_3 N}},
 \qquad h_{J_*}\asymp\frac{\log N}{J_*^2\log_3 N}
\]
for the scales defined in Proposition~\ref{sharpodd} and Lemma~\ref{set}. The leading term persists for $H(a)=o(\Lambda_{J_*})$. Its coefficient can decrease by a fixed amount when $H(a)\asymp\Lambda_{J_*}$, whereas an increase by a fixed amount first becomes possible at $H(a)\asymp h_{J_*}$. Both phenomena occur for indicators of subsets and for strictly positive weights.

The proof of Theorem~\ref{main} uses only a constant lower bound for $\gal/S_{\rm gcd}$. Normalizing by the full diagonal gives the same quadratic form for both parities. Put $M=6363/5000=1.2726$. We take a small fixed $s>0$ and set
\begin{equation}\label{scale}
 R_*=3+4M-s,\qquad Y=X^{1/R_*},\qquad
 0<\theta<\frac{1-s}{2R_*}.
\end{equation}
Write $B_r$ for a smoothed sum of $\chi(n)/\sqrt n$ of length $Y^r$, and $A_r$ for the complementary sum of length $p/Y^r$. In the identity
\[
 \calL_\chi=A_r+\eps_\chi\ol{B_r}
\]
the same root number occurs at every cutoff. Our test is a sum $H=\sum_i c_i(\chi)B_{r_i}$. Put $J=B_s\sum_i c_i(\chi)$. Writing $\E_W F=\E_X(WF)$ for the averages of Sections~\ref{averages} and~\ref{galsec}, we have
\begin{equation}\label{rootid}
 \mathcal A:=\sum_i\E_W[A_{r_i}\ol{c_i(\chi)B_s}]
 =\E_W[\calL_\chi\ol J]-\E_W[\eps_\chi\ol{B_s H}].
\end{equation}
The main task is to make $2\Re\mathcal A$ larger than $\E_W(|H|^2+|B_s|^2)$ by a fixed multiple of the scale $S$ defined in Section~\ref{kersec}. Then $|\E_W[\calL_\chi\ol J]|\gg S$.

The coefficients involve products of $\chi(\ell)$ and $\ol{\chi(\ell)}$ over disjoint sets of auxiliary primes. For every product we include its subproducts with alternating signs and adjusted cutoffs. In the limiting quadratic form, the sets of conjugated factors must agree. We sum over these sets by a Laplace transform. On the other side we use up to four unconjugated factors and keep the full range of their product. We add twelve differences of successive cutoffs. Each difference leaves $J$ and the mixed main term unchanged. The twelve differences are mutually orthogonal in the limiting quadratic form. For the coefficients of Section~\ref{secform} they raise the integral in \eqref{strict} from below $0.99969$ to above $1.00000168$. The threshold as $s\downarrow0$ is one.

The two errors governing the choice of $Y$ have the same size because
\[
 \sqrt X\,Y^{(s-1)/2}=Y^{1+2M}.
\]
Thus $\theta$ can approach $1/(6+8M)=625/10113$ as $s\downarrow0$. By the G\'al sum in \eqref{gcd}, the limiting coefficient is $1/\sqrt{3+4M}=C_+$. Appendix~\ref{oldcorr} gives a simpler test with limiting coefficient $\sqrt{7/87}$ and an explicit lower bound for the weighted second moment.

\section{Prime averages and random moments}\label{averages}
\subsection{A common prime average}
Choose a nonnegative $w\in C_c^\infty((1,2))$ with $\int w=1$. For each family of Theorem~\ref{both} define
\[
 \E_X^{(d)} F=\frac{e_d}{X}\sum_{(p,\chi)\in\calF_{k,d}(X)}
                 (\log p)\,w(p/X)F(p,\chi),
 \qquad
 e_d=\begin{cases}
  \varphi(d)/\varphi(k)&(d=k,2k),\\
  2&(d=\odd).
 \end{cases}
\]
We write $\E_X$ when $d$ is fixed. For $x\in\Q_{>0}$ set
\[
 \mathcal D_d(x)=\ind_{\{x\in K_d^{\times k}\}}\quad(d=k,2k),\qquad
 \mathcal D_{\odd}(x)=2\mathcal D_k(x)-\mathcal D_{2k}(x)\quad(2\mid k).
\]
For even $k$, $e_k=1$ and $e_{2k}=2$. The difference
\[
 \E_X^{(\odd)}=2\E_X^{(k)}-\E_X^{(2k)}
\]
is a positive average supported precisely on the odd family wherever $w(p/X)>0$. Its diagonal can have either sign. For example, when $k=4$, $\sqrt2$ belongs to $K_8$ but not $K_4$, so $\mathcal D_8(4)=1$ and $\mathcal D_{\odd}(4)=-1$.

\begin{lemma}\label{prime}
Assume $\mathrm H_{k,d}$. For positive integers $m,n$, we have
\begin{equation}\label{primeeq}
 \E_X\big[\chi(m)\ol{\chi(n)}\big]
 =\mathcal D_d(m/n)+O_{k,w}\big(X^{-1/2}\log^2(2Xmn)\big).
\end{equation}
More generally, if $f\in C^4[1,2]$ and $\|f\|_{C^4}=\max_{0\le j\le4}\|f^{(j)}\|_\infty$, then
\[
 \E_X[f(p/X)\chi(m)\ol{\chi(n)}]
 =\mathcal D_d(m/n)\int_1^2 w(t)f(t)\,dt
 +O_{k,w}\!\left(\|f\|_{C^4}X^{-1/2}\log^2(2Xmn)\right).
\]
\end{lemma}
\begin{proof}
First take $d=k$ or $2k$ and write $K=K_d$. A prime $p\nmid 2k$ admits a degree-one prime $\pp$ above it precisely when $p\equiv1\bmod d$, in which case it splits completely. On rational integers the symbol $(\cdot/\pp)_k$ has exact order $k$ by cyclicity of $\mathbb F_p^\times$. Since $(m/\sigma\pp)_k=\sigma((m/\pp)_k)$ and $(\ZZ/d\ZZ)^\times\to(\ZZ/k\ZZ)^\times$ is onto, each character of order $k$ occurs $e_d$ times.

Put $r=mn^{k-1}$, $\alpha=\sqrt[k]r$, $E=K(\alpha)$ and $G=\operatorname{Gal}(E/K)$. Since $\mu_k\subset K$, the extension $E/K$ is Galois and $\psi(g)=g(\alpha)/\alpha$ embeds $G$ into $\mu_k$. As $r=(m/n)n^k$, $\psi$ is trivial precisely when $\mathcal D_d(m/n)=1$, and $\psi(\operatorname{Frob}_{\pp})=(r/\pp)_k$ away from $kr$, using arithmetic Frobenius. At degree-one primes the symbol equals $\chi(m)\ol{\chi(n)}$ for the corresponding $\chi$. Every character of $G$ is a power $\psi^j$, attached to $\alpha^j=\sqrt[k]{r^j}$ with $\alpha$ chosen positive. Thus the abelian factorization of $\zeta_E$ and $\mathrm H_{k,d}$ give GRH for $\zeta_E$. Also $[E:\Q]\ll_k1$ and $\log|D_E|\ll_k\log(2r)$ for the absolute discriminant. Indeed, if $P$ is the minimal polynomial of $\alpha$ over $K$, then $P\mid x^k-r$ in $\mathcal O_K[x]$, so $\mathfrak d_{E/K}\mid(\operatorname{disc}P)\mid(k^kr^{k-1})$.

We omit the primes above $kr$. There are $O_k(\log(2kr))$ such prime ideals and the powers of each contribute at most $\log t$ up to norm $t$. This also bounds the cost of removing ramified terms. Apply the Chebotarev estimate of Greni\'e and Molteni \cite[Theorem~1.1, (1.5)]{GM} to each singleton class $\{g\}$, multiply by $\psi(g)$ and sum over $G$. By orthogonality,
\[
 \sum_{\substack{(\pp,kr)=1,\ j\ge1\\(\mathrm N\pp)^j\le t}}
 \psi(\operatorname{Frob}_{\pp})^j\log\mathrm N\pp
 =t\mathcal D_d(m/n)+O_k(\sqrt t\log^2(2tr)).
\]
At conductors dividing $mn$ the twist is zero. Thus the restriction to primes coprime to $kr$ is consistent with the original average for $X>k$. For $X\le t\le2X$, removing higher powers and primes of residue degree at least two costs $O_k(\sqrt X\log^2 X)$. Partial summation against $wf$ at scale $X$ and division by $X$ give the assertion, since $\|(wf)'\|_1\ll_w\|f\|_{C^4}$. See also \cite[Lemma~2.8]{GZ} for $k=3$.

For the odd family, put $E_j=K_j(\sqrt[k]{n})$ for $j=k,2k$. By abelian factorization, $\mathrm H_{k,2k}$ gives GRH for $\zeta_{E_{2k}}$. Since $E_{2k}=E_kK_{2k}$, the extension $E_{2k}/E_k$ has degree at most two. If it is quadratic, then
\[
 \zeta_{E_{2k}}(s)=\zeta_{E_k}(s)L_{E_k}(s,\xi),
\]
where $\xi$ is the associated nontrivial quadratic Hecke character. Its $L$-function is holomorphic in the open critical strip, so every zero of $\zeta_{E_k}$ there is also a zero of $\zeta_{E_{2k}}$. This is immediate when $E_k=E_{2k}$. Factoring $\zeta_{E_k}$ over $K_k$ now gives $\mathrm H_{k,k}$, since none of the factors has a pole in the strip. Applying the two prime estimates to $2\E_X^{(k)}-\E_X^{(2k)}$ proves the assertion.
\end{proof}

\noindent\emph{A direct test for parity.}
Suppose that $k$ is even and that $\sqrt q\in K_{2k}\setminus K_k$ for some prime $q\mid 2k$. Put $a=q^{k/2}$. For $p\equiv1\bmod k$ in our range, $\chi(a)=\big(\frac{q}{p}\big)$ since $\chi^{k/2}$ is the quadratic character. The Frobenius of $p$ in $K_{2k}$ fixes $K_k$ and acts on $\sqrt q$ by $\big(\frac{q}{p}\big)$. As $K_{2k}=K_k(\sqrt q)$, this sign is $\chi(-1)$. Consequently
\[
 \E_X^{(\odd)}F=\E_X^{(k)}[(1-\chi(a))F],
 \qquad \mathcal D_{\odd}(x)=\mathcal D_k(x)-\mathcal D_k(ax).
\]
Indeed, if $\alpha^k=x$ in $K_{2k}$, the nontrivial automorphism over $K_k$ sends $\alpha$ to $\pm\alpha$ since it fixes $\mu_k$ and has order two. Exactly one of $\alpha,\sqrt q\,\alpha$ belongs to $K_k$. If $x$ has no $k$th root in $K_{2k}$, neither does $ax$. Thus $\mathcal D_{2k}(x)=\mathcal D_k(x)+\mathcal D_k(ax)$. Applying Lemma~\ref{prime} for $d=k$ with $m$ and $am$ now gives the odd average directly. For $k=4$ take $q=2$. The weight $1-\chi(4)$ is $2$ for $p\equiv5\bmod8$ and $0$ for $p\equiv1\bmod8$.

For these $k$ the hypotheses $\mathrm H_{k,k}$ and $\mathrm H_{k,2k}$ are equivalent. To prove the converse, write $E_{2k}=K_k(\sqrt[k]{a},\sqrt[k]{n})$ for $n\ge1$. The two Kummer characters separate the elements of $\operatorname{Gal}(E_{2k}/K_k)$, so they generate its character group by finite abelian duality. The product of their $u$th and $v$th powers is the character attached to $\sqrt[k]{a^u n^v}$, with $0\le u,v<k$. Hence $\mathrm H_{k,k}$ gives GRH for $\zeta_{E_{2k}}$ and, by factorization over $K_{2k}$, gives $\mathrm H_{k,2k}$. Section~\ref{localprod} determines when such a prime $q$ exists.

\subsection{Independent roots of unity and a fourth moment inequality}
For primes $\ell\nmid 2k$ let $z_\ell$ be independent uniform $k$th roots of unity. Set $z_\ell=1$ at primes dividing $2k$, extend completely multiplicatively to $z(n)$, and write $\E$ for expectation. If $(mn,2k)=1$, then
\begin{equation}\label{randomdiag}
 \mathcal D_d(m/n)=\E[z(m)\ol{z(n)}]
 =\ind_{\{m/n\in\Q^{\times k}\}}.
\end{equation}
Indeed, each prime outside $2k$ is unramified in both cyclotomic fields. Its valuation on a rational number which is a $k$th power in either field must be divisible by $k$. For $(mn,2k)=1$ these conditions already imply $m/n\in\Q^{\times k}$, so the assertion follows also for $d=\odd$. For arbitrary $m,n$ we have
\[
 |\mathcal D_d(m/n)|\le\E[z(m)\ol{z(n)}],
\]
since $\mathcal D_k\le\mathcal D_{2k}$ and hence $|\mathcal D_{\odd}|=\mathcal D_{2k}$ for even $k$. We use this majorant for error estimates and keep the sign in the main term.

\begin{lemma}\label{tensorthm}
Let $\mathcal Q$ be a finite set of primes outside $2k$. For $F(z)=\sum_\alpha c_\alpha z^\alpha$, where $\alpha\in(\ZZ/k\ZZ)^{\mathcal Q}$, we have
\begin{equation}\label{tensor}
 \big(\E |F|^4\big)^{1/2}
       \le \sum_\alpha (k+3)^{|\operatorname{supp}\alpha|}|c_\alpha|^2 .
\end{equation}
\end{lemma}
\begin{proof}
For one coordinate write $F=A+B$, where $A$ is constant, $\E B=0$ and $V_1=\E|B|^2$. Cauchy--Schwarz gives $|B|\le\sqrt{(k-1)V_1}$. On expanding, we obtain
\[
 \E|A+B|^4
 \le |A|^4+6|A|^2 V_1+4\sqrt{k-1}|A|V_1^{3/2}+(k-1)V_1^2
 \le \big(|A|^2+(k+3)V_1\big)^2,
\]
where the cubic term in $V_1^{1/2}$ is bounded by $2|A|^2V_1+2(k-1)V_1^2$.
Now write $F=\sum_{r=0}^{k-1}z_q^r F_r$ and condition on the remaining variables. Taking the $L^2$ norm in those variables of the bound for $(\E_{z_q}|F|^4)^{1/2}$ gives
\[
  (\E|F|^4)^{1/2}
  \le (\E|F_0|^4)^{1/2}+(k+3)\sum_{r=1}^{k-1}(\E|F_r|^4)^{1/2}
\]
by the triangle inequality. Induction proves \eqref{tensor}.

\end{proof}

We use \eqref{tensor} in Section~\ref{moments}, for the fourth moment in Theorem~\ref{both} and twice for the eighth moment in Theorem~\ref{main}.

\section{A resonator for both signs}\label{resonator}
We now prove Theorem~\ref{both}. Fix one of the families in that theorem and assume $\mathrm H_{k,d}$ and $\mathrm D_{k,d}$ through Section~\ref{finish}. We use the average $\E_X$ of Section~\ref{averages} for this $d$ and write $p_\chi=p$. Let $\HH=\log X$.

\subsection{Transfer to independent roots of unity}
Fix $0<\delta<1/2$. Suppose that the elements of $\calM$ have prime factors $\ell<X$ with $\ell\nmid 2k$ and distinct exponent vectors modulo $k$, and that
\begin{equation}\label{size}
 |\calM|\le X^\delta,\qquad
 \max_{m\in\calM}\log m\ll_k\HH\log\HH .
\end{equation}
For coefficients $r(m)$ put
\[
 R_\chi=\sum_{m\in\calM}r(m)\chi(m),\qquad
 R_z=\sum_{m\in\calM}r(m)z(m),\qquad D=\sum_{m\in\calM}|r(m)|^2>0.
\]
By \eqref{randomdiag}, $\E|R_z|^2=D$. Define
\begin{equation}\label{prob}
 \Ew F=\frac{\E_X(|R_\chi|^2F)}{\E_X(|R_\chi|^2)},\qquad
 \ER F=\frac{\E(|R_z|^2F)}{D}.
\end{equation}
The first denominator is positive for large $X$ by the next lemma. Write $\Pw$ for the corresponding probability on $\calF_{k,d}(X)$.

\begin{lemma}\label{prodtransfer}
Under \eqref{size} and the preceding restrictions,
\begin{equation}\label{signmass}
 \E_X(|R_\chi|^2)=D\big(1+O(X^{-1/2+\delta+o(1)})\big).
\end{equation}
For fixed $h\ge1$ and $0\le s_j<1$, $1\le j\le h$, let
\[
 P_j(\chi)=\sum_{\substack{n\le X^{s_j}\\(n,2k)=1}}
 (\alpha_{j,n}\chi(n)+\beta_{j,n}\ol{\chi(n)}),\qquad
 \sum_n(|\alpha_{j,n}|+|\beta_{j,n}|)\le X^{s_j/2+o(1)}.
\]
Define $P_j(z)$ by the same formula. Then
\begin{equation}\label{transferformula}
 \Ew\prod_{j=1}^h P_j(\chi)=\ER\prod_{j=1}^hP_j(z)
    +O\left(X^{-1/2+\delta+\frac12\sum_j s_j+o(1)}\right).
\end{equation}
\end{lemma}
\begin{proof}
Each term of $|R_\chi|^2\prod_jP_j(\chi)$ involves a twist $\chi(m)\ol{\chi(n)}$ with $(mn,2k)=1$ and $\log(mn)\ll_k\HH\log\HH+\HH\sum_j s_j$. All its prime factors are below $X$. By \eqref{primeeq} and \eqref{randomdiag} the main terms give the corresponding random expectation. The error after division by $D$ is bounded by
\[
 X^{-1/2+o(1)}
 \frac{(\sum_{m\in\calM}|r(m)|)^2}{D}
 \prod_{j=1}^h\sum_n(|\alpha_{j,n}|+|\beta_{j,n}|).
\]
Cauchy--Schwarz bounds the fraction by $|\calM|$. Taking the empty product gives \eqref{signmass}. Dividing by the mass adds an error of the same order since the coefficient norms bound the product pointwise.
\end{proof}

\subsection{Prime blocks and the two frequencies}\label{blocksub}
We adapt the blocks of \cite[(2.2)]{DWZZ}. The factor $1/\sqrt2$ in the coefficients below compensates for the two nonzero local exponents. The upper cutoff $B^\kappa$ keeps all resonator primes small enough for \eqref{smallprimes}. Choose
\begin{equation}\label{par}
 a=0.8699105,\qquad 0<\delta<\frac{1-a}2,\qquad 0\le\eta<\kappa<1,\qquad
 0<\alpha<1,\qquad\tau\in\{+1,-1\}.
\end{equation}
Here $a=8699105/10^7$ bounds the total Fourier support in the gap argument. We allow $\eta=0$ for the comparison in Remark~\ref{singlefreq}. Set
\[
 A=\frac{\delta\HH}{1-\eta},\quad B=\log A,\quad C=\log B,\quad
 \mathcal J=\{j\in\Z:\ B^\eta\le j\le B^\kappa\}.
\]
For $j\in\mathcal J$ put
\begin{equation}\label{blocks}
 \cP_j=\{\ell\ \text{prime}:e^jAB<\ell\le e^{j+1}AB\},\quad
 d_j=\left\lfloor\frac{A}{Cj^2}\right\rfloor,\quad
 r_\ell=\frac{\tau\alpha}{j\sqrt\ell}\sqrt{\frac{AB}{2C}}\quad(\ell\in\cP_j).
\end{equation}
Let $\cP=\bigcup_{j\in\mathcal J}\cP_j$. Take
\[
 m=\prod_{\ell\in\cP}\ell^{e_\ell},\qquad
 e_\ell\in\{0,1,k-1\},\qquad
 \#\{\ell\in\cP_j:e_\ell\ne0\}\le d_j \quad(j\in\mathcal J)
\]
and put $r(m)=\prod_{e_\ell\ne0}r_\ell$. The set $\calM$ consists of all these integers, including $1$. The three residues are distinct since $k\ge3$. The two nonzero choices contribute $\chi(\ell)$ and $\ol{\chi(\ell)}$ with the same coefficient.

\begin{lemma}\label{card}
The set $\calM$ satisfies \eqref{size}. With
$c_*=\alpha(\kappa-\eta)\sqrt{2\delta/(1-\eta)}$, we have
\begin{align}
 \max\cP&\le\HH^{1+o(1)},\qquad
 \max_{\ell\in\cP}|r_\ell|\ll C^{-1/2},\qquad
 \sum_{\ell\in\cP}r_\ell^2\ll\frac{A}{CB^\eta},\label{rbounds}\\
 \sum_{\ell\in\cP}\frac{2r_\ell}{\sqrt\ell}
    &=(\tau c_*+o(1))\Phi(X).\label{shift}
\end{align}
\end{lemma}
\begin{proof}
Uniformly on these blocks $\log\ell=B+O(\log B+B^\kappa)\sim B$. The prime number theorem and partial summation give
\begin{equation}\label{blockpnt}
 |\cP_j|\asymp e^j A,\qquad
 \sum_{\ell\in\cP_j}\frac1\ell=\frac{1+o(1)}{B},\qquad
 \sum_{\ell\in\cP_j}2r_\ell^2=(\alpha^2+o(1))\frac{A}{Cj^2}.
\end{equation}
Since $\sum_{j\in\mathcal J}j^{-2}\ll B^{-\eta}$ and
$\sum_{j\in\mathcal J}j^{-1}=(\kappa-\eta)C+O(1)$, we obtain \eqref{rbounds} and
\[
 \sum_{\ell\in\cP}\frac{2r_\ell}{\sqrt\ell}
 =(\tau\alpha+o(1))\sqrt{\frac{2A}{BC}}\sum_{j\in\mathcal J}\frac1j
 =(\tau c_*+o(1))\Phi(X).
\]
Here $B\sim\log_2 X$ and $C\sim\log_3 X$.

For $1\le b\le n$ we have $\sum_{i\le b}2^i\binom ni\le (2en/b)^b$. Since $d_j\sim A/(Cj^2)$ uniformly and $d_j\le|\cP_j|$ for large $X$,
\begin{align*}
 \log|\calM|&\le\sum_{j\in\mathcal J}d_j\log\frac{2e|\cP_j|}{d_j}
 \le\frac AC\sum_{j\in\mathcal J}
       \frac{j+2\log j+\log C+O(1)}{j^2}\\
 &= (\kappa-\eta+o(1))A
 =\left(\frac{\kappa-\eta}{1-\eta}+o(1)\right)\delta\HH .
\end{align*}
The last coefficient of $\delta\HH$ is strictly less than one for large $X$. Further,
$\log m\ll_k B\sum_{j\in\mathcal J}d_j\ll_k AB/(CB^\eta)$.
This proves \eqref{size}. We record for later use that every frequency of $R_z$ involves at most
\begin{equation}\label{deg2}
 J_1=\sum_{j\in\mathcal J}d_j\ll\frac{\HH}{(\log_2 X)^\eta\log_3 X}
\end{equation}
coordinates.
\end{proof}

\subsection{Removing the block cutoffs}
Consider the full finite product
\[
 R_\infty=\prod_{\ell\in\cP}(1+r_\ell(z_\ell+\ol{z_\ell})),\qquad
 D_\infty=\E|R_\infty|^2=\prod_{\ell\in\cP}(1+2r_\ell^2),\qquad
 \Es F=\frac{\E(|R_\infty|^2F)}{D_\infty}.
\]
The coordinates are independent under $\Es$. On $\cP$ the local mean is
\begin{equation}\label{biasedmean}
 \Es z_\ell=\frac{2r_\ell+\ind_{\{k=3\}}r_\ell^2}{1+2r_\ell^2}.
\end{equation}
Indeed $\E z_\ell=\E z_\ell^2=0$, and $\E z_\ell^3=\ind_{\{k=3\}}$. In the cubic case the quadratic correction has the same sign for both choices of $\tau$.

\begin{lemma}\label{cutoff}
There is a constant $c_\alpha>0$ such that
\begin{equation}\label{tail}
 \xi:=1-D/D_\infty=\frac{\E|R_\infty-R_z|^2}{D_\infty}
 \le |\mathcal J|\exp\left(-c_\alpha\frac{A}{CB^{2\kappa}}\right).
\end{equation}
For every bounded $F$ on the random model,
\begin{equation}\label{tv}
 |\ER F-\Es F|\le(2\sqrt\xi+\xi)\|F\|_\infty .
\end{equation}
\end{lemma}
\begin{proof}
The monomials in $R_\infty$ are orthogonal. Their normalized squared coefficients give a product measure under which $\ell$ is selected with probability $2r_\ell^2/(1+2r_\ell^2)$, the two nonzero frequencies having equal probabilities. Thus $\xi$ is the probability that some block exceeds its cutoff. By \eqref{blockpnt} and \eqref{rbounds}, the expected number selected in the $j$th block is $(\alpha^2+o(1))d_j$ uniformly. Since $\alpha<1$, a Chernoff bound and the union bound give \eqref{tail}. Finally
\[
 \E\big||R_z|^2-|R_\infty|^2\big|
 \le\|R_z-R_\infty\|_2(\|R_z\|_2+\|R_\infty\|_2)
 \le 2D_\infty\sqrt\xi.
\]
Changing the normalization costs at most $\xi\|F\|_\infty$, proving \eqref{tv}.
\end{proof}

\subsection{Concentration of the prime sum}
Set
\begin{equation}\label{Pdef}
 y=X^{1/8},\qquad \sigma_0=\half+\frac1{\HH},\qquad
 P(\chi)=\re\sum_{\substack{\ell\le y,\ \ell\ \mathrm{prime}\\\ell\nmid 2k}}
 \frac{\chi(\ell)}{\ell^{\sigma_0}}\frac{\log(y/\ell)}{\log y}.
\end{equation}
\begin{proposition}\label{concentration}
With the preceding parameters,
\begin{equation}\label{conc}
 \Ew P=(\tau c_*+o(1))\Phi(X),\qquad
 \Var_{\rm res}(P)\ll\log_2 X .
\end{equation}
For each fixed $\e>0$ we have
$\Pw(|P(\chi)/\Phi(X)-\tau c_*|>\e)=o(1)$.
\end{proposition}
\begin{proof}
Split $P(z)$ into the part on $\cP$ and its complement. The first part is bounded by $\HH^{1/2+o(1)}$ in absolute value by \eqref{rbounds}. The right-hand side of \eqref{tail} is smaller than every fixed negative power of $\HH$. Thus \eqref{tv} allows us to evaluate the first two moments of this part under $\Es$ with an error smaller than every fixed negative power of $\HH$. The complementary part is independent of the first under either probability and retains its original distribution. This separation avoids multiplying the cutoff error by a power of $X$.

For $\ell\notin\cP$ with $\ell\nmid 2k$ we have $\Es z_\ell=0$. By \eqref{biasedmean}, the contribution of the remaining primes to the mean equals
\[
 \sum_{\ell\in\cP}
 \frac{2r_\ell+\ind_{\{k=3\}}r_\ell^2}{1+2r_\ell^2}
 \frac{1}{\ell^{\sigma_0}}\frac{\log(y/\ell)}{\log y}
 =(1+o(1))\sum_{\ell\in\cP}\frac{2r_\ell}{\sqrt\ell}.
\]
Indeed $\max |r_\ell|=o(1)$, the $r_\ell$ have the same sign, and $\log\ell=o(\HH)$ uniformly. In particular the cubic correction is $o(\Phi(X))$. Independence gives a variance at most $\sum_{\ell\le y}1/\ell\ll\log_2 X$ under $\Es$, with $\ell$ prime. By Lemma~\ref{prodtransfer} the transfer to $\Ew$ for $P$ and $P^2$ saves a fixed power of $X$ since the total exponents are $1/8$ and $1/4$. This proves \eqref{conc} by \eqref{shift}. The last assertion follows from Chebyshev's inequality.
\end{proof}

\begin{remark}\label{singlefreq}
The gain from the second frequency can be measured at the same local squared coefficient norm. With just $1+\sqrt2\,r_\ell z_\ell$ the local mass is still $1+2r_\ell^2$, but the mean of $z_\ell$ is $\sqrt2\,r_\ell/(1+2r_\ell^2)$. The block tail is identical, and there are fewer monomials. Thus the leading coefficient in \eqref{conc} becomes $c_*/\sqrt2$ in absolute value. With $\eta=0$, $\alpha,\kappa\to1$ and $\delta$ approaching $(1-a)/2$ from below, the single-frequency coefficient approaches $\sqrt{(1-a)/2}=C_{\pm}/\sqrt2$. This change preserves \eqref{size} and the prime range in \eqref{rbounds}. In particular, the contribution in \eqref{smallprimes} remains $o(1)$, so the zero estimates below apply to this choice as well.
\end{remark}

\section{Mixed moments of low-lying zeros}\label{moments}

Under $\mathrm D_{k,d}$, write the nontrivial zeros of $L(s,\chi)$, counted with multiplicity, as $\half+i\gamma$. We do not assume that the ordinates for a fixed character occur in opposite pairs. For real even $f$ let
\[
 \vf(u)=\int_{\R}f(t)e^{-2\pi iut}\dd t,\qquad
 Z_f(\chi)=\sum_\gamma f(t_\gamma),\quad
 t_\gamma=\frac{\gamma\HH}{2\pi},\qquad Z_f^\circ=Z_f-\vf(0).
\]
We call a real even test function $f$ admissible if $f$ is continuous, $f(t)\ll_f(1+t^2)^{-1}$, and $\vf$ is continuous and piecewise smooth with $\supp\vf\subset[-s_f,s_f]$ for some fixed $s_f$. The number $s_f$ is a support radius. It may be any upper bound on the absolute frequencies occurring in $f$. Define
\[
 \VV(f,g)=\int_{\R}|u|\vf(u)\vg(u)\dd u .
\]

We first characterize the sets of primes that preserve the mixed moments for every choice of resonator coefficients. In this section we allow the full range $0<\delta<1/2$ of Lemma~\ref{prodtransfer} and any fixed $0<a<1-2\delta$. We return to \eqref{par} in Section~\ref{gapsection}.

\begin{proposition}\label{mixed}
Assume $\mathrm H_{k,d}$ and $\mathrm D_{k,d}$. For each $X$ let $\cP_X$ be a set of primes $\ell<X$ with $\ell\nmid 2k$. Put $b=\min(a,\delta)$. The condition
\begin{equation}\label{primesmall}
 \sum_{\substack{\ell\in\cP_X\\\ell\le X^b}}\frac{\log\ell}{\ell}=o(\HH)
\end{equation}
is necessary and sufficient for the following assertion.

For every sequence of resonators satisfying the hypotheses of Lemma~\ref{prodtransfer} with all prime divisors of the indices in $\cP_X$, and for all fixed real even admissible tests, we have
\begin{align}
 \Ew Z_f^\circ &=o(1) &&(s_f\le a),\label{m1}\\
 \Ew Z_f^\circ Z_g^\circ &=\VV(f,g)+o(1) &&(s_f+s_g\le a),\label{m2}\\
 \Ew Z_f^\circ Z_g^\circ Z_h^\circ&=o(1)
         &&(s_f+s_g+s_h\le a).\label{m3}
\end{align}
For every such sequence of resonators, even without \eqref{primesmall}, the bound $\Ew|Z_f|^4\ll_{k,a,\delta,f}1$ holds for each fixed admissible $f$ with no restriction on $s_f$.
\end{proposition}

Necessity already follows from requiring \eqref{m1} for every such sequence. For the resonators in \eqref{blocks}, \eqref{rbounds} implies \eqref{primesmall} with $\cP_X=\cP$ by Mertens' estimate. In this application the elementary bound \eqref{smallprimes} below suffices in place of the general argument with entropy.

\subsection{The explicit formula}
Put $\mathfrak a_\chi=(1-\chi(-1))/2$ and $\psi_\Gamma=\Gamma'/\Gamma$. The explicit formula for a primitive Dirichlet character gives
\begin{align}
 Z_f={}&\frac{\log(p_\chi/\pi)}{\HH}\vf(0)
     +\frac1{\HH}\int_{\R} f(t)\re\psi_\Gamma
       \left(\frac{1/2+\mathfrak a_\chi}{2}+\frac{\pi it}{\HH}\right)\dd t
       +Q_f^{\rm all}(\chi),\label{Weil}\\
 Q_f^{\rm all}(\chi)={}&-\frac{2}{\HH}\re\sum_{n\ge2}
    \frac{\Lambda(n)\chi(n)}{\sqrt n}\vf\left(\frac{\log n}{\HH}\right).
       \label{Qdef}
\end{align}
Here $\Lambda$ is the von Mangoldt function. See \cite[Ch.~5]{IK} and the application to Dirichlet families in \cite[\S3]{Goes}. The two prime sums in the explicit formula combine into a real part because $f$ is real and even. The gamma term is $O_f(1/\HH)$ since $\int |f(t)|\log(2+|t|)\dd t<\infty$. Let $Q_f$ be the sum in \eqref{Qdef} restricted to $(n,2k)=1$. The prime powers removed contribute at most
\[
 \frac{2\|\vf\|_\infty}{\HH}\sum_{\ell\mid2k,\ \ell\ \mathrm{prime}}
 \frac{\log\ell}{\sqrt\ell-1}\ll_{k,f}\HH^{-1}.
\]
Since $X<p_\chi\le2X$ we obtain, uniformly in $\chi$,
\begin{equation}\label{zeroQ}
 Z_f^\circ=Q_f(\chi)+O_{k,f}(\HH^{-1}).
\end{equation}
To justify \eqref{Weil} for all the indicated functions, first apply it to $f(t)\phi(\varepsilon t)$, where $\phi$ is real, even and Schwartz with smooth compactly supported Fourier transform and $\phi(0)=1$. For fixed $X$, the prime sums have a common finite range for $0<\varepsilon\le1$. Dominated convergence on the zero side follows from the decay of $f$ and the standard zero count in unit intervals. This proves \eqref{Weil} on letting $\varepsilon$ decrease to zero.

\subsection{The contribution of the resonating primes}
Assume \eqref{primesmall}. Let $\mathcal Q$ consist of the primes $\ell\le X^a$ dividing at least one resonator index. Among the primes dividing at least one resonator index, only those in $\mathcal Q$ can occur in $Q_f$ when $s_f\le a$. For the particular resonator in \eqref{blocks}, their entire contribution is bounded in absolute value by
\begin{equation}\label{smallprimes}
 \frac{2\|\vf\|_\infty}{\HH}
 \sum_{\ell\in\cP}\frac{\log\ell}{\sqrt\ell-1}
 \ll_f\HH^{-1/2+o(1)}
\end{equation}
by \eqref{rbounds}. For general resonators we prove that the contribution tends to zero in fourth mean under $\ER$.

First,
\[
 B_{\mathcal Q}:=\sum_{\ell\in\mathcal Q}\frac{\log\ell}{\ell}=o(\HH).
\]
This follows directly from \eqref{primesmall} if $a\le\delta$. Otherwise the primes up to $X^\delta$ are covered by \eqref{primesmall}, and those in $(X^\delta,X^\delta\HH^2]$ contribute $O(\log\HH)$ by Mertens' estimate. The remaining primes contribute at most
\[
 \frac{1}{X^\delta\HH^2}\sum_{m\in\calM}\log m\ll_k\frac{\log\HH}{\HH}
\]
by \eqref{size}. The contribution from powers of primes in $\mathcal Q$ with exponent at least two is therefore $O_f(B_{\mathcal Q}/\HH)=o(1)$ in absolute value. For first powers we claim that
\begin{equation}\label{entfour}
 T=\sum_{\ell\in\mathcal Q}c_\ell\re z_\ell,\quad
 c_\ell\in\R,\quad |c_\ell|\le\frac{\log\ell}{\HH\sqrt\ell}
 \qquad\Longrightarrow\qquad \ER|T|^4=o(1).
\end{equation}

Work in the unweighted $L^2$ space of all prime coordinates dividing the resonator indices, including those above $X^a$. Let $\mathcal S$ be the union of the Fourier supports of $R_z,TR_z,T^2R_z$ in the exponent group modulo $k$. Then $|\mathcal S|\le|\calM|(1+2X)^2$. Write $P$ for orthogonal projection onto the span of the corresponding monomials, and let $A=PTP$, with $T$ acting by multiplication. Since $A$ is self-adjoint and $A^2R_z=T^2R_z$, it suffices to prove
\[
 \sup_{\substack{PF=F\\\|F\|_2=1}}\big|\E[T|F|^2]\big|=o(1).
\]
Indeed, the supremum equals $\|A\|$, and $\ER|T|^4=\|A^2R_z\|_2^2/\|R_z\|_2^2\le\|A\|^4$.

For such an $F$ give the exponent vector $\boldsymbol\nu$ the law $\mu(\boldsymbol\nu)=|\widehat F(\boldsymbol\nu)|^2$. Conditional on the other coordinates, let $\pi=(\pi_j)_{j\bmod k}$ be the law of $\nu_\ell$. Put
\[
 q_\ell=1-\max_j\pi_j,\qquad h_\ell=-\sum_{j\bmod k}\pi_j\log\pi_j,
\]
with $0\log0=0$. Both quantities depend on the conditioning coordinates. The chain rule for entropy and the fact that conditioning reduces entropy give
\begin{equation}\label{entbudget}
 \sum_{\ell\in\mathcal Q}\E_\mu h_\ell
 \le -\sum_{\boldsymbol\nu}\mu(\boldsymbol\nu)\log\mu(\boldsymbol\nu)
 \le\log|\mathcal S|\ll\HH .
\end{equation}
Indeed, in any ordering of the coordinates the entropy of each coordinate given all the others is at most its entropy given the preceding ones. Multiplication by $z_\ell$ shifts the exponent by one, so Parseval's identity gives
\[
 |\E[z_\ell|F|^2]|
 \le \E_\mu\sum_{j\bmod k}\sqrt{\pi_j\pi_{j+1}}
 \le \E_\mu(2\sqrt{q_\ell}+q_\ell).
\]
The two terms involving a chosen largest entry contribute at most $2\sqrt{q_\ell}$. For the remaining terms use $2\sqrt{uv}\le u+v$.

The primes $\ell\le\HH$ contribute $O(\HH^{-1/2})$ to $\E[T|F|^2]$ by partial summation. For $\ell>\HH$ split the conditional expectation according to $q_\ell$. When $q_\ell\le\ell^{-1/2}$, we have
$h_\ell\ge q_\ell\log(1/q_\ell)\ge q_\ell\log\ell/2$.
By Cauchy--Schwarz and \eqref{entbudget} this part contributes
\[
 \ll\frac1{\HH}\sum_{\ell\in\mathcal Q}
 \sqrt{\frac{\log\ell}{\ell}}\sqrt{\E_\mu h_\ell}
 \le\frac{\sqrt{B_{\mathcal Q}}}{\HH}
       \left(\sum_{\ell\in\mathcal Q}\E_\mu h_\ell\right)^{1/2}=o(1).
\]
When $q_\ell>\ell^{-1/2}$, we have $h_\ell\ge-\log(1-q_\ell)\ge q_\ell$ and hence $\sqrt{q_\ell}\le\ell^{1/4}h_\ell$. This part is
\[
 \ll\frac1{\HH}\sup_{t>\HH}\frac{\log t}{t^{1/4}}
          \sum_{\ell\in\mathcal Q}\E_\mu h_\ell
 \ll\frac{\log\HH}{\HH^{1/4}}=o(1).
\]
Together these estimates give
\[
 \big(\ER|T|^4\big)^{1/4}\le\|PTP\|\ll
 \HH^{-1/2}+\sqrt{B_{\mathcal Q}/\HH}+\HH^{-1/4}\log\HH .
\]
This proves \eqref{entfour} under \eqref{primesmall}. The bound itself uses only \eqref{entbudget} and the bounds on $c_\ell$. Scaling by $2\|\vf\|_\infty$ gives the estimate for the first powers in $Q_f$.

\subsection{The moments of the prime polynomials}
The coefficient norm in \eqref{Qdef} is $\ll_f X^{s_f/2+o(1)}$. Since $a<1-2\delta$, Lemma~\ref{prodtransfer} replaces the means of products of the $Q_f$ in the ranges \eqref{m1}--\eqref{m3} by their random counterparts with an error $o(1)$.

For $\ell\le X^a$ outside $\mathcal Q$ with $\ell\nmid 2k$, the variables $z_\ell$ remain independent and uniform under $\ER$. For such primes, powers of exponent at least three contribute $O_f(\HH^{-1})$ in absolute value. The prime squares give a sum of independent centered variables since $\E z_\ell^2=0$. Its fourth moment is
\[
 \ll_f \HH^{-4}\left(\sum_{\ell}
        \frac{(\log\ell)^2}{\ell^2}\right)^2\ll_f \HH^{-4}.
\]
This follows by expanding the fourth power and retaining only tuples with no singleton index.

Thus, up to an error tending to zero in fourth mean under $\ER$, the random $Q_f$ is
\[
 T_f=-\frac2{\HH}\sum_{\substack{\ell\notin\mathcal Q\\\ell\nmid 2k}}
       \frac{\log\ell}{\sqrt\ell}\vf\left(\frac{\log\ell}{\HH}\right)
                  \re z_\ell .
\]
The sum of squares of the coefficients is $O_f(1)$ by the prime number theorem. The same fourth moment calculation gives $\ER|T_f|^4\ll_f1$. The first moments vanish. For the centered third moment, independence leaves only triples of equal primes, so that
\[
 |\ER(T_fT_gT_h)|
 \ll_{f,g,h}\frac1{\HH^3}\sum_{\ell\ \mathrm{prime}}
             \frac{(\log\ell)^3}{\ell^{3/2}}
 \ll_{f,g,h}\HH^{-3}.
\]
This step is needed for cubic characters since $\E(\re z_\ell)^3=1/4$ when $k=3$ and $\ell\nmid 2k$. Using $\E(\re z_\ell)^2=1/2$ at these unramified primes for all $k\ge3$, partial summation gives
\begin{align*}
 \ER(T_fT_g)
  &=\frac{2}{\HH^2}\sum_{\substack{\ell\notin\mathcal Q\\\ell\nmid 2k}}\frac{(\log\ell)^2}{\ell}
     \vf\left(\frac{\log\ell}{\HH}\right)
     \vg\left(\frac{\log\ell}{\HH}\right)\\
  &=2\int_0^\infty u\,\vf(u)\vg(u)\dd u+o(1)
    =\VV(f,g)+o(1).
\end{align*}
In the second line the omitted covariance on $\mathcal Q$ is $O_{f,g}(B_{\mathcal Q}/\HH)=o(1)$, since $\log\ell\le a\HH$ there. Those dividing $2k$ contribute $O_{k,f,g}(\HH^{-2})$. H\"older's inequality now proves the assertions for the $Q_f$. The fourth moment estimates so far in this subsection are entirely within the random model.

\subsection{A common majorant}
For $v>0$ write
\[
   S_v(t)=\frac{\sin(\pi vt)}{\pi vt},\qquad S_v(0)=1.
\]
Its Fourier transform in $L^2$ is $v^{-1}\ind_{[-v/2,v/2]}$. Fix $q=a/4$ and define
\begin{equation}\label{envelope}
 B_0(t)=S_q(t)^2+S_q\left(t-\frac1{2q}\right)^2
                    +S_q\left(t+\frac1{2q}\right)^2 .
\end{equation}
This admissible function has support radius $q$. Since $\sin^2 x+\cos^2 x=1$, we have $B_0(t)\gg(1+t^2)^{-1}$ for large $|t|$. Positivity and continuity give the same bound for bounded $t$.

\begin{proof}[Fourth moment and completion of the sufficiency proof]
First drop \eqref{primesmall}. Mertens' estimate still gives $B_{\mathcal Q}\le a\HH+O(1)$. Hence the bound for $\|PTP\|$ above gives a bounded fourth moment for the first powers on $\mathcal Q$, and the higher powers there contribute $O_f(1)$ pointwise. The fourth moment bounds for the remaining primes use only independence outside $\mathcal Q$ in the range $\ell\le X^a$. In particular $\ER|Q_{B_0}(z)|^4\ll1$. Since $4q=a<1-2\delta$, Lemma~\ref{prodtransfer} gives $\Ew|Q_{B_0}(\chi)|^4\ll1$. By \eqref{zeroQ}, $\Ew Z_{B_0}^4\ll1$. All normalized ordinates are real by GRH. Hence
\begin{equation}\label{uniform}
 |Z_f|+|Q_f|\ll_{a,k,f} 1+Z_{B_0}
\end{equation}
for every fixed admissible $f$, by the pointwise bound on $f$ and \eqref{zeroQ}. This proves the fourth moment assertion.

Now assume \eqref{primesmall} again. In products of at most three factors we may replace each $Q_f$ by $Z_f^\circ$ at a total cost
\[
 \ll_{f,g,h}\HH^{-1}\Ew(1+Z_{B_0})^2=o(1).
\]
This accounts for the dependence of the archimedean term in \eqref{Weil} on the character, even when an individual test has too large a support radius to square it in Lemma~\ref{prodtransfer}.
\end{proof}

\subsection{Necessity of the prime condition}
Suppose \eqref{primesmall} fails. Along a sequence tending to infinity its left side is at least $c_1\HH$ for some $c_1>0$. Take $0<\epsilon<\min(b/2,c_1/4)$. By Mertens' estimate, restricting to
$\mathcal B=\cP_X\cap[X^\epsilon,X^{b-\epsilon}]$ loses at most $(2\epsilon+o(1))\HH$. Choose a fixed real even $\vf\in C_c^\infty(\{u:0<|u|<b\})$ equal to one on $[\epsilon,b-\epsilon]$. Take
\[
 U=-\frac2{\HH}\sum_{\ell\in\mathcal B}\frac{\log\ell}{\sqrt\ell}\chi(\ell),
 \qquad R_\chi=1+U,\qquad
 A_X=\E|U(z)|^2=\frac4{\HH^2}\sum_{\ell\in\mathcal B}\frac{(\log\ell)^2}{\ell}\asymp1.
\]
There are at most $1+X^{b-\epsilon}\le X^\delta$ indices for large $X$, and the other requirements of Lemma~\ref{prodtransfer} hold. Off the chosen sequence use $R_\chi=1$.

In the independent model the first powers on $\mathcal B$ in $Q_f$ give $\re U(z)$. The other first powers are independent of $R_z$ and have mean zero. All higher powers together have unweighted $L^2$ norm $O_f(\HH^{-1})$ by the prime-square estimate above. Their weighted mean is $o(1)$ by Cauchy--Schwarz, since $\E|1+U(z)|^4\ll_k 1$ by Lemma~\ref{tensorthm}. Multiplying all the $z_\ell$ in $\mathcal B$ by the same primitive $k$th root gives $\E U(z)^2=\E[|U(z)|^2U(z)]=0$ as $k\ge3$. Consequently \eqref{zeroQ} and Lemma~\ref{prodtransfer} give, along our sequence,
\[
 \Ew Z_f^\circ
 =\frac{\E[|1+U(z)|^2\re U(z)]}{1+A_X}+o(1)
 =\frac{A_X}{1+A_X}+o(1).
\]
This contradicts \eqref{m1} and proves necessity.

\begin{remark}[Two explicit weights]\label{example}
For every fixed $\delta>0$ allowed in Proposition~\ref{mixed}, the bound $|\calM|\le X^\delta$, even together with degree one, does not guarantee \eqref{m1}. With $b=\min(a,\delta)$ as above, fix $0<b_1<b$ and a nonzero real even $\vf\in C_c^\infty(\{u:0<|u|<b_1\})$. Set
\[
 U=-\frac{2}{\HH}\sum_{\substack{\ell\ \mathrm{prime}\\\ell\nmid 2k}}
 \frac{\log\ell}{\sqrt\ell}\vf\!\left(\frac{\log\ell}{\HH}\right)\chi(\ell),
 \qquad T=\re U,\qquad V=\VV(f,f)>0.
\]
In the independent model $\E|U(z)|^2=2V+o(1)$ and $\E T(z)^2=V+o(1)$ by partial summation. The third moment of $T(z)$ is $O_f(\HH^{-3})$ by the equal-prime calculation. Applying the preceding argument separately with $R_\chi=1+U$ and $R_\chi=1+T$ gives
\[
 \frac{\E_X[|1+U|^2 Z_f^\circ]}{\E_X|1+U|^2}
 \longrightarrow \frac{2V}{1+2V},\qquad
 \frac{\E_X[(1+T)^2 Z_f^\circ]}{\E_X(1+T)^2}
 \longrightarrow \frac{2V}{1+V}.
\]
Both resonators have degree one and $O(X^{b_1})$ indices. The second uses $1,\ell,\ell^{k-1}$. Since $|\vf|$ is bounded away from zero on a closed subinterval of $(0,b_1)$ of positive length, Mertens' estimate shows that \eqref{primesmall} fails for both sets of primes.

If instead $|\calM|=X^{o(1)}$ and the height bound in \eqref{size} holds, the set $\mathcal Q'$ of all prime factors of the indices satisfies \eqref{primesmall} automatically. For fixed $\e>0$,
\[
 \sum_{\ell\in\mathcal Q'}\frac{\log\ell}{\ell}
 \le \e\HH+O(1)+X^{-\e}\sum_{m\in\calM}\log m
 \le \e\HH+O(1)+o(1).
\]
Indeed, split the sum at $X^\e$ and apply Mertens' estimate below this point. Divide by $\HH$, let $X\to\infty$ and then let $\e\downarrow0$.
\end{remark}

\section{A zero-free interval under the resonator weight}\label{gapsection}

\begin{proposition}\label{gap}
Assume $\mathrm H_{k,d}$ and $\mathrm D_{k,d}$. Use the resonator of Section~\ref{blocksub} with parameters satisfying \eqref{par}. There exist constants $\rho>0$, $C_0>0$ and $c_0>0$, independent of $X$, such that for all sufficiently large $X$,
\begin{equation}\label{good}
 \Pw\left(
   |t_\gamma|>\rho\ \text{for every }\gamma,\quad
   \sum_\gamma \frac1{1+(\HH\gamma)^2}\le C_0
     \right)\ge c_0 .
\end{equation}
\end{proposition}

We show how \eqref{criterion} yields the gap in \eqref{good}. Throughout this section $a$ is as in \eqref{par}. We first allow arbitrary fixed real $\beta,\omega$.

\subsection{A test depending on the zeros}
Write
\[
 P_2(z)=\tfrac12(3z^2-1),\qquad P_4(z)=\tfrac18(35z^4-30z^2+3).
\]
Define the real even function $U$ by
\begin{equation}\label{profileU}
 \widehat U(w)=\frac1a\,\Psi(2w/a)\ind_{\{|w|\le a/2\}},\qquad
 \Psi(z)=1+\beta P_2(z)+\omega P_4(z).
\end{equation}
Orthogonality and Plancherel's identity give
\[
 U(0)=1,\qquad \int_{\R}U(t)^2\,dt=\frac{1+\beta^2/5+\omega^2/9}{a}.
\]
We have $U(t)=1+O(t^2)$ near zero and $U(t)=O((1+|t|)^{-1})$ at infinity by integration by parts. Thus $U^2$ and $US_b$ are admissible for each fixed $b>0$, since their Fourier transforms are continuous and piecewise polynomial.

Take a finite partition $0=u_0<u_1<\cdots<u_m<a/2$ and put
\begin{equation}\label{bands}
 x_j=2u_j/a,\qquad b_j=a-2u_j,\qquad v_j=u_j^2-u_{j-1}^2 .
\end{equation}
For $|u|\le u_j$ the interval $[u-b_j/2,u+b_j/2]$ lies in $[-a/2,a/2]$. Convolution with $\widehat S_{b_j}$ gives
\begin{equation}\label{bandconv}
 a\,\widehat{US_{b_j}}(u)=F(2u/a,1-x_j),\qquad
 F(z,d)=\frac12\int_{-1}^1\Psi(z+dv)\,dv .
\end{equation}
At the endpoint, $F(x,1-x)$ averages $\Psi$ on $[2x-1,1]$. Integrating the two Legendre polynomials gives
\[
 L(x)=F(x,1-x)=1+\beta xt+\tfrac14\omega x(7t^3-3t),\qquad t=2x-1 .
\]
For $|z|+d\le1$ and $d\ge0$ we have $|\partial_z F(z,d)|\le\|\Psi'\|_{\infty,[-1,1]}$, uniformly as $d\to0$.
Use the endpoint value
\[
 K_j=\widehat{US_{b_j}}(u_j)=\frac{L(x_j)}{a},
 \qquad \lambda_j=\frac{b_j K_j}{1-b_j}.
\]
Choose real even $\widehat g_j\in C_c^\infty(\{u:u_{j-1}<|u|<u_j\})$ with $0\le\widehat g_j\le1$. Put
\[
 G_j=Z_{g_j}^\circ,\qquad
 C_j=\VV(g_j,US_{b_j}),\qquad V_j=\VV(g_j,g_j).
\]
The $g_j$ are admissible and the $G_j$ are real. Define
\begin{equation}\label{WW}
 A_\chi(t)=U(t)-\sum_{j=1}^m\lambda_jG_j S_{b_j}(t),\qquad
 W=\sum_\gamma A_\chi(t_\gamma)^2,\qquad W_0=A_\chi(0)^2 .
\end{equation}
A central zero would imply $W\ge W_0$. We seek a positive lower bound for the mean of $W_0-W$.

\begin{lemma}\label{squaremean}
For every fixed choice of the partition and the functions above,
\begin{equation}\label{diffmean}
 \lim_{X\to\infty}\Ew(W_0-W)
 =1-\frac{1+\beta^2/5+\omega^2/9}{a}
    +\sum_{j=1}^m\left(2\lambda_j C_j
          -\lambda_j^2\left(\frac1{b_j}-1\right)V_j\right).
\end{equation}
\end{lemma}
\begin{proof}
Expanding the square gives
\[
 W=Z_{U^2}-2\sum_j\lambda_jG_j Z_{US_{b_j}}
       +\sum_{i,j}\lambda_i\lambda_jG_iG_j Z_{S_{b_i}S_{b_j}}.
\]
In these three terms the sums of the support radii are bounded, respectively, by
\[
 a,\qquad u_j+(a+b_j)/2=a,\qquad
 u_i+u_j+(b_i+b_j)/2=a .
\]
The primes in \eqref{blocks} satisfy \eqref{primesmall}. By \eqref{m1}, \eqref{m2} and \eqref{m3},
\begin{align*}
 \Ew Z_{U^2}&=(1+\beta^2/5+\omega^2/9)/a+o(1),&
 \Ew G_j Z_{US_{b_j}}&=C_j+o(1),\\
 \Ew G_iG_j Z_{S_{b_i}S_{b_j}}
 &=\ind_{\{i=j\}}V_j/b_j+o(1),&
 \Ew W_0&=1+\sum_j\lambda_j^2V_j+o(1).
\end{align*}
Indeed, the centered third mixed moment is $o(1)$, and the covariance of two different bands vanishes in the limit. For $i=j$ we use $\int_\R S_{b_j}^2=1/b_j$. Subtraction gives \eqref{diffmean}.
\end{proof}

\subsection{The gain from the two Legendre polynomials}
For fixed endpoints, let the smooth cutoffs approach the band indicators in the right side of \eqref{diffmean}. Then $V_j\to v_j$. By \eqref{bandconv}, the limiting value of $C_j$ differs from $v_jK_j$ by $O(v_j(x_j-x_{j-1}))$, uniformly even for small $b_j$. The quadratic expression
\[
 2\lambda K_j-\lambda^2(1/b_j-1)
\]
is maximized at $\lambda_j$ and its maximum is $b_jK_j^2/(1-b_j)$. Since $\lambda_j$ is bounded and $\sum_j v_j\le a^2/4$, the total error in replacing the cross transforms by their endpoint values tends to zero with the mesh.

Write $q(x)=a(1-x)/(1-a+ax)$. Using
$v_j=(a^2/2)\int_{x_{j-1}}^{x_j}x\,dx$ and letting $x_m\to1$, we see that the right side of \eqref{diffmean} can be made arbitrarily close to
\begin{equation}\label{gapgain}
 \mathcal B(\beta,\omega)=1-\frac{1+\beta^2/5+\omega^2/9}{a}
        +\frac12\int_0^1 xL(x)^2q(x)\,dx .
\end{equation}
Thus \eqref{criterion} suffices. Write $L(x)=\sum_{i=0}^4 p_ix^i$, where
\[
 (p_0,p_1,p_2,p_3,p_4)=(1,-\beta-\omega,2\beta+9\omega,-21\omega,14\omega).
\]
The beta integral gives the finite approximation
\begin{equation}\label{finite}
 \mathcal B_N(\beta,\omega)=1-\frac{1+\beta^2/5+\omega^2/9}{a}
   +\frac12\sum_{j=1}^N a^j\sum_{i,l=0}^4 p_i p_l
     \frac{(i+l+1)!\,j!}{(i+l+j+2)!}.
\end{equation}
Indeed, replace $q(x)$ in \eqref{gapgain} by $\sum_{j=1}^Na^j(1-x)^j$. Since $|P_2|,|P_4|\le1$ on $[-1,1]$, the omitted integral satisfies
\[
 0\le\mathcal B(\beta,\omega)-\mathcal B_N(\beta,\omega)\le
 (1+|\beta|+|\omega|)^2 T_N,\qquad
 T_N=\frac{a^{N+1}}{2(1-a)(N+2)(N+3)} .
\]
For $\omega=0$ the quadratic $\mathcal B_{128}(\beta,0)+2(1+\beta^2)T_{128}$ bounds the gain from above for all real $\beta$. We maximize this quadratic and evaluate \eqref{finite} with both terms present to obtain
\[
 \sup_{\beta\in\R}\mathcal B(\beta,0)<-7.81\cdot10^{-7},
 \qquad \mathcal B_{128}\left(\frac{23}{1250},\frac{27}{10000}\right)>1.3333\cdot10^{-7}.
\]
At this $a$ every test of the form \eqref{profileU} that meets \eqref{criterion} must therefore have $\omega\ne0$.

Fix $\beta=23/1250$ and $\omega=27/10000$. The approximation to \eqref{gapgain} uses only the deterministic right side of \eqref{diffmean}. We can therefore choose a finite partition and smooth cutoffs before letting $X$ grow. Appendix~\ref{certificate} gives one such choice and verifies the numerical inequalities above. For the resulting test there is a constant $\Delta_0>0$ such that
\[
            \Ew(W_0-W)\ge\Delta_0
\]
for all sufficiently large $X$.

\begin{proof}[Proof of Proposition~\ref{gap}]
Let $E_\rho$ be the event that no normalized zero ordinate lies in $[-\rho,\rho]$, where $0<\rho<1$. On the complement of this event, choose one such ordinate $t_\gamma$. For $|t|\le1$ we have $U(t)=1+O(t^2)$ and $S_v(t)=1+O(t^2)$ uniformly for $0<v\le1$. Keeping just the chosen term in the nonnegative sum \eqref{WW} gives
\[
 W\ge A_\chi(t_\gamma)^2\ge
 W_0-O\left(\rho^2\left(1+\sum_j|G_j|\right)^2\right).
\]
The constant may depend on our fixed partition. By \eqref{uniform} the expectation of the factor multiplying $\rho^2$ is bounded, as is $\Ew W_0^2$. On $E_\rho$ use $W\ge0$. Taking expectations and applying Cauchy--Schwarz, we conclude that
\[
 \Delta_0\le\Ew(W_0-W)
       \le O(\rho^2)+(\Ew W_0^2)^{1/2}\Pw(E_\rho)^{1/2}.
\]
Choose $\rho$ sufficiently small, once and for all. Then $\Pw(E_\rho)\ge2c_0$ for some $c_0>0$ and all large $X$. By \eqref{envelope},
$\sum_\gamma(1+(\HH\gamma)^2)^{-1}\ll Z_{B_0}$, whose expectation is bounded. Markov's inequality gives \eqref{good} on choosing $C_0$ sufficiently large.
\end{proof}

\section{Recovery of the central value}\label{recovery}

Let $\mathcal U$ denote the event in \eqref{good}. The gap and the bound on the sum over zeros play different roles. The former controls the logarithmic singularity at the center, while the latter bounds the collective contribution of the remaining zeros. Write $p=p_\chi$ and retain $\HH$, $y$, and $\sigma_0$ from \eqref{Pdef}.

\begin{lemma}\label{loglemma}
Assume $\mathrm D_{k,d}$. Uniformly for $\chi\in\mathcal U$,
\[
   \log|\Lval|=P(\chi)+O_{k,\rho,C_0}(1+\log_2 X).
\]
\end{lemma}

\begin{proof}
We first move a distance $1/\HH$ to the right of the center. Let $F(s)=L'(s,\chi)/L(s,\chi)$, write $\mathfrak a=\mathfrak a_\chi$, and let
\[
 \Lambda_\chi(s)=
 \left(\frac p\pi\right)^{(s+\mathfrak a)/2}
 \Gamma\left(\frac{s+\mathfrak a}{2}\right)L(s,\chi).
\]
The completed function is entire of order one and has precisely the nontrivial zeros of $L(s,\chi)$. For $\chi\in\mathcal U$ it is nonzero at $\half$. Its functional equation implies
$\re(\Lambda_\chi'/\Lambda_\chi)(\half)=0$, since $|\Lambda_\chi(\half+h)|=|\Lambda_\chi(\half-h)|$ for real $h$. Subtract the logarithmic derivative of the Hadamard product at $\half$ from that at $\half+h$ and take real parts. Under GRH the resulting identity is
\begin{equation}\label{hadamard}
 \re F(\half+h)=\sum_\gamma\frac{h}{h^2+\gamma^2}
   -\frac12\log\frac p\pi
   -\frac12\psi_\Gamma\left(\frac{1/2+h+\mathfrak a}{2}\right).
\end{equation}
The subtraction removes the constant in the Hadamard product. For an individual zero the real part of $1/(-i\gamma)$ vanishes, so this calculation uses no symmetry between $\gamma$ and $-\gamma$.

At $h=1/\HH$, \eqref{good} gives $|\re F(\sigma_0)|\ll_{C_0}\HH$. Integrating \eqref{hadamard} from $h=0$ to $1/\HH$ gives
\begin{equation}\label{move}
 \log|L(\sigma_0,\chi)|-\log|\Lval|
   =\frac12\sum_\gamma\log\left(1+\frac1{(\HH\gamma)^2}\right)
       -\frac{\log(p/\pi)}{2\HH}+O(\HH^{-1})
   \ll_{k,\rho,C_0}1 .
\end{equation}
Indeed $|\HH\gamma|>2\pi\rho$, so each logarithm is $O_\rho((1+(\HH\gamma)^2)^{-1})$. Thus the absolute value of the difference in \eqref{move} is bounded.

We next approximate $\log|L(\sigma_0,\chi)|$ by a sum over prime powers. We include the calculation since we need a two-sided estimate. Following the smoothed explicit formula in \cite[\S2]{SoundMom}, integrate $-F(s+w)y^w/w^2$ on $\re w=2$ for real $s\ge\sigma_0$ and divide by $2\pi i$. Expanding $-F$ there and shifting the line of integration to the left yields
\begin{equation}\label{perron}
 \sum_{2\le n\le y}\frac{\Lambda(n)\chi(n)}{n^s}\log(y/n)
  =-F(s)\log y-F'(s)-\sum_{\omega}
        \frac{y^{\omega-s}}{(\omega-s)^2},
\end{equation}
where $\omega$ runs over all zeros of $L(s,\chi)$, including trivial zeros and counting multiplicity. The first two terms are the residue at $w=0$. There is no pole of $L(s,\chi)$.

For completeness, first keep the left edge fixed and take horizontal sides at heights of absolute value comparable to $T$ that avoid all nontrivial zero ordinates by $\gg 1/\log(pT)$. The unit-interval zero count permits this choice on each side. The partial fraction formula for the logarithmic derivative gives $F(s+w)\ll\log^2(pT)$ there, with the fixed strip understood. The horizontal integrals therefore tend to zero. Next let the left edge tend to $-\infty$ through lines for which $\re(s+w)$ stays a fixed distance from the trivial zeros. The functional equation and Stirling's formula bound the logarithmic derivative on these lines by $O(\log(p(2+|s+w|)))$. The factor $y^{\re w}$ makes the remaining integral tend to zero. The sum of residues in \eqref{perron} converges absolutely.

Integrate \eqref{perron} in $s$ from $\sigma_0$ to infinity, divide by $\log y$, and take real parts. We obtain
\begin{align}
 \log|L(\sigma_0,\chi)|
  &=
  \re\sum_{2\le n\le y}
   \frac{\Lambda(n)\chi(n)}{n^{\sigma_0}\log n}
      \frac{\log(y/n)}{\log y}
     -\frac{\re F(\sigma_0)}{\log y}+\mathcal E,\label{logsigma}\\
 \mathcal E&=\frac1{\log y}\re\sum_{\omega}
        \int_{\sigma_0}^{\infty}\frac{y^{\omega-s}}{(\omega-s)^2}\dd s .
       \notag
\end{align}
Since $\re\omega\le1/2$, the following absolutely convergent bound also justifies termwise integration.
\[
  |\mathcal E|\le\frac1{(\log y)^2}
       \sum_{\omega}\frac{y^{\re\omega-\sigma_0}}{|\omega-\sigma_0|^2}.
\]
The contribution from nontrivial zeros is at most
$64e^{-1/8}\sum_\gamma(1+(\gamma\HH)^2)^{-1}\le64e^{-1/8}C_0$.
The trivial zeros contribute $O(y^{-1/2}/(\log y)^2)$. The derivative term in \eqref{logsigma} is $O_{C_0}(1)$ by \eqref{hadamard}. Finally, the terms with $n=\ell^2$ contribute $O(\log_2 X)$ in absolute value, and the terms of higher prime-power exponent contribute $O(1)$. The primes give $P(\chi)+O_k(1)$ after removing the primes dividing $2k$. Combining this with \eqref{move} proves the lemma.
\end{proof}

\section{Counting conductors for both signs}\label{finish}
\begin{lemma}\label{signfourth}
For the resonator of Section~\ref{resonator} one has
\[
 \E_X|R_\chi|^4\ll D^2\exp\left(O_k(J_1)\right).
\]
\end{lemma}
\begin{proof}
By \eqref{primeeq} and \eqref{randomdiag}, expansion gives
\[
 \E_X|R_\chi|^4=\E|R_z|^4+
 O\left(X^{-1/2+o(1)}
            \left(\sum_{m\in\calM}|r(m)|\right)^4\right).
\]
The error is $O(D^2X^{-1/2+2\delta+o(1)})=o(D^2)$ by \eqref{size} and \eqref{par}, since $-1/2+2\delta<1/2-a<0$. Each frequency of $R_z$ has support at most $J_1$ by \eqref{deg2}, and distinct indices give distinct frequencies. Hence the common inequality \eqref{tensor} gives
\[
 \E|R_z|^4\le(k+3)^{2J_1}D^2 .
\]
This estimate allows all coincidences modulo $k$, including those that occur for $k=3$ and $4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{both}]
Fix $c,\eta$ in the stated ranges. Since $c^2<(1-a)(1-\eta)$, we may choose
\[
 \frac{c^2}{2(1-\eta)}<\delta<\frac{1-a}{2}.
\]
As $\alpha,\kappa$ approach one from below, $c_*$ tends to $\sqrt{2\delta(1-\eta)}>c$. Fix $\alpha,\kappa$ satisfying \eqref{par} and $\e>0$ with $c_*-2\e>c$. By Proposition~\ref{concentration} the inequality
$\tau P(\chi)\ge(c_*-\e)\Phi(X)$ holds with $\Pw$-probability $1-o(1)$. By Proposition~\ref{gap} its intersection with $\mathcal U$ has probability at least $c_0/2$ for large $X$. Since $\log_2 X=o(\Phi(X))$, Lemma~\ref{loglemma} implies
\begin{equation}\label{intersect}
 \Pw\left(\calL_\chi\ne0,\
       \tau\log|\calL_\chi|\ge(c_*-2\e)\Phi(X)\right)\ge c_0/2.
\end{equation}
Let $\mathcal B_\tau$ be the event $\calL_\chi\ne0$ and
$\tau\log|\calL_\chi|\ge c\Phi(X)$. By \eqref{signmass}, \eqref{intersect} and Cauchy--Schwarz,
\[
 D^2\ll \big(\E_X[\ind_{\mathcal B_\tau}|R_\chi|^2]\big)^2
 \le \E_X[\ind_{\mathcal B_\tau}]\E_X|R_\chi|^4 .
\]
It follows from Lemma~\ref{signfourth} that $\E_X[\ind_{\mathcal B_\tau}]\gg_{k,w,c,\eta}\exp(-O_k(J_1))$. Each conductor supports at most $\varphi(k)$ characters, each with mass $O_{k,w}((\log X)/X)$. Therefore
\[
 N^\tau_{k,d}(X,c)\gg_{k,w,c,\eta}\frac X{\log X}\exp(-O_k(J_1)).
\]
Substitution of \eqref{deg2} and absorption of the logarithmic factor prove \eqref{countbound}.
\end{proof}

For each sign in \eqref{intersect}, the coefficients in \eqref{blocks} define a separate probability measure $\Pw$ via \eqref{prob}. Changing $\tau$ reverses the leading term of the prime sum, and the absolute estimate \eqref{smallprimes} removes the resonating primes from the zero statistics in both cases. No intersection between the two exceptional sets is required.

\section{The functional equation and a sparse resonator}\label{galsec}
We now prove Theorem~\ref{main} independently of Sections~\ref{resonator}--\ref{finish}. We retain the prime average and random model of Section~\ref{averages} and return to the parameters in \eqref{scale}. In this argument $\calM,R,D$ refer to a new resonator, $W=|R|^2$ is its weight, and $J$ is the test in \eqref{rootid}.

\subsection{A family of exact identities}
Fix a parity as in Theorem~\ref{main} and assume $\mathrm H_{k,2k}$ through Section~\ref{largeend}. Write $\E_X=\E_X^{(d)}$ and $\mathcal D=\mathcal D_d$. In either case $\E_X1=1+o(1)$ by \eqref{primeeq}. Put $L=\log Y$, let $\mathfrak a=0$ for $d=2k$ and $\mathfrak a=1$ for $d=\odd$, and set $\omega_{\mathfrak a}=1/4+\mathfrak a/2$. With $V(x)=\Gamma(\omega_{\mathfrak a},\pi x^2)/\Gamma(\omega_{\mathfrak a})$ define
\[
 B_r=\sum_{n\ge1}\frac{\chi(n)}{\sqrt n}V(n/Y^r),\qquad
 A_r=\sum_{n\ge1}\frac{\chi(n)}{\sqrt n}V(nY^r/p).
\]
For $\tau(\chi)=\sum_{a=1}^p\chi(a)e^{2\pi ia/p}$ we have
\begin{equation}\label{afe}
 \calL_\chi=A_r+\eps_\chi\ol{B_r},\qquad
 \eps_\chi=i^{-\mathfrak a}\frac{\tau(\chi)}{\sqrt p},\qquad |\eps_\chi|=1.
\end{equation}
In the Mellin integral for $A_r$ with kernel $\Gamma(\omega_{\mathfrak a}+z/2)\pi^{-z/2}/(\Gamma(\omega_{\mathfrak a})z)$ and scale $p/Y^r$, shift from $\Re z=2$ to $-2$. The trivial zero $L(-\mathfrak a,\chi)=0$ cancels the gamma pole at $z=-1/2-\mathfrak a$. The residue at zero is $\calL_\chi$, and reflection by the functional equation \cite[Ch.~5]{IK} gives $-\eps_\chi\ol{B_r}$ on the new line. For both parities,
\[
 0<V(x)\le1,\qquad V(x)=1+O(x^{1/2})\quad(0<x\le1),
 \qquad V(x)\ll e^{-x^2}\quad(x\ge1).
\]
Since $xV'(x)=-2(\pi x^2)^{\omega_{\mathfrak a}} e^{-\pi x^2}/\Gamma(\omega_{\mathfrak a})$, the functions $u\mapsto V(\lambda/u)$ and $u\mapsto V(\lambda/\sqrt u)$ have uniformly bounded $C^4[1,2]$ norms for all $\lambda>0$.

\subsection{A sparse set of resonator indices}
Fix $s,\theta$ as in \eqref{scale} with $0<s<1/32$ and let $N=\lfloor X^\theta\rfloor$. We modify the construction of de la Bret\`eche and Tenenbaum \cite[\S2, (2.2)--(2.3)]{BT} by omitting the first blocks of primes, as in the fourth moment argument of \cite[\S2.3]{DWZZ}. The starting block controls the G\'al sum and the number of changed exponents in the conductor count.

\begin{lemma}\label{set}
Fix $0<\eta<1$. For any $\lambda<2\sqrt{2(1-\eta)}$ and all sufficiently large $N$ there is a set $\calM$ of $D$ distinct positive integers, $1\le D\le N$, with
\begin{equation}\label{gcd}
 \frac1D\sum_{m,n\in\calM}\frac{(m,n)}{\sqrt{mn}}
      \ge \exp\{\lambda\Phi(N)\}.
\end{equation}
There is a squarefree integer $M_0$ supported on primes in $(2k,Z]$, where $Z=(\log X)^{6/5}$, such that $m\mid M_0^2$ for every $m\in\calM$. For each $m\in\calM$ the exponent vector of $m/M_0$ has at most $J_0$ nonzero coordinates, where
\begin{equation}\label{degree}
 J_0\ll_{\lambda,\eta}\frac{\log N}{(\log_2 N)^\eta\log_3N}.
\end{equation}
\end{lemma}
\begin{proof}
Write $U=\log N$, $V_0=\log_2 N$, $W_0=\log_3N$. Choose fixed $\eta<\gamma<1$, $u>1$ and $A>0$ with $A(\gamma-\eta)\log u<1$. For integers $V_0^\eta\le j\le V_0^\gamma$, let $P_j$ count primes in the block $I_j$. We use
\[
 I_j=(u^j U V_0,u^{j+1}U V_0],\qquad
 P_j=(1+o(1))(u-1)u^j U,\qquad
 h_j=\left\lfloor\frac{A U}{2j^2 W_0}\right\rfloor .
\]
The prime number theorem gives the estimate for $P_j$ uniformly since $j=o(V_0)$. The least endpoint tends to infinity and the largest is $U^{1+o(1)}<Z$ for large $X$. Let $M_0$ be the product of all the primes in the blocks. In each block, raise $h_j$ exponents to two and lower $h_j$ others to zero, taking all possible choices independently across blocks. The four quantities $A,u,\gamma,\eta$ remain fixed as $N$ increases. We have
\[
 D=\prod_j\binom{P_j}{h_j}\binom{P_j-h_j}{h_j},\qquad
 J_0=2\sum_j h_j\ll \frac{U}{V_0^\eta W_0}.
\]
In particular \eqref{degree} holds, and
\[
 \log D\le\sum_j2h_j\log(eP_j/h_j)
 \le\big(A(\gamma-\eta)\log u+o(1)\big)U,
\]
by $\log(eP_j/h_j)=j\log u+O(\log j+\log W_0+1)$ and
$\sum_j1/j=(\gamma-\eta)W_0+o(1)$.

For a fixed member of the set, change $r_j$ of its doubled primes and $r_j$ of its missing primes back to exponent one. Choose $r_j$ new doubled and $r_j$ new missing primes from the original exponent-one positions in that block. Put
\[
 U_j=u^{j+1}U V_0,\qquad
 r_j=\left\lfloor\sqrt{h_j P_j/U_j}\right\rfloor .
\]
Uniformly in these blocks,
\[
 r_j\sim\sqrt{\frac{A(u-1)}{2u}}\,\frac1j\sqrt{\frac{U}{V_0W_0}},
 \qquad \frac{r_j}{h_j}\ll j\sqrt{\frac{W_0}{UV_0}}=o(1).
\]
In particular $\min_j r_j\to\infty$ and $h_j=o(P_j)$. The four sets of altered positions are disjoint and can be recovered by comparing the initial and final exponent vectors. Their contribution to the row sum in the block is at least
\[
 \binom{h_j}{r_j}^{\!2}
 \binom{P_j-2h_j}{r_j}\binom{P_j-2h_j-r_j}{r_j}\,U_j^{-2r_j}.
\]
Each of the $4r_j$ changes has weight at least $U_j^{-1/2}$. Stirling's formula gives the logarithm of this last expression as
$2r_j\log(h_jP_j/(U_j r_j^2))+4r_j+o(r_j)=(4+o(1))r_j$.
Rounding the $r_j$ down costs $O(V_0^\gamma)=o(\Phi(N))$ in their sum. Multiplying over the blocks gives the logarithmic lower bound
\[
 \left(4(\gamma-\eta)\sqrt{\frac{A(u-1)}{2u}}+o(1)\right)\Phi(N)
\]
for every row. Choose $u>1$ and $\gamma<1$ sufficiently close to one. Then take $A$ just below $1/((\gamma-\eta)\log u)$. The coefficient can thus be made larger than any prescribed $\lambda<2\sqrt{2(1-\eta)}$.
\end{proof}

For the proof of Theorem~\ref{main} put
\[
 R(\chi)=D^{-1/2}\sum_{m\in\calM}\chi(m),\qquad
 W=|R|^2,\qquad \E_W F=\E_X(WF).
\]
On the support where $w(p/X)W>0$ we use the inner product, linear in its first argument, and the associated norm
\[
 \ip FG=\E_W(F\ol G),\quad \norm F^2=\ip FF .
\]
We write $\calL$ for the function $(p,\chi)\mapsto\calL_\chi$. The exponents $0,1,2$ are distinct modulo $k$. Since the indices are coprime to $2k$, \eqref{randomdiag} gives $\mathcal D(m/n)=\ind_{m=n}$ on $\calM^2$ for both parities. Moreover $\log m\ll Z$ on $\calM$ by Chebyshev's estimate. Expanding $W$ costs $D$ in absolute coefficients. Thus \eqref{primeeq} gives
\begin{equation}\label{mass}
 \E_X W=1+O(X^{-1/2+\theta+o(1)}).
\end{equation}

\section{Reduction to a positive kernel}\label{kersec}
\subsection{The signed diagonal and the G\'al sum}\label{localprod}
For $x\in\Q_{>0}$ put
\[
 \rho(x)=\frac1D\sum_{m,n\in\calM}\mathcal D(xm/n),
 \qquad
 \gal=\sum_{\substack{i,j\ge1\\(i,j)=1}}\frac{\rho(i/j)}{\sqrt{ij}},
 \qquad S=\gal L.
\]
For fixed $x,m$ the valuations outside $2k$ determine the exponents of $n$ modulo $k$. Since each exponent is $0,1$ or $2$, at most one $n$ contributes. Thus $|\rho(x)|\le1$ and $\rho(1/x)=\rho(x)$. Put
\[
 \gal_{\rm abs}=\sum_{(i,j)=1}\frac{|\rho(i/j)|}{\sqrt{ij}},\qquad
 S_{\rm gcd}=\frac1D\sum_{m,n\in\calM}\frac{(m,n)}{\sqrt{mn}}.
\]
Recall that $\mathfrak a=0$ for even characters and $\mathfrak a=1$ for odd characters. For the moment estimates we shall use
\begin{equation}\label{lowerG}
 \gal\ge 2^{-\mathfrak a}S_{\rm gcd}
 \ge 2^{-\mathfrak a}\exp\{\lambda\Phi(N)\},
 \qquad \gal_{\rm abs}\le 9^{\mathfrak a}\gal .
\end{equation}
Proposition~\ref{sharpodd} below gives the sharp factor for each even order in the odd family. The comparison itself requires no hypothesis on zeros. We first establish absolute convergence so that we may sum separately over the primes dividing $2k$.

Write $\nu_q$ for the rational $q$-adic valuation. If $\rho(i/j)\ne0$, then $k\mid \nu_q(i/j)$ for every prime $q>Z$. Since $3k/8>1$ and $Z^{5/8}=(\log X)^{3/4}$,
\begin{equation}\label{rankin}
 \sum_{(i,j)=1}\frac{|\rho(i/j)|}{(ij)^{3/8}}
 \le \prod_{q\le Z}(1-q^{-3/8})^{-2}
     \prod_{q>Z}(1-q^{-3k/8})^{-2}
 \le \exp\{O((\log X)^{3/4})\}.
\end{equation}
This gives absolute convergence. With $R_0=(\log X)^{7/8}$, the terms with $\log(ij)>R_0$ contribute at most $\exp\{O((\log X)^{3/4})-R_0/8\}$ in absolute value.

Let $\mathcal P_0$ be the set of primes dividing $2k$. Write $x=x_0x_1$ with $x_0$ supported on $\mathcal P_0$ and $x_1$ supported outside it. Since every $m,n\in\calM$ is coprime to $2k$, the valuations outside $\mathcal P_0$ force $x_1m/n$ to be a rational $k$th power whenever $\mathcal D(xm/n)\ne0$. Conversely, if $x_1m/n$ is a rational $k$th power, this term equals $\mathcal D(x_0)$. Thus
\[
 \rho(x)=\mathcal D(x_0)\rho(x_1),\qquad \rho(x_1)\ge0.
\]
Write $\gal_0$ for the sum defining $\gal$ restricted to $(ij,2k)=1$. It is independent of parity. For each pair $m,n$ the fraction $i/j=n/m$ in lowest terms contributes $(m,n)/\sqrt{mn}$ before division by $D$. Thus $\gal_0\ge S_{\rm gcd}$. To obtain the factor $1/2$ in \eqref{lowerG}, we will also count the other fractions in the same power class.

\noindent\emph{The allowed exponents.}
If $x_0\in K_{2k}^{\times k}$, then its positive real $k$th root $\alpha$ belongs to $K_{2k}$ since $\mu_k\subset K_{2k}$. Every automorphism of this field commutes with complex conjugation. Hence all conjugates of $\alpha$ are real. For odd $k$ this gives $\alpha\in\Q$, so the allowed valuations are precisely the multiples of $k$ at every $q\in\mathcal P_0$.

Suppose now that $k$ is even. All conjugates of $\alpha$ are $\pm\alpha$, so $\alpha^2\in\Q$ and each valuation of $x_0$ is a multiple of $k/2$. Let $\sigma$ generate $\operatorname{Gal}(K_{2k}/K_k)$, so $\sigma(\zeta_{2k})=\zeta_{2k}^{1+k}$. On the allowed $x_0$ we have
\[
 \mathcal D_{2k}(x_0)=1,\qquad
 \mathcal D_{\odd}(x_0)=\frac{\sigma(\alpha)}{\alpha},
\]
since $\alpha\in K_k$ precisely when $x_0\in K_k^{\times k}$.

For every odd prime $q\mid k$, the quadratic Gauss sum
\[
 g_q=\sum_{u\bmod q}\Big(\frac{u}{q}\Big)\zeta_q^u\in K_k,
 \qquad g_q^2=(-1)^{(q-1)/2}q
\]
gives $\sqrt q\in K_{2k}$ since $i\in K_{2k}$. The formula for $g_q^2$ follows from $\ol{g_q}=(-1)^{(q-1)/2}g_q$ and $|g_q|^2=q$ by orthogonality. Thus $\sigma$ fixes $\sqrt q$ if $q\equiv1\bmod4$ and acts by $\sigma(i)/i=(-1)^{k/2}$ if $q\equiv3\bmod4$.

If $k\equiv2\bmod4$, then $\sqrt2\notin K_{2k}$. Otherwise $\zeta_8=(1+i)/\sqrt2$ would lie in $K_{2k}$, whereas $K_{2k}(\zeta_8)=K_{4k}$ has degree two over $K_{2k}$. Since $\sqrt q\in K_{2k}$ for every odd $q\mid k$, an odd power of $\sqrt2$ cannot occur even in a product with these roots. If $4\mid k$, use $\sqrt2=\zeta_8+\zeta_8^{-1}$, whose sign under $\sigma$ is negative exactly when $k\equiv4\bmod8$.

It follows that $x_0\in K_{2k}^{\times k}$ precisely when $\nu_q(x_0)=h_q j_q$ with $j_q\in\ZZ$ independently for each $q\in\mathcal P_0$. For even $k$ the steps $h_q$ and the signs $\epsilon_q=\mathcal D_{\odd}(q^{h_q})$ are as follows. All unlisted signs are positive.
\begin{center}
\begin{tabular}{@{}lcc l@{}}
\toprule
Order & $h_2$ & $h_q$ for odd $q\mid k$ & Primes with $\epsilon_q=-1$\\
\midrule
$k\equiv2\bmod4$ & $k$ & $k/2$ & $q\mid k$, $q\equiv3\bmod4$\\
$k\equiv4\bmod8$ & $k/2$ & $k/2$ & $2$\\
$8\mid k$        & $k/2$ & $k/2$ & None\\
\bottomrule
\end{tabular}
\end{center}
Multiplying the individual roots gives $\mathcal D_{\odd}(x_0)=\prod_q\epsilon_q^{j_q}$. The last column lists exactly the primes for the direct parity test in Section~\ref{averages}. When the list is empty, in particular if $8\mid k$, the two diagonals agree on all positive rationals.

\smallskip
\noindent\emph{Evaluation of the product.}
Put $t_q=q^{-h_q/2}$, taking $h_q=k$ if $k$ is odd. Since $(i,j)=1$, the valuation $h_q j_q$ of $i/j$ contributes $t_q^{|j_q|}$ to $(ij)^{-1/2}$. For $\epsilon=\pm1$ and $0<t<1$ we have
\[
 \sum_{j\in\ZZ}\epsilon^j t^{|j|}=F(\epsilon t),
 \qquad F(t)=\frac{1+t}{1-t}.
\]
Thus, with products over $\mathcal P_0$,
\[
 B_{\rm even}=\prod_q F(t_q),\qquad
 B_{\rm odd}=\prod_q F(\epsilon_qt_q)\quad(2\mid k).
\]
Separating the primes in $\mathcal P_0$ now gives
\[
 \gal=\gal_0
 \begin{cases}
 B_{\rm even}&\text{for even characters},\\
 B_{\rm odd}&\text{for odd characters},
 \end{cases}
 \qquad \gal_{\rm abs}=\gal_0 B_{\rm even}.
\]
In particular $\gal_{\rm abs}=\gal\ge\gal_0$ for even characters, including all characters of odd order.

For even $k\ge4$ we have the sharp bounds
\[
 \frac13\le B_{\rm even}^{-1}\le B_{\rm odd}\le B_{\rm even}\le3,
 \qquad
 \frac{B_{\rm even}}{B_{\rm odd}}
   =\prod_{\epsilon_q=-1}F(t_q)^2\le9 .
\]
Indeed, $F(-t)=1/F(t)$, so it suffices to bound $B_{\rm even}$. For $k=4$ the only prime is $2$ and $t_2=1/2$. Hence $B_{\rm even}=3$ and $B_{\rm odd}=1/3$, giving equality in the ratio bound as well. For $k=6$ we have
\[
 B_{\rm even}=F(1/8)F(3^{-3/2})<\frac97\cdot\frac32=\frac{27}{14}.
\]
For even $k\ge8$ we have $h_q/2\ge k/4\ge2$, whence
\[
 B_{\rm even}\le\prod_{q\ {\rm prime}}\frac{1+q^{-2}}{1-q^{-2}}
 =\frac{\zeta(2)^2}{\zeta(4)}=\frac52.
\]
Thus $1/3$ is best possible in $\gal\ge\gal_0/3$ for odd characters, and $9$ is best possible in the absolute sum bound in \eqref{lowerG}. The latter bound still holds if any further primes outside $\mathcal P_0$ are excluded from $ij$, since this changes only $\gal_0$.

For every $k\ge3$ and $m,n\in\calM$, the local sum in $\gal_0$ at $q\nmid2k$ is $\sum_{\ell\in\ZZ}q^{-|\nu_q(n/m)+k\ell|/2}$. By the triangle inequality it is at least $q^{-|\nu_q(n/m)|/2}F(q^{-k/2})$, strictly so when $\nu_q(n/m)\ne0$. Multiplying gives $\gal_0\ge\mathfrak P_k S_{\rm gcd}$, strictly if $D>1$, where $\mathfrak P_k=\prod_{q\nmid2k} F(q^{-k/2})>1$.

Thus $\gal\ge S_{\rm gcd}/3$ and $\gal_{\rm abs}\le9\gal$. These two bounds suffice for the proof of Theorem~\ref{main}, which the reader may resume in Section~\ref{kernelav}. We next determine the best comparison factors and examine how the ratio varies with the weights.

\subsection{Sharp comparison for odd characters}\label{weighted}
Let $k\ge4$ be even and write $r_q=q^{-1/2}$. Extend the table of Section~\ref{localprod} by setting $h_q=k$ and $\epsilon_q=1$ at $q\nmid2k$. Put
\[
 \mathcal P_-=\{q:\epsilon_q=-1\},\qquad
  \mathfrak c_k=\prod_q F(\epsilon_q q^{-h_q/2})=B_{\rm odd}\mathfrak P_k .
\]
We first allow any finitely supported sequence $a=(a_m)_{m\ge1}$ with $a_m\ge0$ and $D_a=\sum_m a_m^2>0$. Write
\[
 S(a)=\frac1{D_a}\sum_{m,n}a_ma_n\frac{(m,n)}{\sqrt{mn}},\qquad
 \gal_{\rm odd}(a)=\frac1{D_a}\sum_{m,n}a_ma_n
 \sum_{\substack{i,j\ge1\\(i,j)=1}}\frac{\mathcal D_{\odd}(im/(jn))}{\sqrt{ij}} .
\]
For $a=\ind_{\calM}$ these are $S_{\rm gcd}$ and the odd-family value $\gal_{\rm odd}$ of $\gal$.

\begin{proposition}\label{sharpodd}
\textup{(i) Congruent exponents.} Suppose that for each $q\in\mathcal P_-$ the valuations $\nu_q(m)$ are constant modulo $k$ on $\supp a$. Then
\[
 \gal_{\rm odd}(a)\ge\mathfrak c_k S(a),
\]
with equality if and only if $\supp a$ is a singleton. The other primes are unrestricted. In particular the bound holds on all finite sets of integers coprime to $2k$. For fixed $0<\eta<1$ and $0<\lambda<2\sqrt{2(1-\eta)}$, the constant remains optimal even if we restrict to unit weights on sets satisfying all the conclusions of Lemma~\ref{set}. We have
\[
 \mathfrak c_4=\frac12,\qquad
 \min_{\substack{k\ge6\\2\mid k}}\mathfrak c_k
   =\mathfrak c_{12}=\frac{211288}{252215}.
\]
The latter minimum is attained only at $12$. More precisely,
\[
 \mathfrak c_{12}<\frac67<\mathfrak c_6<\frac9{10}<\mathfrak c_k
 \qquad (2\mid k,\ k\ge8,\ k\ne12).
\]

\smallskip
\noindent\textup{(ii) Intervals of exponents.} For each $q\in\mathcal P_-$ fix integers $s_q\ge0$ and $0\le B_q\le h_q=k/2$. Suppose that for every $m\in\supp a$,
\[
 \nu_q(m)\bmod k\ \in\ \{s_q,s_q+1,\ldots,s_q+B_q\}\bmod k
 \qquad(q\in\mathcal P_-).
\]
Then
\[
 \gal_{\rm odd}(a)\ge\mathfrak c_k
 \prod_{q\in\mathcal P_-}\frac{1-r_q^{h_q-B_q}}{1-r_q^{h_q}}\, S(a).
\]
The factor is best possible for each choice of the intervals. If $B_q<h_q$ for every $q\in\mathcal P_-$, equality holds precisely for equal positive weights on a set
\[
 \left\{m_0\prod_{q\in\mathcal P_-}q^{i_q}:\ i_q\in\{0,B_q\}\right\},
 \qquad m_0\ge1,\qquad \nu_q(m_0)\equiv s_q\pmod k\quad(q\in\mathcal P_-),
\]
with zero weight elsewhere. If some $B_q=h_q$, the factor is zero and the equality criterion is given in Section~\ref{vanishsec}.

On squarefree indices, with no coprimality restriction, the optimal factor is
\[
 \mathfrak d_k=\mathfrak c_k
 \prod_{q\in\mathcal P_-}\frac{1-r_q^{h_q-1}}{1-r_q^{h_q}}.
\]
In particular $\mathfrak d_4=1-1/\sqrt2$ and
$\mathfrak d_4<\mathfrak d_6<3/4<\mathfrak d_k$ for every even $k\ge8$.

\smallskip
\noindent\textup{(iii) The full blocks.} Fix $A,u,\gamma,\eta$ as in the proof of Lemma~\ref{set} and take unit weights on the full Cartesian product of the block configurations. Write
\[
 U=\log N,\quad V_0=\log_2N,\quad W_0=\log_3N,\quad
 J_*=\lceil V_0^\eta\rceil,\quad J^*=\lfloor V_0^\gamma\rfloor .
\]
For $\beta=k/2-1$ and $\varrho=u^{-\beta}$ put
\[
 R_k=\frac{\gal_{\rm odd}}{\mathfrak c_k S_{\rm gcd}},\qquad
 \kappa_\beta(u)=\frac1{u-1}\int_1^u x^{-\beta}\,dx,\qquad
 C_\beta(A,u)=\frac{A\kappa_\beta(u)}{1-\varrho} .
\]
For $\alpha\ge0$ define
\[
 m_\alpha=\frac{\int_1^u x^{-\alpha}\log x\,dx}{\int_1^u x^{-\alpha}\,dx},
 \qquad \Delta_\beta(u)=m_0-m_\beta.
\]
Then, as $N\to\infty$,
\begin{equation}\label{blockasymp}
 \frac{R_k-1}{L_k(N)}
 =1-\frac{2\varrho}{(1-\varrho)J_*}+\mathcal E_k(N),
 \qquad
 L_k(N)=C_\beta(A,u)\frac{U^{1-\beta}\varrho^{J_*}}{J_*^2 V_0^\beta W_0},
\end{equation}
where the remainder satisfies
\[
 \mathcal E_k(N)\sim
 \frac{3\varrho(1+\varrho)}{(1-\varrho)^2J_*^2}+\frac{\Delta_\beta(u)}{V_0},
 \qquad \Delta_\beta(u)>0 .
\]
In particular, for odd quartic characters,
\begin{equation}\label{quarticasymp}
 \frac{\gal_{\rm odd}}{S_{\rm gcd}}-\frac12
 =\frac{Au\log u}{2(u-1)^2}\,
      \frac{u^{-J_*}}{J_*^2 V_0 W_0}
      \left(1-\frac{2}{(u-1)J_*}+\mathcal E_4(N)\right),
\end{equation}
where
\[
 \mathcal E_4(N)\sim\frac{3(u+1)}{(u-1)^2J_*^2}
 +\frac1{V_0}\left(\frac{u+1}{2(u-1)}\log u-1\right).
\]
\smallskip
\noindent\textup{(iv) Nonnegative weights on the full blocks.}
Let $\Omega$ be the full product in \textup{(iii)}, $D=|\Omega|$, and let $a$ be any nonzero nonnegative vector on $\Omega$. Write
\[
 R_k(a)=\frac{\gal_{\rm odd}(a)}{\mathfrak c_k S(a)},\qquad
 H(a)=\log\frac{D\max_{\xi\in\Omega}a_\xi}{\sum_{\xi\in\Omega}a_\xi},
 \qquad Q_j=u^jUV_0,\qquad
 \Lambda_j=\sqrt{\frac{h_jP_j}{Q_j}} .
\]
Write $J=J_*$ and $H=H(a)$. Uniformly in $a$ we have
\begin{equation}\label{weightederror}
 \frac{|R_k(a)-R_k|}{L_k(N)}
 \ll\frac{H+1}{\Lambda_J},\qquad
 \Lambda_J\asymp\frac1J\sqrt{\frac{U}{V_0 W_0}} .
\end{equation}
For the positive part $x_+=\max\{x,0\}$ we have the further bound
\begin{equation}\label{upperweight}
 \left(\frac{R_k(a)-R_k}{L_k(N)}\right)_+
 \ll\sqrt{\frac{H+1}{h_J}}+\frac{H+1}{h_J}+\frac1{\Lambda_J}.
\end{equation}
The implied constants in \textup{(iii)} and \textup{(iv)} may depend on $k,A,u,\gamma,\eta$.

Put $E_J=J^{-2}+V_0^{-1}$. Combining \eqref{weightederror} with \eqref{blockasymp} gives
\[
\begin{array}{rcl}
 H=o(\Lambda_J) &\Longrightarrow& (R_k(a)-1)/L_k(N)\to 1,\\[2pt]
 H=o(\Lambda_J/J) &\Longrightarrow& (R_k(a)-1)/L_k(N)=1-2\varrho/((1-\varrho)J)+o(J^{-1}),\\[2pt]
 H=o(\Lambda_J E_J) &\Longrightarrow& (R_k(a)-R_k)/L_k(N)=o(E_J).
\end{array}
\]
In particular the last condition preserves the asymptotic for $\mathcal E_k(N)$. In each line replacing $o$ by $O$ in the hypothesis invalidates the uniform conclusion, both for indicators of subsets and for strictly positive weights. At $H\asymp\Lambda_J$ the first limit can be $\varrho$. On the other hand,
\[
 H=o(h_J)\quad\Longrightarrow\quad
 \limsup_{N\to\infty}\frac{R_k(a)-1}{L_k(N)}\le1 .
\]
For both classes of weights there are examples with $H\asymp h_J$ for which the limit exists and exceeds one.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{sharpodd}, parts \textup{(i)}--\textup{(iii)}]
\emph{The weighted comparison.}
Fix $m,n$ and put $d_q=\nu_q(n/m)$. By the local description of $\mathcal D_{\odd}$, a nonzero term requires $\nu_q(i/j)=d_q+h_q\ell$ for some $\ell\in\ZZ$ at each $q$. Its local sign is $\epsilon_q^\ell$. Since $(i,j)=1$, this valuation determines both exponents. Thus
\[
 H_q(d)=\sum_{\ell\in\ZZ}\epsilon_q^\ell r_q^{|d+h_q\ell|},
 \qquad
 \sum_{(i,j)=1}\frac{\mathcal D_{\odd}(im/(jn))}{\sqrt{ij}}
 =\prod_q H_q(d_q).
\]
Indeed, outside the primes dividing $2kmn$ the sum of the absolute local terms is $F(q^{-k/2})=1+O(q^{-k/2})$, proving absolute convergence. At every prime $H_q(0)=F(\epsilon_q r_q^{h_q})>0$.

If $\epsilon_q=1$, the triangle inequality gives
\[
 H_q(d)\ge r_q^{|d|}\sum_{\ell\in\ZZ}r_q^{h_q|\ell|}
 =r_q^{|d|}H_q(0).
\]
For $d\ne0$ the term with $\ell=-\operatorname{sgn}(d)$ gives strict inequality. If $q\in\mathcal P_-$, then $2h_q=k$ and $H_q(d+h_q)=-H_q(d)$. For $m,n\in\supp a$ the congruence hypothesis gives $H_q(d_q)=H_q(0)$, which again exceeds $r_q^{|d_q|}H_q(0)$ when $d_q\ne0$. Multiplying and using $\prod_q r_q^{|d_q|}=(m,n)/\sqrt{mn}$ gives the desired bound for each pair, strictly for $m\ne n$. Summation with the nonnegative weights proves the comparison and the equality criterion.

\smallskip
\noindent\emph{Intervals of exponents.}
Suppress the subscript $q$ and put $T(d)=H(d)/H(0)$. The identity
\[
 H(d)=\frac1h\sum_{\zeta^h=\epsilon}
 \zeta^{-d}\frac{1-r^2}{|1-r\zeta|^2}
\]
follows by expanding the Poisson kernel as $\sum_{n\in\ZZ}r^{|n|}\zeta^n$ and averaging. In particular $[T(i-j)]_{i,j}$ is positive semidefinite on any finite list of integers, for either sign and any positive step $h$. We shall also use this fact with a step smaller than $h_q$.

At a prime with negative sign, $T$ is even and $T(d+h)=-T(d)$. Summing the two geometric tails gives
\[
 T(d)=\frac{r^d-r^{h-d}}{1-r^h}\qquad(0\le d\le h).
\]
Write $\nu_q(m)\equiv s_q+i_m\bmod 2h$ with $0\le i_m\le b=B_q$. For $d=|i_m-i_n|$ we have $T(d_q)=T(d)$ and $|d_q|\ge d$, since $d\le h$. This also covers an interval crossing zero modulo $k$. Put $\alpha_b=(1-r^{h-b})/(1-r^h)$. Then
\[
 T(d)-\alpha_b r^d=\frac{r^{h-b}}{1-r^h}(r^d-r^{b-d})\qquad(0\le d\le b).
\]
For $b=0$ the difference is zero. For $b\ge1$ it is the normalized negative-sign kernel with step $b$ multiplied by $r^{h-b}(1-r^b)/(1-r^h)$. Thus, in positive semidefinite order on $\supp a$,
\[
 [T_q(d_q)]_{m,n}\succeq \alpha_b [r^{|i_m-i_n|}]_{m,n}\succeq0.
\]
The last matrix is positive semidefinite by the Poisson kernel formula for $r^{|i-j|}$.

Apply the Schur product theorem to replace each negative-sign factor in the entrywise product by the matrix on the right. Each replacement can only decrease the quadratic form. Only finitely many normalized factors differ from the all-ones matrix. After the replacements, all entries are nonnegative. We may now use $r^d\ge r^{|d_q|}$ at these primes and the entrywise comparison in part~(i) at all other primes. This proves the inequality in part~(ii).

For sharpness use unit weights on all products formed by taking the actual exponents $s_q,s_q+B_q$ at each negative-sign prime and zero elsewhere. Keep just one exponent when $B_q=0$. For $b>0$ the quotient of the two local sums on the endpoints is $(1+T(b))/(1+r^b)=\alpha_b$. For $b=0$ the quotient is $1=\alpha_0$. The quadratic forms factor over the primes, so the asserted constant is attained. Common multiplication of the indices leaves both forms unchanged. In particular the displayed supports in part~(ii) give equality. Taking $s_q=0$ and $B_q=1$ gives the squarefree claim.

Suppose now that $B_q<h_q$ for all $q\in\mathcal P_-$ and that equality holds. Every $\alpha_{B_q}$ is positive. The final entrywise comparison is strict for a pair with distinct valuations at any positive-sign prime. Thus these valuations are fixed on the support. At each negative-sign prime write
\[
 \nu_q(m)=s_q+kt_q(m)+i_q(m),\qquad 0\le i_q(m)\le B_q,\quad t_q(m)\in\ZZ .
\]
If $t_q(m)\ne t_q(n)$, the actual distance exceeds $|i_q(m)-i_q(n)|$ since $2B_q<k$. This again gives strict inequality. Hence $t_q(m)$ is constant on the support, even for an interval crossing zero modulo $k$.

Extend the weights by zero to the whole product of the intervals $[0,B_q]\cap\ZZ$ in the $i_q$ coordinates. We omit coordinates for which $B_q=0$. In a remaining coordinate with $b=B_q>0$ write the local matrix as $A_q+\mathsf R_q$, where $A_q=\alpha_b[r^{|i-l|}]_{0\le i,l\le b}$ is positive definite by the Poisson kernel integral. The root average above shows that the nullspace of $\mathsf R_q$ consists of the coefficient vectors of polynomials of degree at most $b$ vanishing at every root of $z^b=-1$. Thus
\[
 \ker \mathsf R_q=\operatorname{span}\{\mathbf e_0+\mathbf e_b\}.
\]
In the expansion of $\bigotimes_q(A_q+\mathsf R_q)-\bigotimes_q A_q$, all terms are positive semidefinite. Equality forces the weight vector to lie in the kernel of every term containing a single $\mathsf R_q$. As all the other factors in such a term are invertible, the vector must be a multiple of the tensor product of the endpoint vectors. In particular all lower endpoints occur, so $s_q+kt_q(m)\ge0$. This gives exactly the stated classification, including the singleton when all coordinates are fixed.

\smallskip
\noindent\emph{The constants.}
At $k=4$ we have
\[
 \mathfrak P_4=\frac{\zeta(2)^2}{\zeta(4)F(1/4)}=\frac32,\qquad
 \mathfrak c_4=F(-1/2)\mathfrak P_4=\frac12 .
\]
At $k=12$ the sign is negative at $2$ and positive at $3$. Since $\zeta(6)^2/\zeta(12)=715/691$, we obtain
\[
 \mathfrak c_{12}
 =\frac{F(-1/8)F(1/27)}{F(1/64)F(1/729)}
    \frac{\zeta(6)^2}{\zeta(12)}
 =\frac{98}{117}\cdot\frac{63}{65}\cdot\frac{728}{730}
    \cdot\frac{715}{691}
 =\frac{211288}{252215}<\frac67 .
\]
At $k=6$ we have $B_{\rm odd}=F(1/8)/F(3^{-3/2})>(9/7)(2/3)=6/7$. Only the factor at $3$ changes in the product $\zeta(3)^2/\zeta(6)$. Thus
\[
 \mathfrak c_6
 =\frac{F(-3^{-3/2})}{F(3^{-3})}\frac{\zeta(3)^2}{\zeta(6)}
 =\left(1-\frac{3\sqrt3}{14}\right)\frac{\zeta(3)^2}{\zeta(6)}
 <\frac{881}{1400}\left(\frac{241}{200}\right)^2\frac{64}{65}<\frac9{10},
\]
where $\sqrt3>173/100$, $\zeta(6)>65/64$ and
$\zeta(3)<\sum_{n=1}^6 n^{-3}+1/72<241/200$.

Since $\mathfrak P_k>1$, it remains to show that $B_{\rm odd}>9/10$ for even $k\ge8$ other than $12$. There are no negative signs at $k=8,10$. For $k\ge14$, if $2$ has negative sign, then $k\ge20$ and no other sign is negative, so $B_{\rm odd}\ge F(-1/32)=31/33$. Otherwise all negative signs occur at odd primes. Using $F(-t)\ge1-2t$ and $t_q\le q^{-7/2}$ there, we find
\[
 B_{\rm odd}\ge1-2\sum_{n\ge3}n^{-7/2}
 \ge1-2\left(3^{-7/2}+\int_3^\infty t^{-7/2}\,dt\right)
 =1-\frac{22}{135\sqrt3}>\frac9{10}.
\]

\smallskip
For squarefree indices the ordering changes. At order four
\[
 \mathfrak d_4=\frac{1}{2(1+2^{-1/2})}=1-\frac1{\sqrt2}.
\]
The bounds for $\mathfrak c_6$ give
\[
 \frac47<\mathfrak d_6=\frac{2\mathfrak c_6}{3(1-3^{-3/2})}
 <\frac{3}{5(1-3^{-3/2})}<\frac34 .
\]
Here $3^{-3/2}<1/5$. At order twelve we have
\[
 \mathfrak d_{12}=\frac{211288}{252215}\frac{1-2^{-5/2}}{1-2^{-3}}>\frac34 .
\]
For $k=8,10$ the product in part~(ii) is empty. For $k\ge14$ with $2\in\mathcal P_-$ its only factor exceeds $15/16$, since $h_2\ge10$. In the remaining cases $k\ge14$, all the primes in the product are odd and $h_q\ge7$. Consequently
\[
 \frac{\mathfrak d_k}{\mathfrak c_k}
 \ge 1-\sum_{n\ge3}n^{-3}\ge\frac{49}{54}.
\]
Together with $\mathfrak c_k>9/10$ for $k\ge8$, $k\ne12$, these estimates prove the last assertion of part~(ii).

\smallskip
\noindent\emph{The local matrices.}
We now use unit weights on a nonempty set $\calM$ of divisors of $M_0^2$, with $M_0$ squarefree and coprime to $2k$. For $q\mid M_0$ let $r=r_q$. For $a,b\in\{0,1,2\}$ and $d=|a-b|$, summing the two geometric tails of $H_q(d)$ gives the local matrices
\[
 K_q(a,b)=r^d,\qquad T_q(a,b)=\frac{H_q(d)}{H_q(0)}=\frac{r^d+r^{k-d}}{1+r^k}.
\]
Let $\mathbf v$ be the indicator of the exponent vectors of $\calM$ in $\{0,1,2\}^{\mathcal Q}$, where $\mathcal Q$ is the set of prime divisors of $M_0$. Write $K_*=\bigotimes_{q\mid M_0}K_q$ and $T_*=\bigotimes_{q\mid M_0}T_q$. The local sum at every $q\nmid2kM_0$ is exactly $F(q^{-k/2})$. Including these factors gives
\[
 D S_{\rm gcd}=\mathbf v^t K_*\mathbf v,\qquad
 D\gal_{\rm odd}=\mathfrak c_k\,\mathbf v^t T_*\mathbf v .
\]
The lower bound uses entrywise comparison and $\mathbf v\ge0$. In fact $T_q-K_q$ has zero diagonal and positive off-diagonal entries, so it is not positive semidefinite.

For the upper bound, write $x=r^2$ and $y=r^{k-2}=q^{-\beta}$. The leading principal minors of $K_q$ are $1,1-x,(1-x)^2$, so $K_q$ is positive definite. Direct multiplication gives
\[
 (1+xy)K_q^{-1}T_q=
 \begin{pmatrix}
  1&ry&y\\
  0&1-xy&0\\
  y&ry&1
 \end{pmatrix}.
\]
Expanding the characteristic determinant along the middle row shows that the eigenvalues of $K_q^{-1}T_q$ are
\[
 \frac{1+y}{1+xy},\qquad\frac{1-y}{1+xy},\qquad
 \frac{1-xy}{1+xy}.
\]
Since $K_q^{-1}T_q$ is similar to $K_q^{-1/2}T_qK_q^{-1/2}$, we have
\[
 0\prec T_q\preceq a_q K_q,\qquad a_q=\frac{1+y}{1+xy},
\]
where $\preceq$ denotes positive semidefinite order and $a_q$ is the least possible scalar. Tensor products preserve this comparison, since $(B-A)\otimes C\succeq0$ for $A\preceq B$ and $C\succeq0$. Since $\log a_q\le q^{-\beta}$ and $\beta\ge1$, the blocks of Lemma~\ref{set} give
\[
 0\le\log\frac{\gal_{\rm odd}}{\mathfrak c_k S_{\rm gcd}}
 \le\sum_{q\mid M_0}\log a_q
 \le\sum_{q\mid M_0}\frac1q
 \le\sum_j\frac{P_j}{u^jUV_0}\ll_u V_0^{\gamma-1}=o(1).
\]

\smallskip
\noindent\emph{Upper bound for the error.}
To count only the exponents that differ from one, put $L_q=\operatorname{diag}(a_q,1,a_q)$ and $\ell_q=2+y(1+x)$. We have
\[
 L_qK_qL_q-T_q=
 \frac{y(1-x)}{(1+xy)^2}
 \begin{pmatrix}
 \ell_q&0&-(1-x)\\
 0&0&0\\
 -(1-x)&0&\ell_q
 \end{pmatrix}\succeq0 ,
\]
since $\ell_q>1-x$. Thus $T_*\preceq L_* K_* L_*$ for $L_*=\bigotimes_{q\mid M_0}L_q$. The diagonal entry of $L_*$ at $m$ is
\[
 \prod_{\substack{q\mid M_0\\\nu_q(m)\ne1}}a_q .
\]
If these entries are at most $\Lambda_0$ on $\calM$, then $0\le L_*\mathbf v\le \Lambda_0\mathbf v$ entrywise. As every entry of $K_*$ is nonnegative,
\[
 \frac{\gal_{\rm odd}}{\mathfrak c_k S_{\rm gcd}}
 \le\frac{(L_*\mathbf v)^tK_*(L_*\mathbf v)}{\mathbf v^tK_*\mathbf v}
 \le \Lambda_0^2 .
\]
For instance, if at most $J_0$ exponents differ from one, we may take $\Lambda_0=(1+q_{\min}^{-\beta})^{J_0}$ with $q_{\min}=\min_{q\mid M_0}q$ when $M_0>1$.

In the construction of Lemma~\ref{set}, exactly $2h_j$ exponents differ from one in $I_j$. The preceding argument gives
\[
 0\le\log R_k\le 4\sum_{j=J_*}^{J^*} h_j(u^jUV_0)^{-\beta}
 \le \frac{2A}{1-u^{-\beta}}\,
       \frac{U^{1-\beta}u^{-\beta J_*}}{J_*^2V_0^\beta W_0}.
\]
This bound holds for every nonempty subset of the configurations. For the expansion in \eqref{blockasymp} we use all configurations in each block and take their Cartesian product.

\smallskip
\noindent\emph{Interpolation in one block.}
Fix $J_*\le j\le J^*$ and abbreviate
\[
 I_j=(Q,uQ],\qquad Q=u^jUV_0,\qquad P=P_j,\qquad h=h_j .
\]
All sums and products over $q$ in the block are over primes. The estimates in Lemma~\ref{set} give, uniformly in $j$,
\begin{equation}\label{blockscales}
 P\sim (u-1)Q/V_0,\qquad h\sim\frac{AU}{2j^2W_0},\qquad
 h/P=o(1),\quad hP/Q\longrightarrow\infty .
\end{equation}
Indeed, $j\le V_0^\gamma$ and $U=e^{V_0}$. In particular $P>4h$ for large $N$.

For $0\le t\le1$ let
\[
 M_{q,t}=(1-t)K_q+tT_q
   =\begin{pmatrix}1&b_q&c_q\\ b_q&1&b_q\\ c_q&b_q&1\end{pmatrix},
 \qquad
 \mathcal Z_j(t)=\sum_{\boldsymbol\xi,\boldsymbol\omega}
      \prod_{q\in I_j} M_{q,t}(\xi_q,\omega_q).
\]
Each row of the ordered pair has $h$ zeros, $h$ twos and $P-2h$ ones. Dividing each product by $\mathcal Z_j(t)$ defines a probability $\mathbb P_t$ on these pairs. Since the set of vectors is a Cartesian product over the blocks, the two quadratic forms give
\begin{equation}\label{blocklog}
 \log R_k=\sum_{j=J_*}^{J^*}
       \int_0^1\frac{\mathcal Z'_j(t)}{\mathcal Z_j(t)}\,dt .
\end{equation}
The estimates for this block are uniform in $j$ and $t$. A dot denotes differentiation in $t$. Directly from the two local matrices,
\begin{equation}\label{localchange}
 \begin{aligned}
 \dot b_q&=\frac{q^{-\beta-1/2}(1-q^{-1})}{1+q^{-\beta-1}},
 & q^{-1/2}&\le b_q\le 2q^{-1/2},\\
 \dot c_q&=\frac{q^{-\beta}(1-q^{-2})}{1+q^{-\beta-1}},
 & q^{-1}&\le c_q\le 2q^{-1}.
 \end{aligned}
\end{equation}

\smallskip
\noindent\emph{Columns with exponent difference two.}
Write $\pi_q(i,l)=\mathbb P_t((\xi_q,\omega_q)=(i,l))$ and let $n_{il}$ count columns of type $il$. Set
\[
 a=n_{12},\qquad b=n_{10},\qquad
 z=a+b=n_{01}+n_{21},\qquad v=n_{02}+n_{20}.
\]
The two expressions for $z$ agree because the rows have the same number of ones. There are $2z$ columns with difference one. For $w_q=(\pi_q(0,2)+\pi_q(2,0))/c_q$ we shall prove
\begin{equation}\label{columnmass}
 0\le 1-\frac{P w_q}{2h}\ll_u\sqrt{\frac Q{hP}}\quad(q\in I_j),
 \qquad
 \sum_{q\in I_j}\left|w_q-\frac{2h}{P}\right|\ll_u \sqrt{\frac{hQ}{P}} .
\end{equation}
The second bound is $o(h)$ by \eqref{blockscales}. The two column types contribute $\sum_q\dot c_q w_q$ to $\mathcal Z_j^\prime/\mathcal Z_j$.

For fixed $q$, the matrix with entries $\pi_q(i,l)/M_{q,t}(i,l)$ is positive semidefinite. Indeed, let $\mathbf v_i$ indicate the rows on the remaining primes that can be completed by inserting $i$ at $q$. The entries are
\[
 \frac{1}{\mathcal Z_j(t)}\,
 \mathbf v_i^\top\Big(\bigotimes_{\substack{p\in I_j\\p\ne q}} M_{p,t}\Big)\mathbf v_l .
\]
Each factor is a convex combination of two positive definite matrices. Cauchy--Schwarz now gives
\[
 w_q\le 2\sqrt{\pi_q(0,0)\pi_q(2,2)}
 \le \pi_q(0,0)+\pi_q(2,2),\qquad
 \pi_q(1,i)\le b_q\sqrt{\pi_q(1,1)\pi_q(i,i)}\quad(i=0,2).
\]
Fix the positions and types of all off-diagonal columns. Every assignment of the remaining diagonal types with the prescribed counts has the same weight. There are $P-2z-v$ diagonal positions. Of these, exactly $2h-z-v$ have type $00$ or $22$, by counting zeros and twos in the first row. At a given position the conditional probability of one of these two types is therefore either zero or
\[
 \frac{2h-z-v}{P-2z-v}\le\frac{2h}{P}.
\]
Indeed, the denominator is positive since $P>4h$, and the inequality reduces to $(P-4h)z+(P-2h)v\ge0$. Averaging and applying the preceding Gram matrix bounds gives
\begin{equation}\label{columnupper}
 0\le w_q\le\frac{2h}{P},\qquad
 \E_t v\le 4h/Q,\qquad \E_t z\le4\sqrt{hP/Q}.
\end{equation}
For the last two estimates sum over $q$ and apply Cauchy--Schwarz with \eqref{localchange} and $\sum_q\pi_q(i,i)\le h$ for $i=0,2$. In particular $\E_t(z+v)=o(h)$.

\smallskip
\noindent\emph{Two exchanges.}
First mark columns $00$ and $11$ at primes $q,p$ and interchange their second entries. The new columns are $01,10$ and the weight is multiplied by $b_q b_p\ge 1/(uQ)$. Divide the new weight by $(z+1)^2$. In the output, $z'=z+1$ and there are $n'_{01}n'_{10}\le(z')^2$ reverse markings. Writing $q:il$ for the event $(\xi_q,\omega_q)=(i,l)$, we obtain
\[
 \frac1{uQ}\E_t\frac{n_{00}n_{11}}{(z+1)^2}
 \le\E_t\frac{\sum_{q:00,\,p:11}b_q b_p}{(z+1)^2}
 =\E_t\left[\ind_{\{z>0\}}\frac{n_{01}n_{10}}{z^2}\right]\le1,
\]
with the last integrand defined to be zero at $z=0$.
Since $n_{11}\ge P-4h$ and $n_{00}\le h$, Cauchy--Schwarz and \eqref{blockscales} imply
\begin{equation}\label{inverseswitch}
 \E_t\frac{n_{00}}{z+2}
 \le\left(h\,\E_t\frac{n_{00}}{(z+1)^2}\right)^{1/2}
 \le \sqrt{\frac{huQ}{P-4h}}=o(h).
\end{equation}

Next interchange the second entries in $00,12$ to obtain $02,10$. The weight is multiplied by $c_q$ at the former $00$ column, and is unchanged at the other column. Divide the output weight by $c_q(b+1)$. For a given output with $n'_{10}>0$, each $02$ column has $n'_{10}=b+1$ possible partners in the reverse exchange. If $n'_{10}=0$ there is no reverse marking. Combining this exchange with $22,10\mapsto20,12$ and keeping the first position $q$ fixed gives
\[
 \begin{aligned}
 w_q&\ge
 \frac{\mathbb P_t(q:02,\,b>0)+\mathbb P_t(q:20,\,a>0)}{c_q}\\
 &=\E_t\left(\ind_{\{q:00\}}\frac{a}{b+1}+
              \ind_{\{q:22\}}\frac{b}{a+1}\right).
 \end{aligned}
\]
The restrictions $b>0$ and $a>0$ are essential for equality. For $h=1$, an output containing $02$ but no $10$ must have one $20$ and all remaining columns of type $11$. The same pairs account for $20$ without $12$. After summation over $q$, removing the restrictions would increase the probability sum with weights $1/c_q$ by $2(P-1)\sum_q c_q/\mathcal Z_j(t)$.

Counting zeros and twos in the second row gives $n_{00},n_{22}\ge m:=(h-z-v)_+$. Also
\[
 \frac{a}{b+1}+\frac{b}{a+1}
 =(z+1)\left(\frac1{b+1}+\frac1{a+1}\right)-2
 \ge\frac{2z}{z+2}.
\]
Let $\mathcal A_q$ denote the event that column $q$ is diagonal. Condition on the locations and types of all off-diagonal columns in the input to the exchanges. The conditional means of $\ind_{\{q:ii\}}$ for $i=0,2$ are $\ind_{\mathcal A_q}n_{ii}/(P-2z-v)$, while $a,b,z,v$ are fixed. It follows that
\[
 w_q\ge\frac1P\E_t\left(\ind_{\mathcal A_q}m\frac{2z}{z+2}\right).
\]
For the complementary event the Gram inequalities give
\[
 \mathbb P_t(\mathcal A_q^c)
 \le 2b_q\big(\sqrt{\pi_q(0,0)}+\sqrt{\pi_q(2,2)}\big)+c_q w_q
 \le8\sqrt{\frac h{PQ}}+\frac{4h}{PQ}.
\]
Since $h-m\le z+v$ and $m\le n_{00}$, we obtain
\[
 0\le1-\frac{Pw_q}{2h}
 \le \mathbb P_t(\mathcal A_q^c)+\frac{\E_t(z+v)}h+
 \frac2h\E_t\frac{n_{00}}{z+2}
 \ll_u\sqrt{\frac Q{hP}},
\]
by \eqref{columnupper} and \eqref{inverseswitch}, using $8h\le P<Q$ for all sufficiently large $N$. Summing gives the second assertion of \eqref{columnmass}.

We record a bound for the total deficit with explicit constants. Sum the fixed-position exchange inequality before conditioning. The right side is at least $2\E_t m-4\E_t(m/(z+2))$, so
\[
 \sum_q\left|w_q-\frac{2h}{P}\right|
 =2h-\sum_q w_q
 \le 2\E_t(z+v)+4\E_t\frac{n_{00}}{z+2}
 \le 8\sqrt{\frac{hP}{Q}}+\frac{8h}{Q}+4\sqrt{\frac{huQ}{P-4h}} .
\]

\smallskip
\noindent\emph{The logarithmic derivative.}
Differentiating the finite sum defining $\mathcal Z_j(t)$ gives
\[
 \frac{\mathcal Z'_j(t)}{\mathcal Z_j(t)}
 =\sum_q\dot c_q w_q+
   \sum_q\frac{\dot b_q}{b_q}\,
        \mathbb P_t(|\xi_q-\omega_q|=1).
\]
By \eqref{localchange}, $0\le q^{-\beta}-\dot c_q\le2Q^{-\beta-2}$ and $0\le\dot b_q/b_q\le Q^{-\beta}$. The second sum lies between zero and $2Q^{-\beta}\E_t z$. The first sum falls short of $(2h/P)\sum_q q^{-\beta}$ by at most $Q^{-\beta}(2h-\sum_qw_q+4h/Q^2)$. Taking the larger of the two bounds gives
\[
 \left|\frac{\mathcal Z'_j(t)}{\mathcal Z_j(t)}
 -\frac{2h}{P}\sum_{q\in I_j}q^{-\beta}\right|
 \le Q^{-\beta}\left(8\sqrt{\frac{hP}{Q}}+\frac{8h}{Q}
          +4\sqrt{\frac{huQ}{P-4h}}+\frac{4h}{Q^2}\right).
\]
We shall also use this estimate on subsets of a block. The column estimates above used only $Q<q\le uQ$ and the size conditions on $P,h$. For any set $\mathcal I$ of $P$ primes in this interval with $8h\le P<Q$ and $\Lambda=\sqrt{hP/Q}\to\infty$, let $\mathcal R(\mathcal I,h)$ be the ratio of the quadratic forms for $\bigotimes T_q$ and $\bigotimes K_q$ on all rows with $h$ zeros and $h$ twos, with unit weights. Integration gives
\begin{equation}\label{partialblock}
 \log\mathcal R(\mathcal I,h)
 =\frac{2h}{P}\sum_{q\in\mathcal I} q^{-\beta}
     +O_{k,u}\left(\frac{hQ^{-\beta}}{\Lambda}\right).
\end{equation}
Indeed $\Lambda^2\le h$ and $P-4h\ge P/2$. No prime number theorem for $\mathcal I$ is required.

For the full block the main term is $\asymp_{k,u} hQ^{-\beta}$. Replacing $2h$ in this term by $AU/(j^2W_0)$ costs a relative error $O(1/h)$. For every fixed $B>0$, uniformly in $j,t$,
\[
 \sqrt{\frac{Q}{hP}}+Q^{-2}+\frac1h\ll_B V_0^{-B},
\]
by \eqref{blockscales}, $U=e^{V_0}$ and $j\le V_0^\gamma$. This also covers $\beta=1$, where the ratio $T_q(0,2)/K_q(0,2)$ tends to two.

\smallskip
\noindent\emph{The mean over a prime block.}
For $\alpha=0,\beta$, partial summation with
$\pi(x)=\operatorname{li}(x)+O(x/\log^3 x)$, which follows for example from \cite[Corollary~1.3]{JY}, gives
\[
 \sum_{q\in I_j}q^{-\alpha}
 =Q^{1-\alpha}\left(\int_1^u\frac{x^{-\alpha}}{\log(Qx)}\,dx
                 +O_{k,u}((\log Q)^{-3})\right).
\]
Put $\ell_j=\log Q=V_0+W_0+j\log u$. Expanding the integral gives
\[
 \sum_{q\in I_j}q^{-\alpha}
 =\frac{Q^{1-\alpha}}{\ell_j}\left(\int_1^u x^{-\alpha}\,dx\right)
 \left(1-\frac{m_\alpha}{\ell_j}+O_{k,u}(\ell_j^{-2})\right).
\]
On dividing by the formula for $\alpha=0$ we obtain
\[
 \frac1P\sum_{q\in I_j}q^{-\beta}
 =\kappa_\beta(u)Q^{-\beta}
 \left(1+\frac{\Delta_\beta(u)}{\ell_j}+O_{k,u}(\ell_j^{-2})\right).
\]
The correction is positive since
\[
 2(u-1)\left(\int_1^u x^{-\beta}\,dx\right)\Delta_\beta(u)
 =\int_1^u\!\int_1^u(\log x-\log y)(y^{-\beta}-x^{-\beta})\,dx\,dy>0.
\]

\smallskip
\noindent\emph{Summation over the blocks.}
Write $J=J_*$. By \eqref{blocklog} the contribution of block $j$ to $\log R_k$ is
\[
 \frac{A\kappa_\beta(u)U^{1-\beta}\varrho^j}{j^2 V_0^\beta W_0}
 \left(1+\frac{\Delta_\beta(u)}{\ell_j}+O(V_0^{-2})\right).
\]
For $j=J+l$ the difference $|\ell_j^{-1}-\ell_J^{-1}|$ is at most $l\log u/V_0^2$. Since $\sum_{l\ge0}l\varrho^l<\infty$, we may replace $\ell_j$ by $\ell_J$ in the correction term at a total cost $O(L_k(N)V_0^{-2})$. The normalized tail beyond $J^*-J$ is $O(\varrho^{J^*-J+1})$. This and $L_k(N)$ are both $O_B(V_0^{-B})$ for every fixed $B>0$, since $0<\eta<\gamma<1$ and $\beta\ge1$. In particular $\log R_k=O(L_k(N))$, so replacing $\log R_k$ by $R_k-1$ after summation costs $O(L_k(N)^2)$. We conclude that
\[
 \frac{R_k-1}{L_k(N)}
 =\left(1+\frac{\Delta_\beta(u)}{\ell_J}\right)
 (1-\varrho)\sum_{l\ge0}\frac{\varrho^l}{(1+l/J)^2}+O(V_0^{-2}).
\]

For $n\ge1$ put $\mu_n=(1-\varrho)\sum_{l\ge0}l^n\varrho^l$. For $x\ge0$ and every integer $m\ge1$,
\[
 \frac{1}{(1+x)^2}-\sum_{n=0}^m(-1)^n(n+1)x^n
 =(-1)^{m+1} x^{m+1}\frac{m+2+(m+1)x}{(1+x)^2}.
\]
Thus the weighted error on taking $x=l/J$ is at most $(m+2)\mu_{m+1}/J^{m+1}$, including the terms $l\ge J$. Since $W_0=o(J)$, we have $\ell_J^{-1}=V_0^{-1}+O(J/V_0^2)$. For every fixed $m\ge1$ this gives
\[
 \frac{R_k-1}{L_k(N)}
 =1+\sum_{n=1}^m\frac{(-1)^n(n+1)\mu_n}{J^n}
   +\frac{\Delta_\beta(u)}{V_0}
   +O_m\left(J^{-m-1}+\frac1{JV_0}+\frac{J}{V_0^2}\right).
\]
For $m=\lfloor1/\eta\rfloor$ the error is $o(V_0^{-1})$. If $1/\eta$ is an integer, the final term in the finite sum is of the same order as $V_0^{-1}$ and must be retained.

\smallskip
\noindent\emph{The remainder after two terms.}
Since $\mu_1=\varrho/(1-\varrho)$ and $\mu_2=\varrho(1+\varrho)/(1-\varrho)^2$, taking $m=2$ gives
\[
 \mathcal E_k(N)=\frac{3\mu_2}{J^2}+\frac{\Delta_\beta(u)}{V_0}
 +O\left(J^{-3}+\frac1{JV_0}+\frac{J}{V_0^2}\right).
\]
The error here is $o(J^{-2}+V_0^{-1})$. Both displayed coefficients are strictly positive. This proves \eqref{blockasymp} and gives
\[
 \mathcal E_k(N)\sim
 \begin{cases}
  3\mu_2/J^2,&0<\eta<1/2,\\
  (3\mu_2+\Delta_\beta(u))/V_0,&\eta=1/2,\\
  \Delta_\beta(u)/V_0,&1/2<\eta<1 .
 \end{cases}
\]
In particular the order $J^{-2}+V_0^{-1}$ is sharp for this truncation. The shorter expansion need not separate the $V_0^{-1}$ term when $\eta\le1/3$.

For $k=4$ we have $\varrho=u^{-1}$, $\kappa_1(u)=\log u/(u-1)$ and
\[
 m_0=\frac{u\log u}{u-1}-1,\qquad m_1=\frac{\log u}{2},\qquad
 \Delta_1(u)=\frac{u+1}{2(u-1)}\log u-1 .
\]
As $\gal_{\rm odd}/S_{\rm gcd}-1/2=(R_4-1)/2$, this proves \eqref{quarticasymp} with the stated remainder.

Finally, for each fixed $0<\lambda<2\sqrt{2(1-\eta)}$ choose the parameters as in Lemma~\ref{set}. Along the resulting sequence, $S_{\rm gcd}\ge\exp\{\lambda\Phi(N)\}\to\infty$ and $\gal_{\rm odd}/S_{\rm gcd}\to\mathfrak c_k$. This proves sharpness under \eqref{gcd}.
\end{proof}

\noindent\emph{Rounding the first block.}
Put $x=V_0^\eta$, $\delta_N=J_*-x$ and
\[
 E_k(N)=\frac{U^{1-\beta}u^{-\beta x}}{x^2V_0^\beta W_0}.
\]
In the geometric sum above, multiplication by $(x/J_*)^2$ changes $(1+l/J_*)^{-2}$ into $(1+(\delta_N+l)/x)^{-2}$. The same Taylor identity, with $0\le\delta_N<1$, gives
\[
 \begin{aligned}
 \frac{R_k-1}{C_\beta(A,u)\varrho^{\delta_N} E_k(N)}
 &=1-\frac{2(\delta_N+\mu_1)}{x}
   +\frac{3(\delta_N^2+2\delta_N\mu_1+\mu_2)}{x^2}
   +\frac{\Delta_\beta(u)}{V_0}\\
 &\quad+O\left(x^{-3}+\frac1{xV_0}+\frac{x}{V_0^2}\right).
 \end{aligned}
\]
Thus even the leading term depends on $\varrho^{\delta_N}$.
As $N$ runs through the integers, $V_0^\eta$ increases to infinity with successive differences tending to zero. For each $0<r<1$, take the first $N$ with $V_0^\eta\ge n+r$ for successive integers $n$. Then $J_*-V_0^\eta\to1-r$. The first $N$ with $V_0^\eta>n$ and its predecessor give limits $1$ and $0$, respectively. Thus the set of limit points of $(R_k-1)/E_k(N)$ is exactly
\[
 [u^{-\beta}C_\beta(A,u),\,C_\beta(A,u)] .
\]
In particular $R_k-1\asymp_{k,A,u} E_k(N)$. The threshold for $N$ may also depend on $\gamma,\eta$. For $k=4$, writing $\operatorname{LimPts}$ for the set of subsequential limits, we obtain
\[
 \operatorname{LimPts}_{N\to\infty}
 \left[\left(\frac{\gal_{\rm odd}}{S_{\rm gcd}}-\frac12\right)u^{V_0^\eta} V_0^{1+2\eta}W_0\right]
 =\left[\frac{A\log u}{2(u-1)^2},\frac{Au\log u}{2(u-1)^2}\right].
\]
\subsection{Equality, cancellation and the choice of support}\label{vanishsec}
When $\mathcal P_-=\varnothing$, in particular for $8\mid k$, the comparison in part~(i) holds for every finite support. For a prescribed finite set, that comparison holds for every nonnegative weight supported on the set if and only if
\[
 \prod_q T_q(\nu_q(n/m))\ge \frac{(m,n)}{\sqrt{mn}}
\]
for each pair of distinct elements. Indeed, the diagonal entries agree, so testing the two-point subsets with unit weights is necessary and sufficient. For $k=4$ the congruence at $2$ is necessary, since $T_2(d)$ is zero for odd $d$ and equals $-1$ for $d\equiv2\bmod4$. The other factors are positive. For $k=6$ the set $\{1,3^7\}$ satisfies the pairwise test although $7\not\equiv0\bmod6$, since $T_3(7)=r/(1+r+r^2)>r^7$ for $r=3^{-1/2}$. Nonnegativity of the weights is essential even away from $2k$. Weights $1,-1$ at $1,p$ with $p\nmid2k$ reverse the strict comparison of the cross terms.

If one imposes only coprimality to a fixed list of primes, that list must include every $q\in\mathcal P_-$ for the comparison to hold on all such supports. Indeed, if $q$ is omitted, put $r=q^{-1/2}$ and take unit weights on $\{1,q\}$. Summing the geometric series gives
\[
 \frac{\gal_{\rm odd}(a)}{\mathfrak c_k}
 =1+\frac{H_q(1)}{H_q(0)}
 =1+\frac{r-r^{h_q-1}}{1-r^{h_q}}<1+r=S(a).
\]
Both indices are squarefree.

If arbitrary exponents are allowed at a prime $q\in\mathcal P_-$ omitted from the list, the optimal uniform factor is zero. The root average in the proof of part~(ii) gives $\gal_{\rm odd}(a)\ge0$ by the Schur product theorem. Unit weights on $\{1,q^{h_q}\}$ attain zero since $T_q(h_q)=-1$.

\smallskip
\noindent\emph{A criterion for vanishing.}
Take a finite set of primes containing those dividing $2k$ and all prime divisors of the indices in $\supp a$. With coordinates indexed by these primes define
\[
 \alpha(m)=(\nu_q(m)\bmod h_q)_q,\qquad
 s(m)=\prod_q\epsilon_q^{\lfloor\nu_q(m)/h_q\rfloor},\qquad
 A_b=\sum_{\alpha(m)=b}s(m)a_m .
\]
Here each residue is represented in $[0,h_q-1]$. The local description gives
$\mathcal D_{\odd}(m/n)=s(m)s(n)\ind_{\alpha(m)=\alpha(n)}$. Thus
\[
 \rho_a(1):=\frac1{D_a}\sum_{m,n}a_ma_n\mathcal D_{\odd}(m/n)
 =\frac1{D_a}\sum_b A_b^2 .
\]
The root average expresses $\gal_{\rm odd}(a)$ as a positive linear combination of
\[
 \left|\sum_b A_b\prod_q\zeta_q^{b_q}\right|^2,\qquad
 \zeta_q^{h_q}=\epsilon_q .
\]
Indeed $\zeta_q^{\nu_q(m)}=\epsilon_q^{\lfloor\nu_q(m)/h_q\rfloor}\zeta_q^{\alpha(m)_q}$ and the omitted primes contribute a positive scalar. Every tuple of roots occurs with positive weight. The evaluation matrix is a tensor product of invertible Vandermonde matrices, where we include all classes and put $A_b=0$ for missing ones. We conclude that
\[
 \gal_{\rm odd}(a)=0\quad\Longleftrightarrow\quad A_b=0\ \text{for every }b
 \quad\Longleftrightarrow\quad \rho_a(1)=0 .
\]

If $\mathcal P_-=\varnothing$, the class sums $A_b$ are nonnegative and at least one is positive. Conversely, fix $q\in\mathcal P_-$ when this set is nonempty. Then complete cancellation is possible even under the growth condition \eqref{gcd}. Take the full blocks of Lemma~\ref{set} satisfying \eqref{gcd}, and adjoin $q^{h_q}\calM$ to $\calM$. The two copies are disjoint and $2D\le N$ for large $N$ since $A(\gamma-\eta)\log u<1$. The new G\'al sum is $(1+q^{-h_q/2})S_{\rm gcd}$, whereas the two copies cancel at $q$ in the signed diagonal.

For $k=4$, partial cancellation occurs on $\{1,4,9\}$. The indices $1$ and $4$ cancel in each variable since $\mathcal D_{\odd}(4x)=-\mathcal D_{\odd}(x)$. The remaining pair $(9,9)$ gives
\[
 \gal_{\rm odd}=\frac{\mathfrak c_4}{3}=\frac16,\qquad
 S_{\rm gcd}=\frac{3+2(1/2+1/3+1/6)}3=\frac53,\qquad
 \frac{\gal_{\rm odd}}{S_{\rm gcd}}=\frac1{10}.
\]
The weight comparison does not by itself give the mass estimate for the resonator. With unit weights on $\{1,p^k\}$ for a prime $p\nmid2k$, the congruence hypothesis holds but $\rho_a(1)=2$. In the moment arguments we retain the set of Lemma~\ref{set}.

\smallskip
\noindent\emph{Dependence on the construction.}
The conclusions of Lemma~\ref{set} alone do not force the ratio to approach $\mathfrak c_k$. For $k=4$, start with the sets from its proof and put
\[
 \calM'=\calM\cup 11^2\calM,\qquad M_0'=11M_0 .
\]
For large $N$ we have $11\nmid M_0$ and $2D\le N$, the latter since $A(\gamma-\eta)\log u<1$. The new prime exceeds $2k$, and each vector has just one more coordinate different from the reference vector. Averaging the two new exponents $0,2$ gives
\[
 \frac{S_{\rm gcd}(\calM')}{S_{\rm gcd}(\calM)}=1+\frac1{11},
 \qquad
 \frac{\gal_{\rm odd}(\calM')}{\gal_{\rm odd}(\calM)}
 =1+\frac{2/11}{1+1/11^2}.
\]
Thus $\calM'$ still satisfies all the conclusions of Lemma~\ref{set}, but
\[
 \frac{\gal_{\rm odd}(\calM')}{S_{\rm gcd}(\calM')}
 \longrightarrow \frac12\frac{1+11/61}{1+1/11}=\frac{33}{61}.
\]

\subsection{Nonnegative weights on the full blocks}\label{fullweights}
The mean in the definition of $H(a)$ includes the zero weights. For example, on a subset of relative size $\delta$ with unit weights we have $H(a)=\log(1/\delta)$. For strictly positive weights,
\[
 H(a)\le\log\frac{\max a_\xi}{\min a_\xi}.
\]
Therefore a bounded ratio of the largest to the smallest positive weight suffices when the support is the full product. The weights need not factor over the blocks. We shall use concentration of the row sums to pass from uniform counting to the measure defined by the interpolating matrices. A spectral estimate then controls the terms with exponent difference two. To obtain a bound uniform even for bounded $H(a)$, we compare two transition probabilities on a single block.

\begin{proof}[Proof of Proposition~\ref{sharpodd}\,\textup{(iv)}]
Normalize $\max a_\xi=1$ and put $H=H(a)$. Write $\Omega_j$ for the configurations in block $j$, so that $\Omega=\prod_j\Omega_j$. Let $\E_\Omega$ and $\E_{\Omega_j}$ denote uniform averages. For $0\le t\le1$ put
\[
 M(t)=\bigotimes_{q\mid M_0}M_{q,t},\qquad
 \mathcal Z_a(t)=a^\top M(t)a,\qquad
 \mathbb P_{a,t}(\xi,\omega)
 =\frac{a_\xi a_\omega M(t)_{\xi,\omega}}{\mathcal Z_a(t)} .
\]
We extend vectors by zero outside $\Omega$ and denote unit weights on $\Omega$ by $\mathbf 1$. Then $R_k(a)=\mathcal Z_a(1)/\mathcal Z_a(0)$. We suppress $t$ in the subscripts of probabilities and expectations. All estimates below are uniform in $t$.

\smallskip
\noindent\emph{Row sums.}
In block $j$ abbreviate $P=P_j$, $h=h_j$, $Q=Q_j$, $\Lambda=\Lambda_j$ and put
\[
 \sigma=\Lambda/h=\sqrt{P/(hQ)}.
\]
Write $M_j$ for the tensor product of the matrices in this block, and $F_j(r)=\sum_{s\in\Omega_j}M_j(r,s)$ for $r\in\Omega_j$. Let $m(r,s)=2z+v$ count the unequal columns as in part~\textup{(iii)}. For $b\ge1$ fixed, we have
\begin{equation}\label{rowmoment}
 1\le F_j(r)\le\sum_{s\in\Omega_j}M_j(r,s)b^{m(r,s)}
 \le \exp(8b\Lambda+4bh/Q).
\end{equation}
Indeed, set $\theta_0=\sqrt{h/P}$ and multiply the factor at column $q$ by
$\theta_0^{\ind_{\{s_q\ne1\}}-\ind_{\{r_q\ne1\}}}$. The product of these multipliers is one on legal rows. Summing now over all $s\in\{0,1,2\}^P$ and using \eqref{localchange} gives the upper bound
\[
 \left(1+\frac{2b}{\theta_0\sqrt Q}+\frac{2b}Q\right)^{2h}
 \left(1+\frac{4b\theta_0}{\sqrt Q}\right)^{P-2h}
 \le\exp(8b\Lambda+4bh/Q).
\]
Under the row probability $M_j(r,s)/F_j(r)$, Jensen's inequality with $b=\exp(1)$ gives $\E m(r,s)\ll\Lambda$. Here $h/Q=o(\Lambda)$ by \eqref{blockscales}.

For fixed $r$, the probabilities of a mismatch at two positions with the same symbol in $r$ are comparable up to a factor depending only on $u$. In fact, exchanging the two entries of $s$ maps one event bijectively onto the other. The weight ratio is bounded above and below by \eqref{localchange}, since the two distances are merely interchanged. Each symbol occurs at least $h$ times for large $N$. Hence each position has mismatch probability $O_u(\Lambda/h)=O_u(\sigma)$.

If $\pi$ is a transposition, compare $F_j(\pi r)$ with $F_j(r)$ by sending $s$ to $\pi s$. The ratio $M_j(\pi r,\pi s)/M_j(r,s)$ is bounded in terms of $u$ and equals one unless at least one of the two positions is mismatched. Taking the row expectation gives
\[
 |\log F_j(\pi r)-\log F_j(r)|\ll_u\sigma .
\]
Under the uniform law on $\Omega_j$ expose in random order the $h$ positions of the zeros and then the $h$ positions of the twos. If a function $f$ changes by at most $L$ under a transposition, its successive conditional means form a martingale whose increments have conditional range of length at most $L$. Indeed, completions of two possible next choices correspond under their transposition. A centered variable in an interval of length $L$ has log moment generating function at most $s^2L^2/8$, since its second derivative is a variance under exponential tilting and is at most $L^2/4$. Iterating the conditional bound over the $2h$ choices gives
\begin{equation}\label{rowconcentration}
 \E_{\Omega_j}\exp\{s(f-\E_{\Omega_j}f)\}\le\exp(hs^2L^2/4)
 \qquad(s\in\R).
\end{equation}
For $F(\xi)=\prod_j F_j(\xi_j)$, the full row sum on $\Omega$, applying this to $\log F_j$ at $s=\pm1$ gives
\[
 (\E_\Omega F)(\E_\Omega F^{-1})
 \le \exp\left(O_u\left(\sum_j P_j/Q_j\right)\right)\ll_u1,
\]
since $h\sigma^2=P/Q$ and $\sum_j P_j/Q_j\ll_u V_0^{\gamma-1}$.

\smallskip
\noindent\emph{Change of measure.}
Cauchy--Schwarz for $M(t)$ and then for the uniform law gives
\[
 \frac{\mathcal Z_a(t)}{\mathcal Z_{\mathbf 1}(t)}
 \ge\left(\frac{\E_\Omega(a F)}{\E_\Omega F}\right)^2
 \ge\frac{(\E_\Omega a)^4}{(\E_\Omega F)^2(\E_\Omega F^{-1})^2}
 \gg_u e^{-4H}.
\]
Here $(\E_\Omega a)^2\le\E_\Omega(a F)\E_\Omega(a/F)$ and $a\le1$. Thus the density of $\mathbb P_a$ relative to $\mathbb P_{\mathbf 1}$ is at most $C_u e^{4H}$. For any real statistic $Y$ we obtain
\begin{equation}\label{tiltbound}
 s\E_a Y\le 4H+\log C_u+\log\E_{\mathbf 1}\exp(sY).
\end{equation}
Taking $Y=2z+v$ in one block and $s=1$ gives $\E_a(2z+v)\ll_u H+\Lambda$ by \eqref{rowmoment}.

Let $\pi_q$ now denote the marginal of $\mathbb P_a$ at column $q$. Set
\[
 d_q=\pi_q(0,0)+\pi_q(2,2),\qquad
 w_q=\frac{\pi_q(0,2)+\pi_q(2,0)}{c_q}.
\]
For any fixed $|f_q|\le1$, let $Y$ be the sum of $f_q$ over positions $00,22$ minus its conditional mean under $\mathbb P_{\mathbf 1}$ given all off-diagonal positions and types in this block. Under $\mathbb P_{\mathbf 1}$ the selected positions are a uniform sample of size $2h-z-v$ without replacement from $P-2z-v$ positions. The same exposure argument as in \eqref{rowconcentration}, with at most $2h$ draws and range at most two, gives $\E_{\mathbf 1}e^{sY}\le e^{hs^2}$. By \eqref{tiltbound}, $|\E_a Y|\ll_u\sqrt{h(H+1)}$. The conditional mean differs from $(2h/P)\sum_q f_q$ by $O(z+v)$, since at most $2z+v$ positions were removed and the sample size changed by $z+v$. Taking $f_q=\operatorname{sgn}(d_q-2h/P)$ proves
\begin{equation}\label{diagonalvariation}
 \sum_{q\in I_j}|d_q-2h/P|\ll_u \sqrt{h(H+1)}+H+\Lambda .
\end{equation}

\smallskip
\noindent\emph{A common eigenvector.}
To compare $w_q$ with $d_q$ we scale the matrices in block $j$. Put
\[
 \tau=\sqrt{\frac h{P-2h}},\qquad
 \mathbf e=\frac{(\tau,1,\tau)^\top}{\sqrt{1+2\tau^2}},\qquad
 D_q=\operatorname{diag}(x_q,y_q,x_q).
\]
Choose $x_q,y_q>0$ so that $N_q=D_q M_{q,t}D_q$ fixes $\mathbf e$. Explicitly, $r=x_q/y_q$ is the positive solution of
\[
 (1+c_q)r^2+(\tau^{-1}-2\tau)b_q r=1,\qquad
 y_q=(1+2\tau b_qr)^{-1/2}.
\]
As $h/P=o(1)$ and $b_q/\tau\asymp_u\sigma=o(1)$, we have $0<x_q,y_q\le1$ and $x_q,y_q=1+O_u(\sigma)$. On the line spanned by $(1,0,-1)^\top$ and on the remaining orthogonal line the respective eigenvalues are
\[
 1-b_qx_qy_q/\tau-2c_qx_q^2,\qquad
 1-(\tau^{-1}+2\tau)b_qx_qy_q.
\]
Both lie in $[1/2,\exp(-c_u\sigma)]$ for a constant $c_u>0$ and all sufficiently large $N$.

Write $B$ for the tensor product of all factors outside this block. With products over $q\in I_j$, put
\[
 \mathbf v=\left(\bigotimes_q D_q^{-1}\otimes B^{1/2}\right)a,\qquad
 U_r=\prod_q D_q(r_q,r_q)^{-1}\quad(r\in\Omega_j).
\]
Then $\mathcal Z_a(t)=\ip{\mathbf v}{(\bigotimes_q N_q\otimes I)\mathbf v}$. Up to an additive constant, $\log U_r$ is the sum of $\log(y_q/x_q)=O_u(\sigma)$ over positions with $r_q\ne1$. It follows from \eqref{rowconcentration} and Jensen's inequality that
\[
 \frac{\E_{\Omega_j}U_r^2}{(\E_{\Omega_j}U_r)^2}
 \le\exp(O_u(h\sigma^2))\ll_u1.
\]

\smallskip
\noindent\emph{A comparison of two quadratic forms.}
Consider the effect of replacing each $N_q$ in this block by $(I+N_q)/2$. We claim that the resulting form satisfies
\begin{equation}\label{lazycomparison}
 \widetilde{\mathcal Z}_a(t)
 :=\ip{\mathbf v}{\left(\bigotimes_q\frac{I+N_q}{2}\otimes I\right)\mathbf v}
 \ll_u e^{4H}\mathcal Z_a(t).
\end{equation}
In the original coordinates the new factors are $(D_q^{-2}+M_{q,t})/2$. Both these factors and $B$ have nonnegative entries, so $\widetilde{\mathcal Z}_a\le\widetilde{\mathcal Z}_{\mathbf 1}$. By the change of measure, it suffices to prove $\widetilde{\mathcal Z}_{\mathbf 1}\ll_u\mathcal Z_{\mathbf 1}$. This reduction allows arbitrary dependence of the weights across blocks.

Let $E=\operatorname{diag}(\mathbf e)$, and set
\[
 P_q=E^{-1}N_qE,\qquad
 \mathsf P=\bigotimes_q P_q,\qquad
 \mathsf L=\bigotimes_q\frac{I+P_q}{2},\qquad
 \pi=(h/P,1-2h/P,h/P)^{\otimes P}.
\]
Since $N_q$ is symmetric and fixes $\mathbf e$, the matrices $\mathsf P$ and $\mathsf L$ are Markov transition matrices reversible with respect to $\pi$. Both have spectrum in $[0,1]$. At each site $q$, independently, $\mathsf L$ uses the identity or the transition $P_q$ with equal probability. Write $g(r)=U_r$ on $\Omega_j$ and zero elsewhere. The $r$th diagonal entry of $E^{\otimes P}$ is $\sqrt{\pi(r)}$, constant for $r\in\Omega_j$. Thus the factors from the other blocks and the common normalization cancel, giving
\[
 \frac{\widetilde{\mathcal Z}_{\mathbf 1}}{\mathcal Z_{\mathbf 1}}
 =\frac{\ip{g}{\mathsf Lg}_\pi}{\ip{g}{\mathsf Pg}_\pi}.
\]
Here the inner products are in $L^2(\pi)$. By Stirling's formula,
\[
 \Pi:=\pi(\Omega_j)=\frac{P!}{h!^2(P-2h)!}
       \left(\frac hP\right)^{2h}\left(1-\frac{2h}P\right)^{P-2h}
       \asymp h^{-1}.
\]

For the numerator, start at any $r\in\Omega_j$. Denote the numbers of zeros and twos after a step by $C_0,C_2$. Under $\mathsf L$, each of the $P-2h$ sites initially equal to one moves to each of zero and two with probability $p_q=b_q x_q y_q\tau/2\asymp_u\Lambda/P$. For all large $N$ we have $1-2p_q\ge1/2$. Expanding the square of the modulus shows that
\[
 |1-2p_q+p_qe^{it_1}+p_qe^{it_2}|
 \le\exp\left\{-c_u\frac{\Lambda}{P}
   \big(\sin^2(t_1/2)+\sin^2(t_2/2)\big)\right\}.
\]
The remaining factors in the characteristic function have modulus at most one. Multiplying and applying Fourier inversion on $[-\pi,\pi]^2$, with $\sin(|t|/2)\ge |t|/\pi$ there in each variable, gives
\[
 \mathsf L(r,\Omega_j)=\mathbb P(C_0=C_2=h\mid r)
 \ll_u\left(\int_{-\pi}^{\pi}e^{-c'_u\Lambda t^2}\,dt\right)^2
 \ll_u \Lambda^{-1}.
\]
Using reversibility and $2U_rU_s\le U_r^2+U_s^2$ on $\Omega_j^2$, we obtain
\[
 \ip{g}{\mathsf Lg}_\pi\le
 \sum_{r\in\Omega_j}\pi(r)U_r^2\mathsf L(r,\Omega_j)
 \ll_u \frac{\Pi}{\Lambda}\E_{\Omega_j}U_r^2.
\]

For the denominator take $r$ uniform on $\Omega_j$ and apply $\mathsf P$. For $i=0,2$ the conditional variance of $C_i$ is $O_u(\Lambda)$. Indeed the sites evolve independently given $r$, and the probabilities of a change at sites with symbols $0,2$ and $1$ are respectively $O_u(\sigma)$ and $O_u(\Lambda/P)$. In fact the sum of these change probabilities is $O_u(h\sigma+P\Lambda/P)=O_u(\Lambda)$, and each indicator has variance at most the probability that it changes. The conditional drift is
\[
 \E(C_i-h\mid r)=
 \sum_{q\in I_j}\big(P_q(r_q,i)-\ind_{\{r_q=i\}}\big).
\]
It has mean zero because each input marginal is stationary for the corresponding $P_q$. Each summand is $O_u(\sigma)$, so a transposition changes the sum by $O_u(\sigma)$. By \eqref{rowconcentration} its variance is $O_u(h\sigma^2)=O_u(P/Q)$. Consequently $\E(C_i-h)^2\ll_u\Lambda$.

Let $\mathcal A$ consist of the rows for which both counts are within $K\sqrt{\Lambda}$ of $h$. Chebyshev's inequality gives $\E_{\Omega_j}\mathsf P(r,\mathcal A^c)\ll_u K^{-2}$. By Cauchy--Schwarz and the second moment bound for $U_r$, a sufficiently large fixed $K=K(u)$ gives
\[
 \ip{\mathsf Pg}{\ind_{\mathcal A}}_\pi
 =\Pi\,\E_{\Omega_j}\big[U_r\mathsf P(r,\mathcal A)\big]
 \ge \tfrac12\Pi\,\E_{\Omega_j}U_r.
\]
Under $\pi$ the probability of each pair of counts in this window is $O(1/h)$. In fact Stirling's formula for counts $c_0,c_1,c_2$ bounds the multinomial probability by $O(\sqrt{P/(c_0c_1c_2)})$, on maximizing over the cell probabilities. Here $c_0,c_2\sim h$ and $c_1\sim P$. Thus $\pi(\mathcal A)\ll_u\Lambda/h$. Since $\mathsf P^2\preceq\mathsf P$ on $L^2(\pi)$,
\[
 \ip{g}{\mathsf Pg}_\pi\ge\|\mathsf Pg\|_{L^2(\pi)}^2
 \ge\frac{\Pi^2(\E_{\Omega_j}U_r)^2}{4\pi(\mathcal A)}
 \gg_u\frac{\Pi}{\Lambda}(\E_{\Omega_j}U_r)^2.
\]
On taking the quotient the factors $\Pi/\Lambda$ cancel, leaving a bound $\ll_u \E_{\Omega_j}U_r^2/(\E_{\Omega_j}U_r)^2\ll_u1$. This proves \eqref{lazycomparison}.

\smallskip
\noindent\emph{The spectral estimate.}
For $N_q$ use an orthonormal eigenbasis containing $\mathbf e$ and $(1,0,-1)^\top/\sqrt2$, and any orthonormal basis on the other blocks. In the resulting product basis assign to a coordinate of $\mathbf v$ the probability $\lambda|\widehat{\mathbf v}|^2/\mathcal Z_a(t)$, where $\lambda=\prod_q\lambda_q$ is its eigenvalue for $\bigotimes_q N_q\otimes I$. Let $n$ count the factors orthogonal to $\mathbf e$ in this block. Each such factor satisfies $(1+\lambda_q)/(2\lambda_q)\ge\exp(c'_u\sigma)$ for some $c'_u>0$. By \eqref{lazycomparison},
\[
 \E_{\rm spec}e^{c'_u\sigma n}
 \le \E_{\rm spec}\prod_q\frac{1+\lambda_q}{2\lambda_q}
 =\frac{\widetilde{\mathcal Z}_a(t)}{\mathcal Z_a(t)}
 \ll_u e^{4H},\qquad
 \E_{\rm spec}n\ll_u\frac{H+1}{\sigma},
\]
where the last bound follows from Jensen's inequality.
In the quadratic form for $\mathcal Z_a(t)(d_q-w_q)$ the factor $M_{q,t}$ is replaced by $(\mathbf e_0-\mathbf e_2)(\mathbf e_0-\mathbf e_2)^\top$, with $\mathbf e_i$ the coordinate vectors. Conjugating by $D_q$ gives $2x_q^2$ times the projection onto the antisymmetric line. Its eigenvalue in $N_q$ is at least $1/2$. Indeed, denoting this eigenvalue by $\lambda_q^-$ and the event that the antisymmetric vector occurs at $q$ by $A_q^-$, we find
\[
 0\le d_q-w_q=\frac{2x_q^2}{\lambda_q^-}\,\mathbb P_{\rm spec}(A_q^-)
 \le 4\,\mathbb P_{\rm spec}(A_q^-).
\] Summing and using \eqref{diagonalvariation} gives
\begin{equation}\label{weightedcolumns}
 \sum_q|w_q-2h/P|+\E_a z
 \ll_u h\,\frac{H+1}{\Lambda}.
\end{equation}
Indeed, $\sum_q(d_q-w_q)\le4\E_{\rm spec} n$, $h\sigma=\Lambda$ and $\Lambda^2=hP/Q\le h$.

\smallskip
\noindent\emph{Summing the derivatives.}
Write $J=J_*$ and $L=L_k(N)$ for the rest of this proof. Denote the contribution of block $j$ to $(\log\mathcal Z_a)'$ by $D_j(a,t)$. By \eqref{localchange} and \eqref{weightedcolumns},
\[
 D_j(a,t)=\sum_{q\in I_j}\left(\dot c_qw_q+
 \frac{\dot b_q}{b_q}\mathbb P_a(|\xi_q-\omega_q|=1)\right)
 =W_j+O_{k,u}\left(W_j\frac{H+1}{\Lambda_j}\right),\qquad
 W_j=\frac{2h_j}{P_j}\sum_{q\in I_j}q^{-\beta}.
\]
For the upper bound alone, $w_q\le d_q$ and $\dot c_q\le q^{-\beta}$ give
\[
 D_j(a,t)-W_j\le Q^{-\beta}\left(\sum_q|d_q-2h/P|+2\E_a z\right)
 \ll_u Q^{-\beta}\big(\sqrt{h(H+1)}+H+\Lambda\big)
\]
by \eqref{diagonalvariation} and the bound on $\E_a(2z+v)$. Subtract $D_j(\mathbf 1,t)=W_j+O_{k,u}(W_j/\Lambda_j)$ in both estimates. By \eqref{blockscales},
\[
 \frac{W_j}{L}\ll\varrho^{j-J}(J/j)^2,\qquad
 \frac{\Lambda_j}{\Lambda_J}\asymp J/j,\qquad
 \frac{h_j}{h_J}\asymp(J/j)^2 .
\]
Since $W_j\asymp_{k,u}h_jQ_j^{-\beta}$ and $\Lambda_j/h_j\le1/\Lambda_j$, integration and summation of the geometric bounds prove \eqref{weightederror} and \eqref{upperweight} with $R_k(a),R_k$ replaced in the numerators by their logarithms. The diagonal scaling argument of part~\textup{(iii)} applies to arbitrary nonnegative weights, since $0\le L_*a\le\Lambda_0a$ entrywise. Thus
\[
 0\le\log R_k(a)\le4\sum_jh_jQ_j^{-\beta}\ll L=o(1).
\]
The mean value theorem proves both estimates as stated. The asserted sufficient conditions follow from \eqref{blockasymp}. In particular, for $H\ll V_0^B$ with $B$ fixed, the normalized error is smaller than every fixed negative power of $V_0$, preserving all the finite expansions and the limit points above.

\smallskip
\noindent\emph{Decreasing the first block contribution.}
For the rest of the proof put $(P,h,Q,\Lambda)=(P_J,h_J,Q_J,\Lambda_J)$. The prime average and the summation in part~\textup{(iii)} give
\[
 W_J=(1-\varrho+o(1))L,\qquad
 \log\mathcal R(I_J,h)=W_J+O(W_J/\Lambda),
\]
where we identify $I_J$ with its set of primes. Take either $\delta=1$ or a sequence $0<\delta\le1/2$ such that $\delta\Lambda/V_0\to\infty$. We shall construct indicators $a$ for which
\begin{equation}\label{thinblock}
 H(a)=10\delta\Lambda+O(V_0),\qquad
 \frac{R_k(a)-R_k}{L}=-(1-\varrho)\delta+o(\delta).
\end{equation}
Only the first block will be restricted. We select a proportion $\delta$ of the primes so as to preserve the average of $q^{-\beta}$ up to a relative error $o(1)$. We then select a sparse set of configurations on those primes.

Write $q_1<\cdots<q_P$ for the primes and $m=\lfloor\delta P\rfloor$. Place $q_i$ in $I'$ if $\lfloor im/P\rfloor-\lfloor(i-1)m/P\rfloor=1$, and in $I''$ otherwise. The discrepancy of every initial segment from the proportion $m/P$ is less than one. Partial summation gives
\[
 \sum_{q\in I'}q^{-\beta}=\frac{m}{P}\sum_{q\in I_J}q^{-\beta}+O(Q^{-\beta}).
\]
Require $h'=\lfloor hm/P\rfloor$ zeros and as many twos in $I'$, and $h''=h-h'$ of each in $I''$. For $D(p,d)=p!/(d!^2(p-2d)!)$ this costs
\[
 \log\frac{D(P,h)}{D(m,h')D(P-m,h'')}=O(\log P)=O(V_0)
\]
in $H$. For $\delta=1$ the restriction costs nothing. Otherwise, apply Stirling in the form
$\log D(p,d)=p f(d/p)+O(\log P)$, where $f(x)=-2x\log x-(1-2x)\log(1-2x)$. Before rounding, the three main terms cancel. Since $\delta h\to\infty$, the arguments remain comparable to $h/P$ and $|f'|\ll\log P$ throughout the rounding intervals.

Put $\Lambda'=\sqrt{h'm/Q}=(\delta+O(1/h))\Lambda$ and $D'=D(m,h')$. On the rows in $I'$ let $T',K'$ be the restrictions of the two product kernels. As $h'/m\sim h/P$, the proof of \eqref{rowmoment} bounds every row sum of $T'$ by $\exp(8\Lambda'+4h'/Q)\le e^{9\Lambda'}$. Select each of the $D'$ rows independently with probability $p=e^{-10\Lambda'}$. Since $h'/\Lambda'\to\infty$ and $\log D'\ge h'\log(m/h')$, we have $pD'\to\infty$. The expected off-diagonal sum of $T'$ on the selected rows is at most $p^2D'e^{9\Lambda'}$. By Chebyshev's and Markov's inequalities we may choose a subset with indicator $b$, cardinality between $pD'/2$ and $2pD'$, and off-diagonal sum at most $4p^2D'e^{9\Lambda'}$. The diagonal entries agree and $T'\ge K'$ entrywise. Hence
\[
 0\le \frac{b^\top T'b}{b^\top K'b}-1
 \le 8e^{-\Lambda'}=o(\delta L),
\]
since $\Lambda'/V_0\to\infty$ and $\log(1/(\delta L))=O(V_0)$.

Allow all configurations with the prescribed counts on $I''$ and take unit weights on every subsequent block. The resulting indicator has $H(a)=10\Lambda'+O(V_0)=10\delta\Lambda+O(V_0)$. The two groups of positions in the first block now vary independently. If $\delta\le1/2$, then $\sqrt{h''(P-m)/Q}\asymp\Lambda$. By \eqref{partialblock} and the partial summation estimate,
\[
 \log\mathcal R(I'',h'')
 =\frac{2h''}{P-m}\sum_{q\in I''}q^{-\beta}+O(W_J/\Lambda)
 =(1-\delta)W_J+O(W_J/h+W_J/\Lambda).
\]
When $\delta=1$ this contribution is zero. Subtraction of the original first block contribution gives
\[
 \log R_k(a)-\log R_k=-\delta W_J+o(\delta L),
\]
since $1/\Lambda=o(\delta)$. Both ratios tend to one, so \eqref{thinblock} follows.

With $\delta=1$ we get $(R_k(a)-1)/L\to\varrho$. Taking $\delta=c/J$ for any fixed $c>0$ decreases the coefficient of $J^{-1}$ by $c(1-\varrho)$. Finally $\delta=cE_J$ leaves the first two terms unchanged but subtracts $(c(1-\varrho)+o(1))E_J$ from the normalized remainder. It even makes the remainder negative for all large $N$ if
\[
 c>\frac{\max\{3\varrho(1+\varrho)/(1-\varrho)^2,\Delta_\beta(u)\}}{1-\varrho}.
\]
All three choices satisfy $\delta\Lambda/V_0\to\infty$ by \eqref{blockscales}.

\smallskip
\noindent\emph{Increasing the first block contribution.}
Fix $1<v<u$. Require all the $2h$ symbols different from one in the first block to occur at primes in $(Q,vQ]$. Use every configuration satisfying this condition with unit weight. Writing $P'$ for the number of primes in the shorter interval, we have $P'/P\sim(v-1)/(u-1)$, and hence
\[
 H(a)=\log\frac{D(P,h)}{D(P',h)}
 =\sum_{i=0}^{2h-1}\log\frac{P-i}{P'-i}
 \sim 2h\log\frac{u-1}{v-1}.
\]
The remaining sites in the first block are fixed at one. By \eqref{partialblock} and the prime number theorem the first block now contributes $(1+o(1))2hQ^{-\beta}\kappa_\beta(v)$ to $\log R_k(a)$. Thus
\[
 \frac{R_k(a)-1}{L}\longrightarrow
 \varrho+(1-\varrho)\frac{\kappa_\beta(v)}{\kappa_\beta(u)}>1,
\]
since $x^{-\beta}$ is strictly decreasing.

\smallskip
\noindent\emph{Strictly positive weights.}
In each construction let $H_0$ be the value of $H$ for the indicator. Replace the zero weights by $\varepsilon=e^{-6H_0}$. By entrywise nonnegativity, each of the two forms $\mathcal Z_a(0),\mathcal Z_a(1)$ increases by at most $3\varepsilon$ times the corresponding form for unit weights. Since the original forms are $\gg e^{-4H_0}$ times the corresponding unit-weight forms, each relative increase is $O(e^{-2H_0})$. Since $H_0/V_0\to\infty$, the change in $R_k(a)$ is $o(LE_J)$, and $H$ changes by $O(e^{-5H_0})$. In the construction of \eqref{thinblock} we also have $e^{-2H_0}=o(\delta L)$.

All these weights depend only on the first block. Its normalized contribution to $S(a)$ is at least one, by the diagonal terms. Omitting the block from the lower bound in Lemma~\ref{set} costs $O(\Phi(N)/(JW_0))$ in the logarithm by the estimate for $r_J$. Thus any fixed strict margin in \eqref{gcd} survives.
\end{proof}

\smallskip
\noindent\emph{Further examples.}
Even when the set of available primes is unchanged, the coefficient of $L_k(N)$ can vary. Choose the parameters of Lemma~\ref{set} with the coefficient of $\Phi(N)$ in the lower bound strictly larger than $\lambda$. Fix one configuration in the first block and allow all configurations in the remaining blocks, with unit weights. The first block now contributes one to the ratio, so the resulting ratio $R_k^{\rm fix}$ satisfies
\[
 \frac{R_k^{\rm fix}-1}{L_k(N)}
 =(1-\varrho)\sum_{l\ge1}\frac{\varrho^l}{(1+l/J_*)^2}+o(1)
 \longrightarrow\varrho .
\]
The loss in the lower bound for the logarithm of each row sum is $O(\Phi(N)/(J_* W_0))$ by the estimate for $r_j$ in Lemma~\ref{set} at $j=J_*$. Thus all the conclusions of that lemma still hold. Fixing the first $\lfloor\sqrt{J_*}\rfloor$ blocks gives a loss $O(\Phi(N)/(\sqrt{J_*}W_0))$ and a normalized limit of zero, by the geometric tail bound.

In either example, keep weight one on the selected rows and give every other row of the full product weight $N^{-3}$. The entries of $T_*$ and $K_*$ lie in $[0,1]$, so each quadratic form changes by at most $D^2N^{-3}\le N^{-1}$. The original denominator is at least one and the original ratio is bounded. The change in the ratio is $O(N^{-1})=o(L_k(N))$, since $\log(1/L_k(N))=O(V_0)$. Also $D_a$ changes by at most $N^{-5}$, so the strict margin still gives $S(a)\ge\exp\{\lambda\Phi(N)\}$. Thus strictly positive weights on the entire product need not preserve the leading coefficient in \eqref{blockasymp}.

For comparison, if $0<d\le a_m\le B$ on the full product, entrywise nonnegativity gives the elementary bounds
\[
 (d/B)^2(R_k-1)\le R_k(a)-1\le (B/d)^2(R_k-1).
\]
These suffice to preserve the second term if $B/d=1+o(J_*^{-1})$. Part~\textup{(iv)} shows that this sufficient condition is far from necessary.

\smallskip
\noindent\emph{Application to the moment estimates.}
Proposition~\ref{sharpodd}\,\textup{(i)}, the even character bound $\gal\ge\gal_0$, and \eqref{gcd} prove \eqref{lowerG}. In particular $\gal\ge1/2$, and \eqref{rankin} gives $\gal=X^{o(1)}$.

\subsection{Averages of two sums with marked primes}\label{kernelav}
Here and below $\log_Y x=\log x/\log Y$. Let $D_u$ denote either $B_u$ or $A_r$ with $r=\log_Y X-u$. Their respective lengths are $Y^u$ and $(p/X)Y^u$. For a positive rational $z=z_{\rm num}/z_{\rm den}$ in lowest terms with $p\nmid z_{\rm num}z_{\rm den}$, write $\chi(z)=\chi(z_{\rm num})\ol{\chi(z_{\rm den})}$. Take $z=\prod_{Z<\ell\le Y^M}\ell^{e_\ell}$ with $|e_\ell|\le2$ and a bounded number of nonzero exponents, and call the primes with $e_\ell\ne0$ marked.

\begin{lemma}\label{kernel}
Assume $\mathrm H_{k,2k}$ and let $u,v$ range over fixed compact subintervals of $(0,\log_Y X)$. In $\E_W[\chi(z)D_u\ol{B_v}]$, replacing each character product by its $\mathcal D$-value and integrating the smooth weight incurs an absolute error
\begin{equation}\label{transfer}
 \ll X^{-1/2+\theta+o(1)}Y^{(u+v)/2}.
\end{equation}
If $|e_\ell|\le1$ for all $\ell$, the resulting main term divided by $S$ is uniformly
\begin{equation}\label{marked}
 \frac{\pos{\min(u-\log_Y z_{\rm den},\,v-\log_Y z_{\rm num})}
           +O((\log X)^{-1/8}+Z^{-1/2})}{\sqrt{z_{\rm num}z_{\rm den}}}.
\end{equation}
Here $x_+=\max(x,0)$. This includes $\min(u,v)+o(1)$ for $z=1$. If any $|e_\ell|=2$, the main term divided by $S$ is $\ll\prod_{e_\ell\ne0}\ell^{-1/2}$. In both cases \eqref{transfer} is added separately before normalization. The implied constants may depend on $k,w$, the fixed compact ranges of $u,v$ and a fixed upper bound for the number of marked primes.
\end{lemma}
\begin{proof}
Before averaging, truncate the first sum at $2Y^u(\log X)^2$ and the second at $Y^v(\log X)^2$. Both cutoffs are independent of $p$ and less than $X$ for large $X$. The exponential decay of $V$ saves every power of $X$ even after multiplication by $W\le D$ and any fixed number of sums over auxiliary primes below. The only possible dependence of the weights on $t=p/X$ is through $V(\lambda/t)$, uniformly bounded in $C^4[1,2]$ by the estimates following \eqref{afe}. All twists are coprime to $p$ and have logarithms of size $(\log X)^{O(1)}$. The absolute coefficient sums are $D$ for $W$ and at most $Y^{(u+v)/2}X^{o(1)}$ for the product of the truncated sums. Lemma~\ref{prime} gives \eqref{transfer}.

Restore the infinite sums in the main term by the same decay estimate. Write the indices as $ih,jh$, $(i,j)=1$, and take $\xi=1$ for $B_u$ and $\xi=t$ for $A_r$. The factor multiplying $\rho(zi/j)/\sqrt{ij}$ under the integral against $w(t)\,dt$ is
\[
 \sum_{h\ge1}\frac1h V\left(\frac{ih}{\xi Y^u}\right)
                         V\left(\frac{jh}{Y^v}\right)
 =L\pos{\min(u-\log_Y i,v-\log_Y j)}+O(1).
\]
Indeed, comparison with the harmonic sum up to $\min(\xi Y^u/i,Y^v/j)$ costs $O(1)$ by the bounds for $V$ at zero and infinity, and $\log\xi=O(1)$.

Let $B$ be the set of marked primes and strip their powers from $i,j$ to obtain $i_0,j_0$. Each $\ell\in B$ is unramified and divides no resonator index. Thus $\rho(zi/j)$ vanishes unless $b_\ell=\nu_\ell(i/j)\equiv-e_\ell\bmod k$ for each such $\ell$. Under these congruences it equals $\rho(i_0/j_0)$, since the removed factor is a rational $k$th power. In particular, restricting $\gal$ to indices free of primes in $B$ gives a sum $\gal_B$ satisfying
\[
 \gal=\gal_B\prod_{\ell\in B}\left(1+2\sum_{h\ge1}\ell^{-kh/2}\right)
      =\gal_B(1+O(Z^{-k/2})).
\]
For odd characters the corresponding lower bound is
\[
 \gal_B\ge\mathfrak c_k S_{\rm gcd}
      \prod_{\ell\in B}\frac{1-\ell^{-k/2}}{1+\ell^{-k/2}} .
\]
The product here cannot in general be dropped. For $k=4$ and $\calM=\{1\}$ the bound is an equality for every $B$.

More generally, summing over the allowed valuations at the marked primes gives, with $r_\ell=\ell^{-1/2}$,
\[
 \sum_{(i,j)=1}\frac{\rho(zi/j)}{\sqrt{ij}}
 =\gal\prod_{\ell\in B}
 \frac{r_\ell^{|e_\ell|}+r_\ell^{k-|e_\ell|}}{1+r_\ell^k}.
\]
The same identity holds with $|\rho|$ and $\gal_{\rm abs}$. With the length weights present we separate the leading valuations before summing and retain the signed sum $\gal_B$ in the main term. By Section~\ref{localprod}, the absolute sum over $i_0,j_0$ is at most $9^{\mathfrak a}\gal_B\le 9^{\mathfrak a}\gal$. At a marked prime with $|e_\ell|=1$, the unique leading term of $\sum_{b\equiv-e_\ell\bmod k}\ell^{-|b|/2}$ is $\ell^{-1/2}$ at $b=-e_\ell$. The rest is $O(\ell^{-1})$ since $k\ge3$. For $|e_\ell|=2$ the whole local sum is $O(\ell^{-1/2})$. This exponent is needed when $k=3$, since $\pm2\equiv\mp1\bmod3$. For $k=4$ both representatives of absolute value two contribute, with total $O(\ell^{-1})$. Multiplication over the marked primes bounds the contribution of the $O(1)$ harmonic-sum error by $O_k(\gal\prod_{\ell\in B}\ell^{-1/2})$. The bound $O(L)$ for the full harmonic sum now proves the assertion when some $|e_\ell|=2$.

When every marked exponent has absolute value one, the nonleading choices therefore cost $O(S Z^{-1/2}/\sqrt{z_{\rm num}z_{\rm den}})$. The leading choices give $i=z_{\rm den}i_0$, $j=z_{\rm num}j_0$. The tail bound after \eqref{rankin} applies also to $\gal_B$. On $\log(i_0j_0)\le R_0$, removing $i_0,j_0$ from the positive part of the minimum changes it by at most $R_0/L$, even at a cutoff, by the Lipschitz property. After division by $S$ this costs $O_k(R_0/(L\sqrt{z_{\rm num}z_{\rm den}}))$ by the absolute-sum comparison. Since $\gal\ge S_{\rm gcd}/3\ge1/3$ and $(1+R_0)/L\ll(\log X)^{-1/8}$, this proves \eqref{marked}.
\end{proof}

\setlength{\abovedisplayskip}{4.55pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{4.55pt plus 2pt minus 2pt}
\section{Alternating sums over auxiliary primes}\label{sectest}
Sections~\ref{sectest}--\ref{secnegative} give the following construction.
\begin{proposition}\label{target}
Assume $\mathrm H_{k,2k}$. For fixed $0<s<1/32$ and $\theta$ as in \eqref{scale}, there is a test \eqref{rootid} satisfying \eqref{polybound} and
\begin{equation}\label{goal}
 \liminf_{X\to\infty}\frac{2\Re\mathcal A-\norm H^2}{S}>s,\qquad
 \norm J^2\ll S.
\end{equation}
\end{proposition}

\subsection{Choice of cutoffs}
Take $0<s<1/32$. For a prime $\ell$ write $v_\ell=\log_Y\ell$ and $h_\ell=v_\ell/\sqrt\ell$. For a finite set $U$ of primes write
\[
 p_U=\prod_{\ell\in U}\ell,\qquad \sigma(U)=\sum_{\ell\in U}v_\ell,\qquad
 h_U=\prod_{\ell\in U} h_\ell .
\]
Use disjoint sets $P,N'$ of primes, the first carrying $\chi$ (positive marks) and the second $\ol\chi$ (negative marks). We use $N'$ to distinguish this set from the resonator parameter $N$. Put
\[
 a=\sigma(P),\quad y=\sigma(N'),\quad a+y\le M,\qquad
 |P|\le4,\quad |N'|\le K_0.
\]
For now, $K_0$ is fixed and each $v_\ell\ge\epsilon_0>0$, so that $\ell>Z$ for large $X$. All sums over sets are unordered. For $I\subseteq P$, $E\subseteq N'$ put
\[
 r_P(I,E)=1+2a-\sigma(I)+\sigma(E),\qquad
 d_{P,N'}(I,E)=\frac{(-1)^{|P\setminus I|+|N'\setminus E|}
             \chi(p_I)\ol{\chi(p_E)}}{\sqrt{p_{P\setminus I}\,p_{N'\setminus E}}}.
\]
For each pair of cardinalities take $b(P,N')$ to be a fixed bounded real function of the scaled coordinates $(v_\ell)_{\ell\in P\cup N'}$, symmetric within each set, piecewise continuous and continuous almost everywhere. Once the auxiliary cutoffs are chosen, this function is independent of $X$. Set it equal to zero off the specified ranges. Define
\begin{equation}\label{atoms}
 H^{(0)}=\sum_{P,N'} h_P h_{N'} b(P,N')
        \sum_{I\subseteq P,\ E\subseteq N'}d_{P,N'}(I,E) B_{r_P(I,E)} .
\end{equation}
For example, when $P=\{\ell\}$ and $N'$ is empty, the inner sum is
$\chi(\ell)B_{1+v_\ell}-\ell^{-1/2}B_{1+2v_\ell}$.

For the empty positive set we also use consecutive differences of cutoffs. Choose
$0=\sigma_0(y)\le\cdots\le\sigma_{12}(y)\le2(M-y)$
and real weights $b_r(N')$, $1\le r\le12$. The shifts and weights are fixed bounded functions, continuous almost everywhere, with $b_r$ symmetric in the negative coordinates. At $N'=\varnothing$ we use their prescribed values at $y=0$. The full test is
\begin{equation}\label{offset}
\begin{aligned}
 H=H^{(0)}+\sum_{N'} h_{N'}\sum_{r=1}^{12} b_r(N')
 \sum_{E\subseteq N'}&d_{\varnothing,N'}(\varnothing,E)\\[-3pt]
 &{}\times\big(B_{1+\sigma(E)+\sigma_r(y)}
        -B_{1+\sigma(E)+\sigma_{r-1}(y)}\big).
\end{aligned}
\end{equation}
All cutoffs on primes apply to the outer sets $P,N'$ only. We keep every subset in the inner sums, with the same outer coordinates in the weights and shifts throughout. Each term is used separately in \eqref{rootid}. Replacing every $B_r$ by $B_s$ makes each difference in \eqref{offset} vanish, so $J$ is unchanged. We choose the shifts and weights in Section~\ref{secform}.

\subsection{Uniform errors}
By partial summation from Mertens' estimate for $\sum_{\ell\le z}(\log\ell)/\ell$,
\begin{equation}\label{primeintegral}
 \sum_{Z<\ell\le Y^M}\frac{v_\ell}{\ell}\,\delta_{v_\ell}
 \ \longrightarrow\ dv\quad\text{weakly on }[0,M].
\end{equation}
We first sum the absolute errors in \eqref{transfer}. Write $u=\sigma(I)$, $v=\sigma(E)$. After extracting $\prod_{\ell\in P\cup N'}(v_\ell/\ell)$, the absolute coefficient in \eqref{atoms} is bounded by a constant times $Y^{(u+v)/2}$. Since $r=1+2a-u+v$, we have
\[
 \begin{aligned}
 Y^{(u+v)/2}\sqrt X\,Y^{(s-r)/2}&\le \sqrt X\,Y^{(s-1)/2},\\
 Y^{(u+v+r)/2}&=Y^{1/2+a+v}\le Y^{1/2+M},\qquad
 Y^{(u+v+s)/2}\le Y^{(M+s)/2}.
 \end{aligned}
\]
The first bound applies to $\mathcal A$ and the others to a single factor in the squared norms of $H,J$. For either endpoint of any difference in \eqref{offset}, $u=0$ and $r=1+v+\sigma_i(y)$ for some $i$. Hence $r-v\ge1$ and $r+v\le1+2v+2(M-y)\le1+2M$. The bounds hold term by term, including all products of differences in $\norm H^2$, since there are only twelve differences per outer set. Thus the total error for all three quantities is
\begin{equation}\label{absproof}
 \ll X^{-1/2+\theta+o(1)}\big(\sqrt X\,Y^{(s-1)/2}+Y^{1+2M}\big)
 \ll X^{\theta-(1-s)/(2R_*)+o(1)}=o(1).
\end{equation}
The constants may depend on all fixed choices. In particular, no uniformity in $K_0,\epsilon_0$ is needed. If $J=B_s P_*$, the Laurent polynomial $P_*$ satisfies
\begin{equation}\label{polybound}
 \sum_{\alpha}|[z^\alpha]P_*|\ll Y^{M/2},\qquad
 P_*^{\rm abs}(z)\ \preceq\ C
 \prod_{Z<\ell\le Y^M}\left(1+\frac{z_\ell+z_\ell^{-1}}{\sqrt\ell}\right).
\end{equation}
Here the superscript takes absolute values of coefficients and $\preceq$ denotes coefficientwise comparison. The first assertion follows from $u+v\le M$. For the second, once the retained primes have been prescribed, each omitted prime costs $v_\ell/\ell$ in the sum. Apply \eqref{primeintegral} and use the fixed degree bound.

\subsection{The limiting inner products}
We keep the outer sets subject to their cutoffs and take the full alternating sum over their subproducts. The subsequent integrability argument in Section~\ref{secnegative} concerns the expressions after cancellation. We make no absolute convergence assumption about an infinite expansion before cancellation.

For $\mathcal A$ the rational argument in \eqref{marked} is $p_E/p_I$. Since $R_*-r-u\ge R_*-1-2M>s$, the minimum after taking its positive part is $(s-v)_+$. This is independent of $I$. The alternating sum therefore vanishes unless $P$ is empty. For the remaining set $N'$ the contribution, apart from $b$ and the measure in \eqref{primeintegral}, is
\begin{equation}\label{difference}
 F_s(\mathbf v)=\sum_{E\subseteq N'}(-1)^{|N'\setminus E|}(s-\sigma(E))_+,
 \qquad \mathbf v=(v_\ell)_{\ell\in N'}.
\end{equation}

Every cutoff in the differences in \eqref{offset} has $R_*-r\ge R_*-1-2M>s$, hence the same mixed kernel $(s-v)_+$. Each difference therefore has zero mixed main term.

For $\norm H^2$, expand two copies of \eqref{offset}, conjugating the second. A prime occurring in just one copy contributes the measure in \eqref{primeintegral}, whether it is retained or omitted. A prime present in both copies has factor $h_\ell^2=v_\ell^2/\ell$. It must be retained in both with the same sign to contribute in the limit. Indeed, any omission gives an extra $\ell^{-1/2}$ and opposite signs yield an exponent $\pm2$ in Lemma~\ref{kernel}. With the factor $h_\ell^2$ included, either contribution is $O_M(\ell^{-3/2})$, whose sum over $\ell>Z$ tends to zero. Thus each matched prime carries the measure $v\,dv$. These bounds also show that the errors inside \eqref{marked} sum to $o(1)$ after normalization, and that $\norm J^2\ll S$ since its corresponding minimum is bounded. 

For a fixed matching of primes between the two copies, the product measures converge by \eqref{primeintegral}. Each outer tuple consists of distinct coordinates selected from the free coordinates. The projection onto that tuple is therefore a coordinate projection up to permutation. By Fubini's theorem the preimage of each exceptional null set for a weight or shift is null. The limiting measures have densities in these free coordinates, so almost everywhere continuity suffices. We evaluate terms with no free coordinates directly. Additional coincidences among distinct free indices have mass $o(1)$ because the largest atom tends to zero.

Let $\tau$ be the total coordinate of the matched primes. Write $a_1,a_2$ for the sums of the positive coordinates \emph{outside} the matched primes, and $u_1,u_2$ for the retained portions of these two sums. Write $\sigma_{{\rm sh},i}$ for the shift on side $i$, zero for a term of \eqref{atoms} and the corresponding endpoint shift otherwise. The minimum in \eqref{marked} gives
\begin{equation}\label{clipped}
 \big(1+\tau+\min(2a_1+\sigma_{{\rm sh},1},2a_2+\sigma_{{\rm sh},2})-u_1-u_2\big)_+ .
\end{equation}
Indeed, from the first length we subtract its own unmatched retained negative sum and the other unmatched retained positive sum. The result on side $i$ is $1+\tau+2a_i+\sigma_{{\rm sh},i}-u_1-u_2$. Each $\sigma_{{\rm sh},i}$ is determined by the outer sets before any subproducts are taken. Thus every unmatched negative prime cancels in the alternating sum, even when the positive part is active. Consequently the two sets $N'$ must coincide.

For a fixed common $N'$ put $A=1+y$ and $B=M-y$. First set both shifts to zero and omit the positive part in \eqref{clipped}. The alternating sum of the resulting affine expression in $u_1,u_2$ is
\begin{equation}\label{three}
 \begin{cases}
 A+\sigma(P),&\text{if the two positive sets are identical},\\
 -x,&\text{if they differ by one prime of coordinate }x,\\
 0,&\text{if at least two positive marks are unmatched}.
 \end{cases}
\end{equation}
For $B\le A$ the unshifted kernel is already nonnegative, since $|a_1-a_2|\le B$. For $B>A$ we keep all positive sets up to total $B$. We calculate the correction from the positive part exactly.

\section{The quadratic form for the positive marks}\label{secform}
\subsection{The contribution before taking the positive part}
Fix $N'$ with coordinate vector $\mathbf v$ and $0\le y<M$. For $n=|P|$ and $\mathbf x=(v_\ell)_{\ell\in P}$ put
\begin{equation}\label{bfactor}
 b(P,N')=\frac{F_s(\mathbf v)}{\prod_i v_i}\,f_n(\mathbf x;y).
\end{equation}
We take $f_n=0$ off $\sum x_i\le B$. The empty product is one. We work first without the lower cutoff on the coordinates and without restricting $|N'|$. Section~\ref{secnegative} justifies passage to the finite sums.

For $j$ negative marks, \eqref{difference} and the matched measures $v_i\,dv_i$ give the common factor
\begin{equation}\label{negmeasure}
 \frac{F_s(\mathbf v)^2}{j!}\prod_{i=1}^j\frac{dv_i}{v_i}
\end{equation}
in the limits of $2\Re\mathcal A/S$ and $\norm H^2/S$. There is only one factorial since the two negative sets in the squared norm must coincide. The linear term is $2f_0$ times \eqref{negmeasure}. We factor out this common measure algebraically, so the identities also hold where $F_s(\mathbf v)=0$. We write $\mathcal C(y)=2f_0-Q_y$, where $Q_y$ is the full quadratic contribution after the same factorization, including all the differences. We set $\mathcal C(M)=0$.

The part of the squared norm obtained from \eqref{three} is
\begin{equation}\label{energy}
 Q_y^{(0)}(f)=\sum_{n=0}^4\frac1{n!}\int_{\sum x_i\le B}
 \left[\left(A+\sum x_i\right) f_n^2
 -2 f_n\sum_{i=1}^n f_{n-1}(\mathbf x_{\widehat i};y)\right]
 \prod_{i=1}^n x_i\,dx_i .
\end{equation}
The term for $n=0$ is $Af_0^2$. In a cross term the deleted coordinate $x_i$ supplies the factor $-x_i$ in \eqref{three}. Either copy may be the larger set, giving the factor $2n/n!$ after summing over the deleted position.

Use the fourteen indices
\[
 \mathcal B=\{(n,i):0\le n\le4,\ 0\le i\le \kappa_n\},\qquad
 (\kappa_0,\kappa_1,\kappa_2,\kappa_3,\kappa_4)=(0,3,3,2,1).
\]
Let $\mathbf e$ be the unit vector at $(0,0)$. For $z=\sum x_i/B$ take
$f_n=B^{-n}\sum_{i=0}^{\kappa_n}u_{ni}z^i$. Then
\[
 Q_y^{(0)}=\mathbf u^t\big((A+B)G-B\mathsf D\big)\mathbf u .
\]
Here $G,\mathsf D$ are symmetric. Both have entry $1$ at $(00,00)$. For $n\ge1$ put $g_n(i,j)=1/[n!(2n-1)!(2n+i+j)]$. The remaining nonzero entries, up to symmetry, are
\[
 \begin{aligned}
 G_{ni,nj}&=g_n(i,j),&
 \mathsf D_{ni,nj}&=\frac{g_n(i,j)}{2n+i+j+1},\\
 \mathsf D_{ni,(n-1)j}&=n\,g_n(i,j)\frac{(2n-2)_j}{(2n)_j}.
 \end{aligned}
\]
Here $(a)_j$ is the rising factorial, with $(a)_0=1$. Indeed, at fixed $z$ the measure $\prod t_i\,dt_i$ for $t_i=x_i/B$ induces $z^{2n-1}dz/(2n-1)!$. The conditional average of $(z-t_1)^j$ is $z^j(2n-2)_j/(2n)_j$ by the beta integral, also valid for $n=1,j=0$.

\subsection{The range with no correction}
Put $y_0=(M-1)/2=1363/10000>1/32$. For $y_0\le y<M$ set $b_r=\sigma_r(y)=0$ for $1\le r\le12$. Here $B\le A$ and \eqref{energy} is exact. The matrix $G$ is positive definite by its integral representation. For $L_0=2G-\mathsf D$, the successive pivots in symmetric elimination in lexicographic order are all greater than $10^{-8}$. This finite check uses the update $L_{ij}\gets L_{ij}-L_{ir}L_{rj}/L_{rr}$ for $i,j>r$ at step $r$, with no row exchanges. Thus $(A+B)G-B\mathsf D=(A-B)G+BL_0$ is positive definite. Take
\begin{equation}\label{optimum}
 \mathbf u=\big((A+B)G-B\mathsf D\big)^{-1}\mathbf e,\qquad
 \mathcal C(y)=u_{00}.
\end{equation}
Since $A+B=1+M$, the substitution $z=2B/(1+M)$ gives
\begin{equation}\label{shortint}
 I_0:=\int_{y_0}^M\mathcal C(y)\,dy
 =\int_0^1\mathcal R(z)\,dz,\qquad
 \mathcal R(z)=\mathbf e^t(2G-z\mathsf D)^{-1}\mathbf e .
\end{equation}

\subsection{The correction from the positive part}
For $0\le y<y_0$ put $h=B/A-1$. We distinguish the upper limit of integration from the last interpolation node,
\[
 0<h\le h_M=M-1=\frac{1363}{5000},\qquad
 h_*=\frac3{11}=h_M+\frac{7}{55000}.
\]
We define the polynomial profiles on $[0,h_*]$ and use them for the test only on $(0,h_M]$. Scale by $A$ and write
\[
 f_n(A\mathbf t;y)=A^{-n-1}\sum_{i=0}^{\kappa_n}\alpha_{ni}(h)
 \left(\sum t_i\right)^i,\qquad \sum t_i\le 1+h .
\]
If two positive sets of sizes $n,m$ share $k'$ primes, the measures contribute $A^{2k'}A^{n+m-2k'}$, the kernel contributes $A$, and the two coefficients contribute $A^{-n-m-2}$. Thus both the linear term and the squared norm carry the factor $1/A$. In the rescaled variables the matrix of the affine part is
\[
 K(h)=P(h)\big((2+h)G-(1+h)\mathsf D\big)P(h),
 \qquad P(h)=\operatorname{diag}_{ni}(1+h)^{n+i}.
\]

We give an integration rule for the additional matrix $\Delta(h)$ when the first positive set has the larger total. Interchanging the sets gives its transpose. Consider the entry $(ni,mj)$ and sort the coordinates into the following groups.
\[
\begin{array}{lcc}
 \toprule
 \text{Group}&\text{Number}&\text{Sum}\\
 \midrule
 \text{Shared, retained on both sides}&k'& C\\
 \text{First set only, retained}&\ell& U\\
 \text{First set only, omitted}&p&D\\
 \text{Second set only, omitted}&b&E\\
 \text{Second set only, retained}&t&F\\
 \bottomrule
\end{array}
\]
Thus $n=k'+\ell+p$, $m=k'+b+t$. The affine expression in \eqref{clipped}, divided by $A$, is $1+C+2E+F-U$. A correction requires $\ell\ge1$. Write $1+u=C+D+U$. The correction is exactly
\[
 (u-2C-D-2E-F)_+ .
\]
If it is nonzero, $0<u\le h$, $C+E+F<u<1$ and $U>0$. In particular the second set is automatically smaller and satisfies its support constraint. This also proves that the two orientations never overlap.

Let $\mathbf v$ now list the $k'+p+b+t$ coordinates in the groups with sums $C,D,E,F$, in that order. Write $\boldsymbol\omega$ for the vector constant on these groups with respective entries $2,1,2,1$. Integrating the $\ell$ retained coordinates at fixed $U$ gives $U^{\ell-1}/(\ell-1)!$. It follows that
\begin{equation}\label{clipmatrix}
\begin{aligned}
 \Delta_{ni,mj}(h)
 =\sum_{k',\ell,p,b,t}
 &\frac{(-1)^{p+b}}{k'!\,\ell!\,p!\,b!\,t!\,(\ell-1)!}
 \int_0^h\int_{\mathbf v\ge0}
 (1+u)^i(1+u-C-D)^{\ell-1}\\[-2pt]
 &\quad{}\times(C+E+F)^j
 \Big(\prod_{a=1}^{k'}v_a\Big)(u-\boldsymbol\omega\cdot\mathbf v)_+
 \,d\mathbf v\,du .
\end{aligned}
\end{equation}
The sum is over the nonnegative group sizes above with $\ell\ge1$. For clarity, first label the $n$ and $m$ coordinates on the two sides. The number of matchings and choices of the retained coordinates, divided by $n!m!$, is
\[
 \frac{\binom n{k'}\binom m{k'}k'!\binom{n-k'}{\ell}\binom{m-k'}{t}}{n!\,m!}
 =\frac{1}{k'!\,\ell!\,p!\,b!\,t!}.
\]
Shared coordinates carry $v_a\,dv_a$ and all other coordinates carry Lebesgue measure. Omitted primes give the sign $(-1)^{p+b}$.

Every entry is a polynomial. To evaluate \eqref{clipmatrix}, expand the factors preceding the positive part. For a monomial $u^q\mathbf v^{\boldsymbol\nu}$, set $d=1+\dim\mathbf v+|\boldsymbol\nu|$. The simplex integral, including the positive part, is
\begin{equation}\label{monomial}
 \frac{h^{d+q+1}}{d!\,(d+q+1)}
 \prod_a\frac{\nu_a!}{\omega_a^{\nu_a+1}} .
\end{equation}
This follows by scaling $v_a$ by $u/\omega_a$ and applying the Dirichlet integral. For instance, $\Delta_{10,00}=h^2/2$ and $\Delta_{10,10}=h^3/12$. Before adding the differences the full rescaled quadratic matrix is $K+\Delta+\Delta^t$.

\subsection{Orthogonal differences of cutoffs}
For $0\le y<y_0$ put $\xi_r=rh/12$ for $0\le r\le12$. With $\mathbf v$ again denoting the negative coordinates, set
\begin{equation}\label{shiftchoice}
 \sigma_r(y)=A\xi_r,\qquad
 b_r(N')=\frac{F_s(\mathbf v)}{\prod_i v_i}\frac{d_r(h)}{A}
 \qquad (1\le r\le12).
\end{equation}
The largest shift is $Ah=B-A\le2B$, as required in \eqref{offset}. We choose $\mathbf d=(d_1,\ldots,d_{12})$ by minimizing the squared norm for each fixed $h$ and $\boldsymbol\alpha$.

Remove the measure \eqref{negmeasure} and multiply the quadratic form by $A$. For two empty positive sets with shifts $A\xi,A\zeta$, the rescaled kernel in \eqref{clipped} is $1+\min(\xi,\zeta)$. Taking consecutive differences in both variables gives
\[
 \int_0^h \ind_{(\xi_{r-1},\xi_r]}(t)
          \ind_{(\xi_{l-1},\xi_l]}(t)\,dt
 =\frac h{12}\ind_{\{r=l\}} ,
\]
since $\min(\xi,\zeta)$ is the length of the intersection of $(0,\xi]$ and $(0,\zeta]$. The squared norm of their linear combination is therefore $(h/12)\sum_r d_r^2$.

To compute the cross terms, take a positive set of total $a$ in the rescaled variables with retained sum $u$. Against the empty positive set at shift $A\xi$, $0\le\xi\le h$, the kernel is $(1+\min(2a,\xi)-u)_+$. Subtract its value at shift zero. The change in the affine part is independent of the retained subset and cancels for every nonempty set. For the empty set it is zero. If $2a<\xi$ both corrections vanish since $u\le a<1$. The change in the correction is therefore always
\[
 (u-1-\xi)_+-(u-1)_+ .
\]
Dividing all positive coordinates in the first term by $1+\xi$ gives the cross vector
\begin{equation}\label{crossvec}
 w_{ni}(\xi;h)=(1+\xi)^{n+i+1}
 \Delta_{ni,00}\!\left(\frac{h-\xi}{1+\xi}\right)-\Delta_{ni,00}(h).
\end{equation}
The exponent accounts for $n$ coordinates, the degree $i$ and the kernel. In particular $w_{00}=0$. Put $\gamma_r=\boldsymbol\alpha^t\mathbf w(\xi_r;h)$, so $\gamma_0=0$. A consecutive difference gives the cross term $\gamma_r-\gamma_{r-1}$.

Write $\mathcal E_0(h)=2\alpha_{00}-\boldsymbol\alpha^t(K+\Delta+\Delta^t)\boldsymbol\alpha$ for the unshifted expression. The differences leave $J$ and the mixed main term unchanged. Hence
\[
 A\mathcal C(y)=\mathcal E_0(h)
 -\sum_{r=1}^{12}\left(2d_r(\gamma_r-\gamma_{r-1})+\frac h{12}d_r^2\right).
\]
Completing the square gives our choice of coefficients and the resulting value
\begin{equation}\label{scaled}
 d_r(h)=-\frac{12}{h}(\gamma_r-\gamma_{r-1}),\qquad
 A\mathcal C(y)=\mathcal E(h):=\mathcal E_0(h)
 +\frac{12}{h}\sum_{r=1}^{12}(\gamma_r-\gamma_{r-1})^2 .
\end{equation}
By \eqref{monomial}, $\Delta_{ni,00}(h)$ has degree at most $n+i+1$ and is divisible by $h^2$. In \eqref{crossvec} at $\xi=\xi_r$, each term of degree $j$ in this polynomial becomes a multiple of $(1+\xi_r)^{n+i+1-j}(h-\xi_r)^j$ before subtraction. Thus for the quadratic profiles below each $\gamma_r$ is a polynomial of degree at most eight divisible by $h^2$. In particular $d_r$ extends polynomially across zero with $d_r(0)=0$.

\subsection{Explicit coefficients and rational bounds}
The vector $\boldsymbol\alpha$ is the quadratic interpolant through the three columns in the table below, divided by $1000$. If $a,b,c$ are the three integers in row $ni$ and $v=h/h_*=11h/3$, then
\[
 1000\alpha_{ni}(h)=a(1-v)(1-2v)+4bv(1-v)+cv(2v-1).
\]
The integers specify the test exactly. One way to obtain them is to use a single trial difference from zero to $2h/3$ with coefficient $9h/10$, solve
\[
 (K+\Delta+\Delta^t)\boldsymbol\alpha
   =\mathbf e-(9h/10)\mathbf w(2h/3;h)
\]
at each node, and round $1000\boldsymbol\alpha$ to the nearest integers. We keep this table fixed while optimizing the twelve coefficients in \eqref{scaled}.
\begin{center}
\small\renewcommand{\arraystretch}{1.09}
\begin{tabular}{@{}crrr@{\qquad\qquad}crrr@{}}
\toprule
$ni$ & $0$ & $h_*/2$ & $h_*$ & $ni$ & $0$ & $h_*/2$ & $h_*$\\
\midrule
00&1517&1708&1896& 22&15973&27107&16403\\
10&2542&3119&3491& 23&-5437&-10651&-5769\\
11&-4663&-5907&-6137& 30&24182&12518&18071\\
12&4530&5820&5540& 31&-39679&-2222&-15399\\
13&-1658&-2191&-1952& 32&18720&-7581&260\\
20&7886&10504&9639& 40&45125&114852&66837\\
21&-17194&-25572&-18714& 41&-35157&-114551&-65370\\
\bottomrule
\end{tabular}
\end{center}
The polynomial in \eqref{scaled} defines $\mathcal E(h)$ on $[0,h_*]$, including $h=0$ and $h_M<h\le h_*$. The identity with $A\mathcal C(y)$ applies only for $0<h\le h_M$. At $y=y_0$ we use the exact optimizer in \eqref{optimum}. Put $\boldsymbol\alpha_0=\boldsymbol\alpha(0)$ and $\boldsymbol\alpha_*=L_0^{-1}\mathbf e$. Since $\Delta(0)=0$ and the differences vanish at $h=0$, completing the square gives
\[
 (1+y_0)\mathcal C(y_0)-\mathcal E(0)
 =(\boldsymbol\alpha_0-\boldsymbol\alpha_*)^t L_0(\boldsymbol\alpha_0-\boldsymbol\alpha_*)>0 .
\]
Indeed, the rounded first column satisfies $L_0\boldsymbol\alpha_0\ne\mathbf e$ and $L_0$ is positive definite. The point $y_0$ has zero mass in \eqref{measureid}. The atom at $y=0$ uses $h=h_M$.

We shall prove
\begin{equation}\label{strict}
 1.00000168<\mathcal I:=\int_0^M\mathcal C(y)\,dy<1.00000171 .
\end{equation}
Only the lower bound is needed. The following rational bounds give a way to reproduce the calculation.

For $I_0$ in \eqref{shortint}, put $\mathbf v_0=\mathbf e$ and solve $G\mathbf v_{j+1}=\mathsf D\mathbf v_j$. Write
\[
 P_{59}(z)=\sum_{j=0}^{59}\frac{\mathbf e^t\mathbf v_j}{2^{j+1}}z^j,\qquad
 C_*=\mathbf e^t L_0^{-1}\mathbf e .
\]
Each eigenvalue $\lambda$ of $G^{-1/2}\mathsf DG^{-1/2}$ is less than two. The remainder in the finite geometric expansion of $(2-z\lambda)^{-1}$ satisfies
\[
 0\le\frac{(z\lambda/2)^{60}}{2-z\lambda}
 \le z^{59}\frac{(\lambda/2)^{60}}{2-\lambda}
 \qquad(0\le z\le1)
\]
because $2-z\lambda\ge z(2-\lambda)$. Using $G\mathbf e=\mathbf e$ and $\mathcal R(1)=C_*$, the spectral theorem and the recurrence give
\begin{equation}\label{rational}
 0.78231812<\int_0^1P_{59}(z)\,dz
 \le I_0\le\int_0^1P_{59}(z)\,dz+
 \frac{C_*-P_{59}(1)}{60}<0.782318136.
\end{equation}

On $0\le y<y_0$ substitute $dy/A=-dh/(2+h)$. Thus
\[
 \mathcal I=I_0+I_1(h_M),\qquad
 I_1(t)=\int_0^t\frac{\mathcal E(h)}{2+h}\,dh\qquad (0\le t\le h_*).
\]
Write $\mathcal E(h)=\sum_{j=0}^{15}e_jh^j$ using \eqref{scaled}. Indeed $\deg\Delta_{ni,mj}\le n+i+m+j+1\le11$ by \eqref{monomial}, so $\deg\mathcal E_0\le15$. The sum of squares in \eqref{scaled} has degree at most sixteen before division by $h$. Substitution of the table gives, for $0\le h\le h_*$,
\begin{equation}\label{polycheck}
 1.28565< e_0+\sum_{e_j<0}e_jh_*^j
 \le\mathcal E(h)\le\sum_{e_j>0}e_jh_*^j<2.12802 .
\end{equation}
For $0\le t\le h_*$ put
\[
 V_m(t)=\sum_{j=0}^{15}\sum_{i=0}^m
 \frac{(-1)^i e_j t^{i+j+1}}{2^{i+1}(i+j+1)} .
\]
The odd and even partial sums of the geometric series for $(2+h)^{-1}$ give lower and upper bounds, respectively. We may multiply them by $\mathcal E(h)$ by \eqref{polycheck}. Integrating up to $h_M$ with the interpolation variable still equal to $11h/3$ gives
\begin{equation}\label{rational2}
 0.2176835687<V_9(h_M)\le I_1(h_M)\le V_{10}(h_M)<0.2176835688.
\end{equation}
Both outer inequalities are rational comparisons. Adding \eqref{rational} and \eqref{rational2} proves \eqref{strict}.

For comparison put $\mathcal I_{\rm ref}=I_0+I_1(h_*)$. The same calculation at $h_*$ gives $1.000107<\mathcal I_{\rm ref}<1.000109$. By \eqref{shortint}, $I_0$ is independent of $M$. Only the upper limit of $I_1$ changes when one restricts the profiles to $[0,h_M]$.

Keep the table and the endpoint $h_M$ fixed. Replacing $\mathcal E$ by $\mathcal E_0$ gives $0.99968<\mathcal I|_{\mathbf d=0}<0.99969$. For the trial difference used to generate the table, take $d_1=\cdots=d_8=9h/10$ and $d_9=\cdots=d_{12}=0$. The differences telescope to a single shift of $2h/3$. Repeating the calculation with $\mathcal E_0-(9h/5)\gamma_8-(2h/3)(9h/10)^2$ gives $0.99995<\mathcal I_{\rm trial}<0.99996$. In both comparisons the bounds $1.27$ and $2.14$ follow by grouping coefficients by sign as in \eqref{polycheck}. Appendix~\ref{recompute} gives an independent evaluation of all three integrals.

\section{Summing over the conjugated factors}\label{secnegative}
\begin{lemma}\label{density}
For $s>0$ and $\mathbf v=(v_1,\ldots,v_n)\in(0,\infty)^n$, put
\[
 y=\sum_{i=1}^n v_i,\qquad
 F_s(\mathbf v)=\sum_{E\subseteq[n]}(-1)^{n-|E|}
              \left(s-\sum_{i\in E}v_i\right)_+ .
\]
Define a positive measure $\nu_s$ on $[0,\infty)$ by
\[
 \int g\,d\nu_s
 =\sum_{n\ge0}\frac1{n!}\int_{(0,\infty)^n}
 g(y)F_s(\mathbf v)^2\prod_{i=1}^n\frac{dv_i}{v_i}
\]
for nonnegative Borel functions $g$, with term $s^2g(0)$ for $n=0$. Then
\begin{equation}\label{measureid}
 d\nu_s(y)=s^2\,d\delta_0(y)+\min(y,s)\,dy .
\end{equation}
In particular the defining series converges absolutely for every compactly supported,
Lebesgue integrable Borel function $g$ with finite $g(0)$.
\end{lemma}

\begin{proof}
Write $K_s(z)=\int e^{-zy}\,d\nu_s(y)$ for $z>0$, allowing the value $+\infty$.
For $a>0$ and fixed $\mathbf v$, the Fourier transform in $s$ of $e^{-as}F_s(\mathbf v)$,
extended by zero to $s<0$, is
\[
 \int_0^\infty e^{-(a+it)s} F_s(\mathbf v)\,ds
   =\frac{\prod_{i=1}^n(e^{-(a+it)v_i}-1)}{(a+it)^2}.
\]
Applying Plancherel before summing over $n$, we obtain by Tonelli's theorem
\[
 \int_0^\infty e^{-2as}K_s(z)\,ds
 =\frac1{2\pi}\int_{\mathbb R}\frac1{(a^2+t^2)^2}
 \exp\!\left\{\int_0^\infty e^{-zv}|1-e^{-(a+it)v}|^2\frac{dv}{v}\right\}dt .
\]
The inner integral converges at both ends. Expanding the square and using
$\int_0^\infty(e^{-uv}-e^{-wv})\,dv/v=\log w-\log u$ for $\Re u,\Re w>0$
with principal logarithms, we find that the exponential equals
\[
 \frac{(z+a)^2+t^2}{z(z+2a)}=1+\frac{a^2+t^2}{z(z+2a)}.
\]
Consequently
\[
 \int_0^\infty e^{-2as}K_s(z)\,ds
 =\frac1{4a^3}+\frac1{2az(z+2a)}
 =\int_0^\infty e^{-2as}\left(s^2+\frac{1-e^{-zs}}{z^2}\right)ds .
\]
At $z=1$, uniqueness of the Laplace transform gives $K_s(1)=s^2+1-e^{-s}$
for almost every $s>0$. The substitution $v_i=su_i$ gives $K_s(z)=s^2K_1(sz)$.
Thus $K_1(s)=1+(1-e^{-s})/s^2$ almost everywhere, hence everywhere on $(0,\infty)$
by monotonicity of $K_1$ and continuity of the right side. Scaling back gives
\[
 K_s(z)=s^2+\frac{1-e^{-zs}}{z^2}
       =s^2+\int_0^\infty e^{-zy}\min(y,s)\,dy .
\]
Uniqueness of the Laplace transform for positive measures now proves \eqref{measureid}.
\end{proof}

\subsection{From the integral to a finite test}
\begin{proof}[Proof of Proposition~\ref{target}]
Apply Lemma~\ref{density} to the factor \eqref{negmeasure}. Including all negative sets in the continuous calculation, we obtain for the normalized difference in \eqref{goal} the expression
\begin{equation}\label{total}
 s^2\mathcal C(0)+\int_0^M\min(y,s)\mathcal C(y)\,dy .
\end{equation}
Denote \eqref{total} by $T_s$ and write $\mathcal I=\int_0^M\mathcal C(y)\,dy$. For $0\le y\le s<1/32<y_0$, \eqref{polycheck} implies $\mathcal C(y)<2.14$ and $\mathcal C(0)>1.27$. Keeping the atom at zero in \eqref{measureid} gives
\[
 T_s-s\mathcal I=s^2\mathcal C(0)-\int_0^s(s-y)\mathcal C(y)\,dy
 > (1.27-2.14/2)s^2=s^2/5 .
\]
In particular $T_s>s$ by \eqref{strict}.

We now choose a finite test. By \eqref{difference} and \eqref{clipped} the unmatched negative marks have already cancelled, leaving the measure \eqref{negmeasure}. We first check the behaviour of the profiles as $y\uparrow M$. For $y_0\le y<M$, the matrix in \eqref{optimum} is $(A-B)G+BL_0$. It stays positive definite up to $B=0$, so its inverse is uniformly bounded. In fact, for sufficiently small $B$,
\[
 \mathbf u=\frac{1}{1+M}\sum_{\ell\ge0}
 \left(\frac{B}{1+M}G^{-1}\mathsf D\right)^\ell G^{-1}\mathbf e .
\]
Since $G$ is block diagonal and $\mathsf D$ is block tridiagonal in $n$, the $n$th block of the summand vanishes for $\ell<n$. Hence $u_{ni}=O(B^n)$, which cancels the factor $B^{-n}$ in $f_n$ on $\sum x_i\le B$. For $0\le y<y_0$, the polynomial profiles, the coefficients $d_r$ and the shifts are bounded on their compact ranges. Thus the positive integrals, even with absolute values, are bounded uniformly in $y$ and are integrable against \eqref{negmeasure} by Lemma~\ref{density}.

Fix $s$ and omit $M-\delta<y\le M$. By \eqref{measureid} the loss tends to zero with $\delta$. Absolute integrability then permits us to restrict to at most $K_0$ negative marks with a loss tending to zero as $K_0\to\infty$. Finally require every coordinate to be at least $\epsilon_0$. Bounded convergence in the positive variables and dominated convergence against \eqref{negmeasure} justify this last step. Choose the three cutoffs in this order so that the total change is less than $(T_s-s)/2$.

Impose all restrictions on the outer sets in \eqref{atoms} and \eqref{offset}. For each admissible pair we retain the entire alternating sum over $I\subseteq P$ and $E\subseteq N'$, preserving the cancellations in \eqref{difference} and \eqref{clipped}. With $s,\delta,K_0,\epsilon_0$ fixed in that order, \eqref{bfactor}, \eqref{shiftchoice} and \eqref{scaled} give bounded weights continuous almost everywhere. As $X\to\infty$, the limits in Section~\ref{sectest} give the restricted integral up to $o(1)$ and $\norm J^2\ll S$. This proves \eqref{goal}.

\end{proof}

With the table fixed, \eqref{total} gives $T_s/s\to\mathcal I$ as $s\downarrow0$. Omitting the differences puts this limit below one. The unshifted test still gives $T_s>s$ at $s=0.002$, since $1.27<\mathcal E_0(h)<2.14$ by Appendix~\ref{recompute} and $0.99968+0.002/5>1$. The differences allow us to take $s$ arbitrarily small with the same table.

\section{Large values and distinct prime conductors}\label{largeend}
\subsection{Passage to the central value}
By \eqref{marked} and \eqref{absproof}, $\norm{B_s}^2/S=s+o(1)$. Since $|\eps_\chi|=1$, we have from \eqref{rootid}
\[
 2|\ip{\calL}J|\ge 2\Re\mathcal A-\norm H^2-\norm{B_s}^2 .
\]
Proposition~\ref{target} and Cauchy--Schwarz imply
\begin{equation}\label{central}
 |\ip{\calL}J|\gg S,\qquad \E_X[W|\calL|^2]\gg S.
\end{equation}
Given $0<c<C_+$ and $0<\eta<1-c^2/C_+^2$, choose $s$ sufficiently small in Proposition~\ref{target}, then $\theta,\lambda$ so that
\begin{equation}\label{margin}
 0<\theta<\frac{1-s}{2(3+4M-s)},\quad
 0<\lambda<2\sqrt{2(1-\eta)},\quad
 c<\lambda\sqrt\theta/2.
\end{equation}
This is possible since the upper limit of $\lambda\sqrt\theta/2$ tends to $\sqrt{(1-\eta)/(3+4M)}=C_+\sqrt{1-\eta}$ as $s\downarrow0$. With these parameters, \eqref{mass}, \eqref{lowerG} and \eqref{central} give
\[
 \log\max_{(p,\chi)\in\calF_{k,d}(X)}|\calL_\chi|
 \ge \tfrac12\lambda\Phi(N)-O(1)
 =\big(\tfrac12\lambda\sqrt\theta+o(1)\big)\Phi(X).
\]
This proves \eqref{extreme}. For example, $c=\sqrt{11/89}$ permits every fixed $0<\eta<7/111250$ in \eqref{margin}.

\subsection{A higher moment of the resonator}
Use the model of Section~\ref{averages} and let $\mathcal Q$ be the set of prime factors of $M_0$. By Lemma~\ref{set}, every $m\in\calM$ divides $M_0^2$, so these coordinates suffice. Set $R(z)=D^{-1/2}\sum_{m\in\calM}z(m)$ and $F=R(z)\ol{z(M_0)}$. Its $D$ frequencies are distinct modulo $k$ and each has at most $J_0$ nonzero coordinates. Thus $\E|F|^2=1$ and every frequency of $F^j$ has support size at most $jJ_0$. By \eqref{tensor} and Parseval,
\[
 \E|F|^{4j}\le (k+3)^{2jJ_0}(\E|F|^{2j})^2.
\]
For $j=1,2$ the successive exponents of $(k+3)^{J_0}$ are $2,8$. All resonator indices are coprime to $2k$, so \eqref{randomdiag} identifies $\mathcal D$ on their product ratios with the independent model for either parity. Hence $\E|F|^8$ is the main term of $\E_X W^4$. The absolute coefficient sum in $|R|^8$ is $D^4$, and the logarithms of the indices are $O(Z)$. Lemma~\ref{prime} therefore gives
\begin{equation}\label{fourth}
 \E_X W^4=\E|F|^8+O(X^{-1/2+4\theta+o(1)})\le (k+3)^{8J_0}+o(1),
\end{equation}
since $\theta<1/(6+8M)=625/10113<1/16$.

\subsection{Unweighted moments}
Write $\|F\|_{s,X}=(\E_X|F|^s)^{1/s}$. We shall use
\begin{equation}\label{unweighted}
 \|\calL\|_{2,X}+\|J\|_{6,X}\ll(\log X)^{O_k(1)}.
\end{equation}
In \eqref{unweighted} the implied constant and the threshold for $X$ may depend on $k,w$ and the fixed test in Proposition~\ref{target}. In particular, we allow for the constant in \eqref{polybound}. The exponent depends only on $k$.

As in Section~\ref{averages}, for positive integers $m,n$ we have
\[
 |\mathcal D(m/n)|\le\E[z(m)\ol{z(n)}]
   =\ind_{\{\nu_q(m/n)\equiv0\bmod k\ \text{for all }q\nmid 2k\}},
\]
by unramifiedness away from $2k$. Indeed, $\E z_q^j=\ind_{k\mid j}$ when $q\nmid 2k$. Thus, after taking absolute values of the coefficients in a moment expansion, we may bound its main term by averaging the resulting Laurent polynomial in $z_q$, with $\ol{z_q}=z_q^{-1}$.

Choose $Y^r=\sqrt p$ in \eqref{afe}. For any fixed $A>0$, uniformly on the support of $w$,
\[
 |\calL_\chi|\le 2\left|\sum_{n\le M_1}\frac{\chi(n)}{\sqrt n}V(n/\sqrt p)\right|
                  +O_A(X^{-A}),\qquad M_1=\sqrt X(\log X)^2.
\]
On squaring, $u\mapsto V(m/\sqrt{Xu})V(n/\sqrt{Xu})$ has uniformly bounded $C^4[1,2]$ norm by the estimates following \eqref{afe}. Lemma~\ref{prime} costs $O(X^{-1/2}M_1\log^2 X)=O(\log^4 X)$ in total. Taking absolute values, using $0<V\le1$ and extending the sum to integers with all prime factors at most $M_1$ gives the majorant
\[
 \sum_{m,n\le M_1}\frac{|\mathcal D(m/n)|}{\sqrt{mn}}
 \le\prod_{q\le M_1}\E|1-z_q/\sqrt q|^{-2}
 \ll_k(\log X)^{O_k(1)}.
\]
At $q\nmid 2k$ the factor is $1+O_k(1/q)$ since $\E z_q=0$. The finitely many remaining factors are bounded in terms of $k$.

We estimate the sixth moment of $J=B_sP_*$ directly. Truncate $B_s$ at $Y^s(\log X)^2$ with negligible error. By \eqref{polybound} the sum of the absolute coefficients of the product is $\ll Y^{(M+s)/2}\log X$. Thus in the sixth moment the total error from Lemma~\ref{prime} is
\[
 \ll X^{-1/2+o(1)}Y^{3(M+s)}=o(1),
\]
since $(2M+7s-3)/(2R_*)=-1/2+3(M+s)/R_*$ increases with $s$ and at $s=1/32$ equals $-4721/322366<0$. For the main term we first take absolute values of coefficients in the expansion and then apply the model bound for $|\mathcal D|$. With $H_0=Y^s(\log X)^2$ the resulting expectation is bounded by a fixed multiple of
\[
 \E\left[
 \prod_{q\le H_0}|1-z_q/\sqrt q|^{-6}
 \prod_{Z<q\le Y^M}\left(1+\frac{z_q+z_q^{-1}}{\sqrt q}\right)^6\right].
\]
This follows from \eqref{polybound} by multiplication of Laurent series with nonnegative coefficients and retention of the allowed exponents. Each local expectation at $q\nmid2k$ is $1+O(1/q)$, including primes appearing in both products, since the terms linear in $z_q,z_q^{-1}$ have zero expectation. The product is bounded by a power of $\log X$. This proves \eqref{unweighted}.

\subsection{Counting conductors}
Let $E=\{(p,\chi)\in\calF_{k,d}(X):|\calL_\chi|\ge\exp(c\Phi(X))\}$. The complement contributes to $\ip{\calL}J$ at most
\[
 e^{c\Phi(X)}(\E_X W)^{1/2}\norm J\ll e^{c\Phi(X)}\sqrt S=o(S)
\]
in modulus, by \eqref{mass}, \eqref{lowerG}, \eqref{goal} and \eqref{margin}. Applying H\"older's inequality with exponents $2,6,4,12$ to \eqref{central}, we obtain
\[
 S\ll\E_X[\ind_E|\calL J|W]
 \le\|\calL\|_{2,X}\|J\|_{6,X}(\E_X W^4)^{1/4}(\E_X\ind_E)^{1/12}.
\]
By \eqref{fourth} and \eqref{unweighted},
\[
 \E_X\ind_E\gg S^{12}(k+3)^{-24J_0}(\log X)^{-O_k(1)}.
\]
Each prime contributes $O_{k,w}(\log X/X)$ since it supports at most $\varphi(k)$ characters of exact order $k$. We conclude that
\[
 \#\{p:\exists\,\chi,\ (p,\chi)\in E\}
 \gg_{k,w} \frac{X}{\log X}\,\E_X\ind_E
 \gg X(k+3)^{-24J_0}(\log X)^{-O_k(1)}.
\]
Here $S\ge1$ for large $X$. Since $\theta$ is fixed, $\log_j N\sim\log_j X$ for $j=2,3$. Substituting \eqref{degree} and absorbing the powers of $\log X$ into the exponential proves \eqref{number} and completes the proof of Theorem~\ref{main}.

\clearpage
\appendix
\section{A finite check of the zero statistic}\label{certificate}
\subsection{From the integral to smooth bands}

We verify the two bounds in Section~\ref{gapsection} by evaluating \eqref{finite} at $a=8699105/10^7$. In the code below $v+Bx+Cx^2$ is the upper bound for $\mathcal B(x,0)$.
\begin{quote}\small
\begin{verbatim}
from fractions import Fraction as Q
from math import factorial as f
a, N = Q(8699105, 10**7), 128
def lower(b, c):
    p = [1, -b-c, 2*b+9*c, -21*c, 14*c]
    return 1-(1+b*b/5+c*c/9)/a + sum(
        a**j*p[i]*p[l]*Q(f(i+l+1)*f(j), 2*f(i+l+j+2))
        for j in range(1,N+1) for i in range(5) for l in range(5))
tail = a**(N+1)/(2*(1-a)*(N+2)*(N+3))
def upper(b):
    return lower(Q(b),Q(0)) + 2*(1+b*b)*tail
u, v, w = map(upper, [-1,0,1])
B, C = (w-u)/2, (w+u)/2-v
assert C < 0 and v-B*B/(4*C) < -Q(781, 10**9)
assert lower(Q(23,1250),Q(27,10000)) > Q(13333, 10**11)
\end{verbatim}
\end{quote}
With $\beta=23/1250$ and $\omega=27/10000$ take
\[
 n=2^{25},\quad m=n-1,\quad x_j=j/n,\quad u_j=ax_j/2,\quad
 r=1-10^{-9}.
\]
Choose $\widehat g_j$ as in Section~\ref{gapsection}, equal to one on the central fraction $r$ of each interval in its band. Since $|u|$ is affine on either interval, these central portions have total mass $r v_j$ under $|u|\,du$.

Put $D_0=1+\beta+\omega$ and $D_1=3\beta+10\omega$. On $[-1,1]$ we have $\Psi\ge1-\beta-\omega>0$, $|\Psi|\le D_0$ and $|\Psi'|\le D_1$. Hence $0<L\le D_0$ and $|\partial_z F|\le D_1$ in \eqref{bandconv}. Differentiating $L(x)=F(x,1-x)$ under the integral gives $|L'(x)|\le D_1\int_{-1}^1(1-v)\,dv/2=D_1$.

For $H(x)=q(x)L(x)^2$ we use $xq(x)\le1$ and $x|q'(x)|=ax/(1-a+ax)^2\le1/(4(1-a))$ to obtain
\[
 x|H'(x)|\le D_0^2/(4(1-a))+2D_1D_0<2.18.
\]
On $[x_{j-1},x_j]$ this gives $x|H(x)-H(x_j)|\le2.18(x_j-x)$. Include the final interval with $x_n=1$ and $H(1)=0$. It follows that
\[
 \left|\frac12\int_0^1 xH(x)\,dx-
 \frac12\sum_{j=1}^{n}H(x_j)\int_{x_{j-1}}^{x_j}x\,dx\right|
 \le\frac{2.18}{4n}.
\]

By \eqref{bandconv} and positivity, $C_j\ge r v_j(L(x_j)-D_1/n)/a$ and $V_j\le v_j$. Since $\lambda_j\ge0$, the loss in \eqref{diffmean} relative to the endpoint sum is at most
\[
 \frac12\sum_{j=1}^{n}q(x_j)
 \left(2(1-r)D_0^2+\frac{2D_1D_0}{n}\right)
 \int_{x_{j-1}}^{x_j}x\,dx
 \le (1-r)D_0^2+\frac{D_1D_0}{n},
\]
since $xq(x_j)\le1$ on each interval. Consequently
\[
 \lim_{X\to\infty}\Ew(W_0-W)\ge
 \mathcal B_{128}(\beta,\omega)-\frac{2.18}{4n}-(1-r)D_0^2-\frac{D_1D_0}{n}
 >1.135\cdot10^{-7}.
\]
The number of bands is fixed, so \eqref{transferformula} still gives a power saving for each fixed $\delta<(1-a)/2$. For instance, $c=\sqrt{13}/10$ permits every fixed $0<\eta<179/260179$ in \eqref{countbound}.

\subsection{Direct summation over the bands}
There is a second way to verify the finite test. Put $m_j=(j-1/2)/n$, $w=r/(2n)$ and $I_j=[m_j-w,m_j+w]$. On $I_j$ we have $\widehat g_j(az/2)=1$. Write $\ol L_j$ for the average of $F(z,1-x_j)$ over $I_j$ with respect to $z\,dz$. Expanding \eqref{bandconv} gives
\[
 F(z,d)=1+\frac{\beta}{2}(3z^2+d^2-1)
       +\frac{\omega}{8}\big(35z^4+(70d^2-30)z^2+7d^4-10d^2+3\big).
\]
Thus $\ol L_j$ is obtained by setting $d=1-x_j$ and replacing $z^2,z^4$ by their respective averages
\[
 m_j^2+w^2,\qquad m_j^4+\tfrac{10}3m_j^2w^2+w^4 .
\]
Using both signs of the frequency gives $C_j\ge r v_j\ol L_j/a$. With $L_j=L(x_j)$ we have $\lambda_j=q(x_j)L_j/a$, so $V_j\le v_j$ bounds the $j$th summand of \eqref{diffmean} from below by
\[
 t_j=\frac{2j-1}{4n^2}\,q(x_j)\big(2rL_j\ol L_j-L_j^2\big).
\]
Hence $\lim_{X\to\infty}\Ew(W_0-W)\ge D_n$ with
\[
 D_n=1-\frac{1+\beta^2/5+\omega^2/9}{a}
       +10^{-21}\sum_{j=1}^{n-1}\lfloor10^{21}t_j\rfloor .
\]
The following values use the same $r$ in both rows.
\[
\begin{array}{crr}
 \toprule
 n & \sum_{j=1}^{n-1}\lfloor10^{21}t_j\rfloor & \text{Lower bound for }D_n\\
 \midrule
 2^{24}&149622426823173396052&1.12803\cdot10^{-7}\\
 2^{25}&149622436940214011957&1.22920\cdot10^{-7}\\
 \bottomrule
\end{array}
\]
To reproduce the integer sums, clear denominators in $(1-a+ax_j)10^{21}t_j$, a polynomial of degree at most ten in $j$. Its first eleven values determine all subsequent ones by forward differences. Divide by the corresponding positive affine denominator, taking the floor at each step. The preceding integral estimate proves positivity independently of these sums.

\section{An explicit constant in a weighted second moment}\label{oldcorr}

Fix either admissible parity and use the notation of Sections~\ref{galsec}--\ref{largeend}. We give a test in which each term has at most one marked prime. Use the set in Lemma~\ref{set} with $0<\theta<7/174$ and reset $Y=X^{11/87}$ and $S=\gal\log Y$. Lemma~\ref{kernel} still applies since $Y^M<X$ and the length exponents lie in a compact subinterval of $(0,87/11)$. Under $\mathrm H_{k,2k}$, we show that for all sufficiently large $X$,
\[
 \E_X[W|\calL|^2]\ge 7.29\times10^{-4} S.
\]
This numerical constant is specific to the scales above. The proof of Theorem~\ref{main} uses \eqref{central} with the parameters in \eqref{scale}.

\subsection{A correction with zero mixed main term}
Put $\omega=4/11$, $T=18/11$, $a=b=5/2$ and $\beta=3/2$. Sums below run over primes $Z<\ell\le Y$, with $v=v_\ell=\log_Y\ell$, $h_\ell=v/\sqrt\ell$ and $Z_\ell=\chi(\ell)-\beta\ol{\chi(\ell)}$. Define
\[
\begin{aligned}
 Q&=\sum_\ell h_\ell Z_\ell B_{T+v},&
 U&=\sum_\ell h_\ell Z_\ell B_1,&
 D_*&=\sum_\ell\frac{v}{\ell}(B_{T+2v}-B_T),\\
 H&=bB_\omega+aB_T+Q,&
 J&=bB_\omega+aB_1+U,& H_*&=H-D_* .
\end{aligned}
\]
The difference in $D_*$ leaves $J$ unchanged. Indeed, by \eqref{afe},
\[
\begin{aligned}
 \mathcal A_*&=b\ip{A_1}{B_\omega}+a\ip{A_T}{B_1}
 +\sum_\ell h_\ell\ip{A_{T+v}}{Z_\ell B_1}
 -\sum_\ell\frac v\ell\ip{A_{T+2v}-A_T}{B_1}\\
 &=\ip{\calL}J-\E_W[\eps_\chi\ol{B_1 H_*}].
\end{aligned}
\]
In Lemma~\ref{kernel}, the total error from \eqref{transfer} is
\[
 \ll X^{-1/2+\theta+o(1)}
 \big(\sqrt X\,Y^{-7/22}+Y^{T+2}\big)=o(1),
\]
since $\sum h_\ell Y^{-v/2}=\sum v/\ell\ll1$ and $\sum h_\ell Y^{v/2}=\sum(v/\ell)Y^v\ll Y$.
By Mertens' theorem the measures $\sum(v/\ell)\delta_v$ converge weakly to $dv$ on $[0,1]$. Thus \eqref{marked} gives $\norm{B_1}^2/S\to1$ and
\[
 \mathcal A_*/S\to b\omega+a+\int_0^1(1-\beta(1-v))\,dv=161/44=:\mu,
\]
as the two terms in the last sum defining $\mathcal A_*$ have identical leading terms.

\subsection{Evaluation of the two norms}
We record the limits after division by $S$. For $Q$ set $s=T$, and for $U$ set $s=1$. The last two columns split the squared norm by equality of the two primes.
\[
\begin{array}{c|cc|cc}
 F & \ip{B_\omega}F & \ip{B_s}F & \text{equal} & \text{distinct}\\ \hline
 Q & -58/121 & -29/22 &247/66&52/33\\
 U & -46/121 & -1/4 &13/8&7/12
\end{array}
\]
Indeed, with $r=\omega,s$ the first two entries integrate $(r-v)_+-\beta r$ for $Q$ and $(r-v)_+-\beta\min(r,1-v)$ for $U$. Equal primes give $(1+\beta^2)\int_0^1 v\,t(v)\,dv$, with $t(v)=T+v,1$ respectively, since the terms with exponents $\pm2$ cost $O(\sum_{\ell>Z}\ell^{-3/2})$. For distinct primes \eqref{marked} gives the respective integrands on $[0,1]^2$
\[
 \tfrac14 T+\tfrac12(v+w)+2\min(v,w),\qquad
 (1+\beta^2)(1-\max(v,w))-2\beta(1-v-w)_+ .
\]
For example, the distinct-prime contribution for $Q$ comes from the four terms
\[
 T-|v-w|-\beta(T-v)-\beta(T-w)+\beta^2 T.
\]
The unmarked terms have limiting inner products $\min(r,s)$ after division by $S$. Combining the unmarked terms, the two cross terms and the last two entries of each row gives
\[
 \begin{aligned}
 \frac{\norm H^2}{S}
 &\longrightarrow b^2\omega+a^2T+2ab\omega-\frac{116b}{121}-\frac{29a}{11}+\frac{117}{22}
 =\frac{3237}{242},\\
 \frac{\norm J^2}{S}
 &\longrightarrow b^2\omega+a^2+2ab\omega-\frac{92b}{121}-\frac a2+\frac{53}{24}
 =\frac{35213}{2904}=:\xi .
 \end{aligned}
\]

\subsection{The gain in the second moment}
The correction is asymptotically orthogonal to $B_\omega,B_T$ after normalization by $S$. In $\ip Q{D_*}$ the positive mark gives $\min(T+v,T+2w-v)-(T-v)=2\min(v,w)$ and the negative mark gives zero. The same kernel occurs in $\norm{D_*}^2$, so
\[
 \frac{\ip H{D_*}}{S},\ \frac{\norm{D_*}^2}{S}
 \longrightarrow 2\int_0^1\!\!\int_0^1\min(v,w)\,dv\,dw=\frac23 .
\]
Thus $\norm{H_*}^2/S\to3237/242-2/3=9227/726=:\nu$. Applying Cauchy--Schwarz to both terms in the identity for $\mathcal A_*$ yields
\[
 \liminf_{X\to\infty}\frac{\E_X[W|\calL|^2]}{S}
 \ge \frac{(\mu-\sqrt{\nu})^2}{\xi}
 >\frac{(\mu-3.56502)^2}{\xi}>7.29\times10^{-4}.
\]

By \eqref{mass} and \eqref{lowerG} this implies
\[
 \log\max_{(p,\chi)\in\calF_{k,d}(X)}|\calL_\chi|
 \ge \big(\lambda\sqrt\theta/2+o(1)\big)\Phi(X).
\]
For each fixed $0<\eta<1$ we may take $\lambda$ arbitrarily close to $2\sqrt{2(1-\eta)}$ and $\theta$ arbitrarily close to $7/174$ from below. Letting $\eta$ tend to zero after taking the lower limit gives every fixed coefficient below $\sqrt{7/87}$.

\clearpage
\section{A second evaluation of the cutoff integral}\label{recompute}

The proof of \eqref{strict} uses only the rational bounds in Section~\ref{secform}. Here we give a separate calculation of the margin above one. The input consists of the same 42 integers. The companion program \texttt{Central\_Values\_Checks.py} uses only the Python 3.9+ standard library. It recovers the integers by solving the three systems preceding the table. It also checks the endpoint values at $y_0$, the local factors of Section~\ref{localprod} for $3\le k\le64$, the parity identities at primes $p\le5000$ and the constants $\mathfrak c_4$ and $\mathfrak c_{12}$. For sample primes it verifies the eigenvalues and diagonal scaling in Proposition~\ref{sharpodd}.

The two exchanges in the proof of part~\textup{(iii)} depend only on the entries of the local matrices. For an exact finite check we replace the primes by $q=n^2$ with $6\le n\le P+5$, so all entries are rational. The cases $(P,h)=(5,1),(6,2),(7,2),(8,2),(9,2)$ give $800\,536$ ordered pairs in total. The program checks the reverse multiplicities and the Gram matrix inequalities for $k=4,6,12$ and $t=0,1/2,1$. It also computes $\mathcal Z_j(t)$ and its derivative independently by adding one column at a time and recording the numbers of zeros and twos in both rows. For $P\ge4h$ the program also uses the first $P$ primes starting at $101$. On these $748\,336$ ordered pairs it compares coefficients of squarefree radicals in both exchanges and verifies $w_q\le2h/P$ by rational enclosures. Further tests cover the weighted local comparison and the geometric moments in Section~\ref{weighted}.

For the equality statement of Proposition~\ref{sharpodd}\,\textup{(ii)}, the program forms the kernel by a signed cyclic shift and checks the residual matrix on intervals of widths $0\le b\le h$ for $2\le h\le17$ and three rational values of $r$. For part~\textup{(iv)} it uses two blocks with $(P,h)=(5,1)$, one strictly positive weight and one indicator, neither of which factors over the blocks. For $k=4,6,12$ it verifies the change of measure, the inequalities $0\le w_q\le d_q$ and the derivative identity by rational arithmetic. The program also checks the transition matrices and the Cauchy--Schwarz bound for the two counts in nine homogeneous examples with $(P,h)=(6,1)$, $q=n^2$ at every site, $n=6,9,12$ and $k=4,6,12$. The uniform estimate \eqref{weightederror} follows from Section~\ref{fullweights}.

\subsection{Expansion about the midpoint}
Put $B_0=2G-\mathsf D/2$, $T=B_0^{-1/2}(\mathsf D/2)B_0^{-1/2}$ and $v=B_0^{-1/2}\mathbf e$. Since $2G$ and $2G-\mathsf D$ are positive definite, so are $I\pm T$. With $t=2z-1$ we have $\mathcal R(z)=v^t(I-tT)^{-1}v$. The series converges uniformly on $[-1,1]$. Its even coefficients $a_j=v^tT^{2j}v$ are nonnegative, and their sum is the average of the endpoint values. Thus
\[
 0\le I_0-\sum_{j<J}\frac{a_j}{2j+1}
 \le\frac{(\mathcal R(0)+\mathcal R(1))/2-\sum_{j<J}a_j}{2J+1}.
\]
No matrix square root is needed. Solve $B_0v_0=\mathbf e$ and $B_0v_{r+1}=\mathsf Dv_r/2$, then take $a_j=\mathbf e^t v_{2j}$. We use $J=60$.

\subsection{Joint moments on the simplex}
For a term of \eqref{clipmatrix} with $u>0$, introduce
\[
 x=\frac1u(2C,D,2E,F,u-2C-D-2E-F),\qquad q=(2k',p,b,t,2).
\]
After normalization the measure on $x$ is Dirichlet with parameter vector $q$, with zero entries deleted. Indeed, each shared coordinate carries one additional power, and the last coordinate occurs to the first power from the positive part. The total mass of the inner measure, before the polynomial factors and the combinatorial prefactor, is
$u^{|q|-1}/(2^{2k'+b}(|q|-1)!)$, where $|q|=\sum q_i$.

With $z=(1/2,0,1/2,1,0)$ and $l=(1/2,0,1,1,1)$, write $Z=z\cdot x=(C+E+F)/u$ and $L=l\cdot x=1-(C+D)/u$. The multinomial theorem and the Dirichlet integral give
\[
 \E[Z^jL^g]=
 \frac{j!\,g!}{(|q|)_{j+g}}[s^jw^g]\prod_{i=1}^5(1-sz_i-wl_i)^{-q_i}.
\]
Apply this identity to $(1+u)^i(1+uL)^{\ell-1}u^jZ^j$ and integrate in $u$. For each $\xi=\xi_r$ in \eqref{crossvec}, use $u=C+D+U-1-\xi$ with upper limit $h-\xi$, replacing $1$ by $1+\xi$ in the two polynomial factors. These computations agree coefficient by coefficient with \eqref{monomial} and \eqref{crossvec}. Taking consecutive differences gives the same polynomial in \eqref{scaled} by both methods.

\subsection{Integration from the right endpoint}
Take $H=h_M$ or $H=h_*$. For the test in \eqref{scaled}, its unshifted version, and the single trial difference at $H=h_M$, write $\mathcal E(h)=\sum_{j=0}^n e_jh^j$ with $n=\deg\mathcal E$. The Bernstein expansion is
\[
 \mathcal E(Hx)=\sum_{i=0}^n\beta_i\binom ni x^i(1-x)^{n-i},
 \qquad
 \beta_i=\sum_{j=0}^i e_j H^j\frac{\binom ij}{\binom nj}.
\]
Substituting the table gives $1.27<\beta_i<2.14$ in all five cases. The Bernstein basis is nonnegative on $[0,1]$ and sums to one, so these bounds apply to $\mathcal E$ on $[0,H]$.

Expand $(2+h)^{-1}$ in powers of $(H-h)/(2+H)$. By the beta integral the first $18$ terms contribute
\[
 U(H)=\sum_{j=0}^{n}\sum_{i=0}^{17}
 \frac{e_j H^{i+j+1}}{(2+H)^{i+1}}\frac{i!\,j!}{(i+j+1)!}.
\]
The remainder satisfies
\[
 0\le I_1(H)-U(H)
 =\int_0^H\frac{\mathcal E(h)}{2+h}
             \left(\frac{H-h}{2+H}\right)^{18}\dd h
 \le\frac{2.14 H}{38}\left(\frac{H}{2+H}\right)^{18}.
\]
Adding the rational bounds before rounding outwards gives
\[
\begin{aligned}
 0.782318134696475&<I_0<0.782318134696476,\\
 0.217789765408882&<I_1(h_*)<0.217789765408883,\\
 1.000107900105358&<\mathcal I_{\rm ref}<1.000107900105359,\\
 0.999793305376048&<\mathcal I_{\rm ref}\big|_{\mathbf d=0}<0.999793305376049,\\
 0.217683568764781&<I_1(h_M)<0.217683568764782,\\
 1.000001703461257&<\mathcal I<1.000001703461258,\\
 0.999687695721877&<\mathcal I\big|_{\mathbf d=0}<0.999687695721878,\\
 0.999954900526186&<\mathcal I_{\rm trial}<0.999954900526187 .
\end{aligned}
\]
All rows use the same interpolation table. In the rows marked $\mathbf d=0$ we replace $\mathcal E$ by $\mathcal E_0$. The strict lower bound for $\mathcal I$ in \eqref{strict} survives the reduction from $h_*$ to $h_M$.

\clearpage
\begingroup
\phantomsection

\endgroup

\par\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
{\color{rulec}\rule{\linewidth}{.5pt}}\par\vspace{4pt}
{\color{ink}\contactaddress\par}
\vspace{2pt}
\textit{Email}\enspace\contactemail
\end{minipage}

\addcontentsline{toc}{section}{References}
\markboth{References}{}
\begin{thebibliography}{99}
\normalsize\setlength{\itemsep}{3pt}\setlength{\parskip}{0pt}
\bibitem{Banks}
W.~D.~Banks, The Alp\"oge--Claude proof of the Riemann hypothesis,
preprint (2026). \arx{2612.09198}.
\bibitem{BS}
A.~Bondarenko and K.~Seip,
\href{https://doi.org/10.1215/00127094-0000005X}{Large greatest common divisor sums and extreme values of the Riemann zeta function},
\emph{Duke Math. J.} \textbf{166} (2017), 1685--1701.
\bibitem{BT} R. de la Bret\`eche and G. Tenenbaum,
\href{https://doi.org/10.1112/plms.12224}{Sommes de G\'al et applications},
\emph{Proc. Lond. Math. Soc.} (3) \textbf{119} (2019), 104--134. \arx{1804.01629}.
\bibitem{DM}
P.~Darbar and G.~Maiti,
\href{https://doi.org/10.1007/s00208-025-03187-6}{Large values of quadratic Dirichlet $L$-functions},
\emph{Math. Ann.} \textbf{392} (2025), 4573--4605.
\bibitem{DWZZ}
Z.~Dong, W.~Wang, H.~Zhang and S.~Zhao, Small nonzero central values of Dirichlet $L$-functions, preprint (2026). \arx{2612.27895}.
\bibitem{DZ}
Z.~Dong and S.~Zhao, Large values of Dirichlet $L$-functions and their derivatives, preprint (2026). \arx{2612.07569}.
\bibitem{GZ}
P.~Gao and L.~Zhao,
\href{https://arxiv.org/abs/2609.02392}{Large values of cubic and quartic Dirichlet $L$-functions of prime moduli},
preprint (2026). \arx{2609.02392}.
\bibitem{Goes}
J.~Goes, S.~Jackson, S.~J.~Miller, D.~Montague, K.~Ninsuwan, R.~Peckner and T.~Pham,
\href{https://doi.org/10.1016/j.jnt.2010.02.020}{A unitary test of the Ratios Conjecture},
\emph{J. Number Theory} \textbf{130} (2010), 2238--2258.
\bibitem{GM} L. Greni\'e and G. Molteni,
\href{https://doi.org/10.1016/j.jnt.2018.12.005}{An explicit Chebotarev density theorem under GRH},
\emph{J. Number Theory} \textbf{200} (2019), 441--485. \arx{1709.07609}.
\bibitem{IK} H. Iwaniec and E. Kowalski, \emph{Analytic Number Theory}, Amer. Math. Soc. Colloq. Publ. \textbf{53}, American Mathematical Society, 2004.
\bibitem{JY} D.~R. Johnston and A. Yang,
\href{https://doi.org/10.1016/j.jmaa.2023.127460}{Some explicit estimates for the error term in the prime number theorem},
\emph{J. Math. Anal. Appl.} \textbf{527} (2023), no.~2, Art.~127460.
\bibitem{Lam} Y. Lamzouri,
\href{https://doi.org/10.1017/S030500412610228X}{A note on large values of Dirichlet $L$-functions for characters of fixed order at $1/2<\sigma\le1$},
\emph{Math. Proc. Cambridge Philos. Soc.} \textbf{182} (2027), no.~1, 143--149. \arx{2606.09818}.
\bibitem{LS}
D.~Lesesvre and A.~I.~Suriajaya,
A connection between low-lying zeros and central values of $L$-functions,
\arx{2605.12688} (2026).
\bibitem{OK}
C.~O'Neill, M.~Kirkby, Astra and Fable,
\href{https://charlesponeill.com/maths-releases/chowla-nonvanishing/}{Central nonvanishing of quadratic Dirichlet $L$-functions: beyond the one-level density bound, uniformly in local conditions}, online manuscript, 24 November 2026.
\bibitem{ERH}
OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/The-extended-Riemann-hypothesis-for-Dedekind-zeta-functions-December-11-2026/paper.pdf}{The extended Riemann hypothesis for Dedekind zeta functions},
preprint, 11 December 2026.
\href{https://github.com/openai/math/blob/main/lean/docs/384.md}{Formal statements, family 384}.
\bibitem{RS}
M.~Radziwi\l\l{} and K.~Soundararajan,
\href{https://doi.org/10.4064/aa230805-3-1}{Conditional lower bounds on the distribution of central values in families of $L$-functions},
\emph{Acta Arith.} \textbf{214} (2024), 481--497.
\bibitem{SoundRes}
K.~Soundararajan,
\href{https://arxiv.org/abs/0708.3990}{Extreme values of zeta and $L$-functions},
\emph{Math. Ann.} \textbf{342} (2008), 467--486.
\bibitem{SoundMom}
K.~Soundararajan,
\href{https://doi.org/10.4007/annals.2009.170.981}{Moments of the Riemann zeta function},
\emph{Ann. of Math.} (2) \textbf{170} (2009), 981--993.
\bibitem{Suth}
A.~V.~Sutherland,
\href{https://math.mit.edu/~drew/erh/}{Verification files for a Lean proof of the Riemann Hypothesis for Dedekind zeta functions},
verification record for revision \texttt{0a7d702ba75d}, updated 24 December 2026.
\end{thebibliography}
\end{document}